\documentclass[12pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm}

\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\usepackage{enumitem,titlesec}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Curvature gaps and asymptotic quantization for minimal submanifolds in spheres},pdfauthor={Zirun Nie},pdflang={en}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\titleformat{\section}{\bfseries\fontsize{15bp}{19bp}\selectfont}{\thesection.}{.5em}{}
\titleformat{\subsection}{\bfseries\fontsize{13bp}{19bp}\selectfont}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{12pt}{4pt}
\titlespacing*{\subsection}{0pt}{7pt}{2pt}
\newtheoremstyle{main}{5pt}{5pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\begin{center}
{\bfseries\fontsize{20bp}{24bp}\selectfont Curvature gaps and asymptotic quantization\\for minimal submanifolds in spheres\par}
\vspace{4pt}
{\bfseries\fontsize{14bp}{18bp}\selectfont Zirun Nie}\\
Qiuzhen College, Tsinghua University\\[5pt]
Version 3.0, 31 December 2026
\end{center}

\textbf{Abstract.}
We prove an upper bound $S\le an$ at every integer $a\ge2$
when the essential codimension attains its sharp bound $a$.
Here $S$ is the constant squared norm of the second fundamental
form of a complete connected minimal immersion into a unit sphere,
$n<S\le Ln$, and $a$ is the nearest integer to $S/n$. We assume
that $\Theta=((n-1)g-\operatorname{Ric})/S$ has uniformly small
operator norm in terms of $L$. Equality characterizes minimal
products of $a+1$ round spheres, up to coverings and totally
geodesic inclusions. Near $S/n=3$ we exclude essential
codimension two. Near each $a\ge3$, essential codimension
$a-1$ requires $\sup_M\|\Theta\|_{\op}\ge c_a/\sqrt n$.

For $n<S\le(2+\delta)n$ and $\|\Theta\|_{\op}\le\delta$ with
$\delta>0$ absolute, the only images are the scaled Stiefel
manifold of two-frames with $S=2n-2$ and minimal products of
three spheres with $S=2n$. For closed immersions with constant
$n<S\le Ln$, the distance from $S/n$ to an integer at least two
is at most $C_L\mathbb E_M|\Theta|^2$. Every such integer occurs
as a limit and the error has optimal order. A local version uses
a Ricci lower bound on one intrinsic ball.

For hypersurfaces the integers start at three. Sufficiently
large stable rank at one point, or stable rank at least $192$
everywhere, implies $S\ge(2+c)n$ for constant $S>n$.
Without a stable rank hypothesis we give a necessary condition
near the second gap in high dimension. Heat flow at any fixed positive time
from each point detects both a large second principal curvature
in absolute value and a positive share of $S$ outside the leading
two directions.

\section{Curvature gaps and integer limits}

Let $M^n$ be minimally immersed in the unit sphere $\mathbb S^{n+p}$, and write $S$ for the squared norm of its second fundamental form. Its scalar curvature is $n(n-1)-S$. Chern, do Carmo and Kobayashi asked whether the constant values of $S$ on closed minimal submanifolds form a discrete set for fixed $n,p$. Firester and Tsiamis \cite[Theorem 1]{FT} constructed families of closed embedded examples with values dense in a bounded interval for $n\ge3$, $p\ge4$, and also for even $n\ge4$, $p=3$. Ge, Jia and Li \cite[Theorem 1.2]{GJL} proved the sharp first gap up to $n$ in every codimension for $n\ge3$.

We study the values above $n$ as the dimension grows. Write $A^\nu$ for the shape operators in an orthonormal normal frame. Define
\[
 \alpha=\frac Sn,\qquad
 \Theta=\frac1S\sum_\nu (A^\nu)^2
       =\frac{(n-1)g-\operatorname{Ric}}{S}.
\]
Here we identify symmetric forms with endomorphisms by the metric. The Gauss equation gives the second equality. The endomorphism $\Theta$ is positive semidefinite of trace one. Its squared Hilbert--Schmidt norm lies between $1/n$ and one. On a closed immersion let $\chi=\mathbb E_M|\Theta|^2$ be its volume average.

\subsection{Classification near the second integer}

We first determine the values above $n$ through a neighborhood
of $2n$ under a uniform bound on the largest eigenvalue of
$\Theta$. We use the real Stiefel manifold of orthonormal
two-frames with its standard embedding scaled to the unit sphere,
\[
 \mathcal V_d=\{(x,y)\in\R^d\oplus\R^d:
            |x|=|y|=1/\sqrt2,\ \langle x,y\rangle=0\}.
\]

\begin{theorem}\label{thm:stiefel}
There is an absolute $\delta>0$ with the following property.
Let $M^n\to\mathbb S^{n+p}$ be a complete connected minimal
immersion with constant $n<S\le(2+\delta)n$ and
$\sup_M\|\Theta\|_{\op}\le\delta$. Up to congruence and a
totally geodesic inclusion, the immersion has one of the following forms.
\begin{enumerate}[label=(\roman*)]
\item $S=2n-2$, $n=2d-3$ is odd and the image is $\mathcal V_d$.
\item $S=2n$ and the image is a product of three spheres
\[
 \prod_{i=1}^3\mathbb S^{n_i}(\sqrt{n_i/n}),\qquad
 n_1+n_2+n_3=n,\quad n_i\ge \frac{n}{1+2n\delta}.
\]
\end{enumerate}
Both immersions are embeddings.
\end{theorem}

The first family occurs in every sufficiently large odd dimension,
and the second in every sufficiently large dimension. Li and Xu
\cite[Theorem A]{LX} proved that a complete minimal immersion
with flat normal bundle and $S\le2n$ in codimension at least two
either reduces to a hypersurface or covers such a product.
Their theorem allows variable $S$. Here we take $S$ constant,
allow arbitrary normal curvature, and assume the stated intrinsic
Ricci bound. The additional family has nonzero normal curvature.

\subsection{Quantization in arbitrary codimension}

\begin{theorem}\label{thm:allgap}
For every closed connected minimal immersion $M^n\to\mathbb S^{n+p}$ with constant $S>n$ we have
\[
 \alpha\ge2-C\chi,\qquad
 \operatorname{dist}(\alpha,\{2,3,4,\ldots\})\le C_L\chi
 \quad\text{if }\alpha\le L.
\]
Here $C$ is absolute and $C_L$ depends only on $L$.
\end{theorem}

Consequently, when $\chi\to0$, every finite accumulation value of $S/n$ is an integer at least two. Each such integer $r$ occurs in fixed codimension $r$. On the focal manifolds of a family of Clifford systems we have
\[
 S=r(n-r+1),\qquad \chi\sim 1/n.
\]
The ratio of the distance to $\chi$ tends to $r(r-1)$. Thus the linear dependence on $\chi$ is optimal already for $p=2$, and any admissible $C_L$ is at least $\lfloor L\rfloor(\lfloor L\rfloor-1)$ for $L\ge2$. We give the calculation in Section~\ref{sec:codimsharp}.

There is also a local estimate. Write $P_s$ for heat evolution for time $s/S$ in the original metric. Equivalently, use time $s$ in the metric $Sg$. We take the Laplacian with nonpositive spectrum.

\begin{theorem}\label{thm:localnormal}
Let $M^n\to\mathbb S^{n+p}$ be a complete connected minimal immersion with constant $n<S\le Ln$. For every $x\in M$ and $s>0$,
\[
 \operatorname{dist}(\alpha,\{2,3,4,\ldots\})
 \le C_L\min\{s,1\}^{-\lfloor\alpha\rfloor}
       P_s(\|\Theta\|_{\op})(x).
\]
In particular, if $\operatorname{Ric}\ge(n-1-K)g$ on one intrinsic ball of radius $r>0$ in the original metric, then $|S-jn|\le C_{K,r}$ for some integer $j\ge2$.
\end{theorem}

The Ricci bound on one ball already gives $S\le Kn$ by taking its trace. For a hypersurface the integer in the local estimate can be required to be at least three, and the heat average can be taken on $|\Theta|^2$ by Theorem~\ref{thm:localquant}.

\subsection{Reduction of codimension}

When $\|\Theta\|_{\op}$ is uniformly small, the integer in
Theorem~\ref{thm:localnormal} bounds the number of normal
directions needed for the entire immersion. Define
$\mu=\sup_M\|\Theta\|_{\op}$. We write $h$ for the second
fundamental form in the metric scaled by $S$.

\begin{theorem}\label{thm:allreduction}
For each $L\ge2$ there is $\delta_L>0$ with the following property.
Let $M^n\to\mathbb S^{n+p}$ be a complete connected minimal
immersion with constant $n<S\le Ln$ and $\mu\le\delta_L$.
Then $\alpha$ has a unique nearest integer $a\ge2$.
The span of the values of $h,\nabla h,\ldots,\nabla^{a-1}h$
is a parallel subbundle of the normal bundle of rank at most $a$.
The image lies in a totally geodesic sphere of dimension at most $n+a$.
This bound is attained for every $a\ge2$.
\end{theorem}

For instance, if $\operatorname{Ric}\ge(n-1-K)g$ everywhere
and $S>n$ is constant, then $\alpha\le K$ and $\mu\le K/S$.
Thus the theorem applies for every sufficiently large $n$
depending only on $K$. In Theorems~\ref{thm:allgap}--\ref{thm:allreduction}
one may take $C_L$ and $\delta_L^{-1}$ at most
$\exp(C L\log(2L))$ by Theorem~\ref{thm:normalgrowth}.

\subsection{The upper endpoint and essential codimension}

The \emph{essential codimension} is the codimension of $M$ in
the smallest totally geodesic sphere containing its image.
For instance, including a product of $a+1$ spheres in a larger
sphere keeps the essential codimension equal to $a$. Write $p_*$
for this integer. Theorem~\ref{thm:allreduction} yields
$p_*\le a$. There is a distinction between the two cases
$p_*=a$ and $p_*<a$ because a normal direction can first appear
in a derivative of the second fundamental form.

If $p_*=a$, Theorem~\ref{thm:fullrank} gives $S\le an$ after
a further decrease of the threshold on $\mu$ depending on $L$.
Equality holds precisely for the standard minimal products
\[
 \prod_{j=1}^{a+1}\mathbb S^{n_j}\big(\sqrt{n_j/n}\big),
 \qquad \sum_j n_j=n,
\]
up to coverings and totally geodesic inclusions within the
stated class. In fact, for a sequence with $\mu\to0$ put
$v=\mathbb E_M|\nabla h|^2$ in the metric $Sg$. When $v>0$,
\[
 \frac nS-\frac1a=\left(\frac13+o(1)\right)v .
\]
This determines the side from which $S/n$ approaches $a$, even
when $v$ tends to zero much faster than $\mu$.

At the third integer, Theorem~\ref{thm:third-two} excludes
$p_*=2$. Thus for $|S/n-3|$ and $\mu$ sufficiently small one has
$p_*=1$ or $3$. The proof uses a dimension-independent inequality
for arbitrary symmetric cubic tensors
(Theorem~\ref{thm:cubic-algebra}).

The obstruction in Theorem~\ref{thm:one-short} applies at each
integer $a\ge3$ with a different scale. If $|S/n-a|\le c_a$
and $p_*=a-1$, then $\mu\ge c_a/\sqrt n$. In particular, for
any fixed $K$ and all sufficiently large dimensions a global
bound $\operatorname{Ric}\ge(n-1-K)g$ on a complete connected
minimal immersion with constant $S>n$ forces
\[
 p_*\in\{1,\ldots,a-2\}\cup\{a\}\qquad (a\ge3).
\]
Indeed the Ricci bound gives $\mu\le K/n$ and
$S/n=a+O_K(1/n)$ by Theorem~\ref{thm:localnormal}.
Only finitely many integers occur for fixed $K$.

\subsection{Classification for Ricci deficit below three}

\begin{corollary}\label{cor:ricci}
Fix $0\le K<3$. In all sufficiently large dimensions depending
only on $K$, a complete connected minimal immersion in a unit
sphere with constant scalar curvature and
$\operatorname{Ric}\ge(n-1-K)g$ is, up to congruence and a
totally geodesic inclusion, one of the following.
\begin{enumerate}[label=(\roman*)]
\item a great sphere,
\item a minimal product of two or three spheres of dimensions
$n_i\ge n/(1+K)$ and radii $\sqrt{n_i/n}$,
\item $\mathcal V_d$ with $n=2d-3$ and $K\ge2$.
\end{enumerate}
At $K=2$ a product of three spheres must have equal factors.
\end{corollary}

\begin{proof}
The Ricci bound implies compactness. If $S\le n$, the first
gap theorem \cite[Theorem 1.2]{GJL} gives a great sphere or
a Clifford hypersurface, up to a covering and a totally geodesic
inclusion. If $S>n$, then $\alpha\le K$ and
$\chi\le\mu\le K/n$. As $K<3$, Theorem~\ref{thm:allgap}
implies $\alpha=2+O(1/n)$ and Theorem~\ref{thm:stiefel} applies.
The Ricci eigenvalue on each sphere factor is $n-n/n_i$.
This gives the stated restriction on dimensions and makes
all such factors simply connected when $n$ is large.
For $\mathcal V_d$ the smallest Ricci eigenvalue is $n-3$
by Section~\ref{sec:codimsharp}.
\end{proof}

\subsection{The second gap for hypersurfaces}

For a hypersurface let $A$ denote the shape operator. The second gap problem in Chern's conjecture asks whether constant $S>n$ forces $S\ge2n$. The lower endpoint $n$ occurs on the Clifford hypersurfaces. The Cartan minimal hypersurfaces with three principal curvatures have $S=2n$ in dimensions $3,6,12,24$.

Peng and Terng \cite{PT} established an initial gap of $1/(12n)$ above $n$ for closed hypersurfaces and the sharp second gap in dimension three. Yang and Cheng \cite{YC} reached $4n/3$ in the closed case. Recent preprints of Cheng, Li, Wei and Yin \cite{CLWY} and Li, Xu, Xu and Zhao \cite{LXXZ} give the strict lower bounds $3n/2$ and $8n/5$ for complete hypersurfaces. Yu \cite{Yu} reports the bound $500n/307$ with computational certificates. With the added assumption that $\tr A^3$ is constant, Ge, Tan, Yan and Zhang \cite{GTYZ} and Guan \cite{Guan} independently obtained $2n$ and the classification at equality for closed hypersurfaces.

For $A\ne0$ we measure the distribution of curvature among the principal directions by the stable rank
\[
 \operatorname{sr}(A)=\frac{|A|^2}{\|A\|_{\op}^2}
 =\frac{\sum_i \kappa_i^2}{\max_i\kappa_i^2},
\]
where the $\kappa_i$ are the principal curvatures. This quantity lies between one and $n$. We allow arbitrarily many distinct principal curvatures and impose no constancy of their higher power sums.

\begin{theorem}\label{thm:main}
There are absolute constants $r_0<\infty$ and $c>0$ with the following property. Suppose $M^n\to\mathbb S^{n+1}$ is a complete connected minimal immersion with constant $S>n$. Each of the following conditions implies $S\ge(2+c)n$.
\begin{enumerate}[label=(\roman*)]
 \item At some point of $M$, $\operatorname{sr}(A)\ge r_0$.
 \item At every point of $M$, $\operatorname{sr}(A)\ge192$.
\end{enumerate}
\end{theorem}

For $S>0$ the normalized fourth moment $d$ and its volume average in codimension one are
\[
 d=\frac{\tr A^4}{S^2},\qquad \chi=\mathbb E_M d .
\]
The inequality $\operatorname{sr}(A)^{-2}\le d\le\operatorname{sr}(A)^{-1}$ shows that $\chi$ is small when the principal curvatures carry small individual shares of $S$ on most of $M$.

\begin{theorem}\label{thm:quant}
Let $M^n\to\mathbb S^{n+1}$ be a closed connected minimal immersion with constant $S>n$. For $\alpha=S/n$ we have
\[
 \alpha\ge3-C\chi,\qquad
 \operatorname{dist}(\alpha,\{3,4,5,\ldots\})
       \le \chi\exp\!\big(C\alpha\log(2\alpha)\big)
\]
for an absolute constant $C$.
\end{theorem}

For instance, suppose $\sup_{M,i}|\kappa_i|\le K$ and $S>n$. Then $\alpha\le K^2$ and $\chi\le K^2/S$. Hence $S$ lies within bounded additive distance, depending only on $K$, of an integer multiple of $n$ at least $3n$. The same conclusion applies to complete immersions in growing dimension since the Ricci curvature is then positive and bounded away from zero in sufficiently large dimension.

In a local orthonormal frame for the original metric, let $\mathcal T$ be the Gram matrix of the tensors $\nabla_k A/S$,
\[
 \mathcal T_{kl}=\frac1{S^2}\sum_{i,j} A_{ij;k} A_{ij;l}.
\]

\begin{theorem}\label{thm:inverse}
There is an absolute constant $a>0$ such that every complete connected minimal immersion $M^n\to\mathbb S^{n+1}$ with constant $S\ge n$ satisfies at each point
\[
 \left|1-\frac{2n}{S}\right|+\min\{d,|\mathcal T|^2\}\ge a.
\]
\end{theorem}

In particular, for $n<S\le(2+c)n$ with $c$ sufficiently small, at every point a single principal curvature must account for a fixed positive fraction of $S$. In Section~\ref{sec:T} we use a heat equation starting where $|\mathcal T|$ is small. The potential controls both the evolution of this moment and the loss of positive Ricci curvature. A cancellation in the equation for the symmetric second derivative gives the time needed to control the logarithmic derivative of the heat kernel.

Chen \cite[Theorem 1.2]{Chen} obtained a positive lower bound asymptotic to $4/(25n^2)$ for the average normalized quadratic defect. The following estimate improves its order and compares the defect to the fourth moment.

\begin{theorem}\label{thm:defect}
Under the assumptions of Theorem~\ref{thm:quant}, we have
\[
 \mathcal D:=\mathbb E_M\left[\frac{\tr A^4}{S^2}-
 \frac{(\tr A^3)^2}{S^3}-\frac1n\right]
 >\frac{\chi}{300}\ge\frac1{300n}.
\]
\end{theorem}

The isoparametric values of $S/n$ are $0,1,2,3,5$ \cite{LXXZ}. Theorem~\ref{thm:quant} concerns approximation by integers. It leaves open which integers at least three can occur as limits, and whether the approximation can be replaced by equality. Theorem~\ref{thm:main} leaves open the second gap for principal curvatures with stronger concentration.

\begin{corollary}\label{cor:flat}
Let $M^n\to\mathbb S^{n+q}$ be a complete connected minimal immersion with flat normal bundle, $n\ge3$ and $q\ge1$. Suppose $S$, the squared norm of the second fundamental form, is constant, $S>n$ and
\[
 \operatorname{Ric}\ge(n-1-S/192)g.
\]
Then $S\ge2n$. Equality holds precisely for the standard products in a totally geodesic $\mathbb S^{n+2}$,
\[
 \prod_{i=1}^3\mathbb S^{n_i}\left(\sqrt{n_i/n}\right),
 \qquad \sum_i n_i=n,\qquad n_i\ge\frac{96n}{n+96}.
\]
\end{corollary}
\begin{proof}
The Ricci lower bound implies $n\ge192$ by taking its trace. In codimension one the Gauss equation makes this lower bound equivalent to the stable rank bound in Theorem~\ref{thm:main}(ii). In higher codimension assume $S\le2n$. By Li and Xu \cite[Theorem A]{LX} the image lies in a fixed totally geodesic $\mathbb S^{n+1}$ or the immersion covers a product as displayed, with $S=2n$. Theorem~\ref{thm:main} excludes the first case. On each factor the Ricci eigenvalue is $n-n/n_i$, giving the claimed restriction. Every factor is then simply connected, so the covering is trivial. Conversely these products are minimal with parallel second fundamental form, flat normal bundle and $S=2n$ \cite[Example 1.1]{LX}. The dimensions of the factors give the required Ricci bound. In particular three equal factors give equality in every dimension divisible by three and at least $192$.
\end{proof}

\subsection{A necessary condition near the second gap}

For a complete connected minimal hypersurface write
$\sigma_1\ge\sigma_2\ge\cdots$ for the singular values of
$h=A/\sqrt S$. Near the second gap Theorem~\ref{thm:main}
bounds $\sigma_1$ from below everywhere. A single large
principal curvature and a pair accounting for almost all
of $S$ are two different ways to meet this restriction.
We show that a fixed positive heat time detects a departure
from both patterns. Set
\[
 \mathcal P_2=\sigma_2^2\sum_{j\ge3}\sigma_j^2.
\]
For every $s>0$ there are $c_s,\epsilon_s>0$ and $n_s$ such that,
if $n\ge n_s$ and $n<S\le(2+\epsilon_s)n$ is constant,
Theorem~\ref{thm:two-terminal} gives
\[
 P_\tau\mathcal P_2(x)\ge c_s\qquad(x\in M,\ \tau\ge s)
\]
in the metric $Sg$. Theorem~\ref{thm:outside-two} gives a
lower bound for $\sup\mathcal P_2$ on every fixed intrinsic ball
in the original metric, with constants depending on its radius.
The mass in the sum can be distributed over many directions.
The unrestricted second gap remains open.

\subsection{The role of the cubic trace}

At a point where the shape operator is diagonal, a derivative of its cubic trace involves only entries $A_{ii;k}$ with two repeated indices. Differentiating the first two power sums gives orthogonality to $(1)_i$ and $(\kappa_i)_i$. The vector $(\kappa_i^2)_i$ can have a nonzero component perpendicular to both. Moreover a cubic polynomial in $A$ with constant coefficients need no longer be divergence-free.

We use this divergence to recover the missing derivative. In the scale $|h|=1$, set $b=\tr h^3$ and $P=\nabla b/3$. A cubic tensor $J$ has divergence $(I-15h^2/4)P$. Integrating against $P$ pairs $J$ with $\nabla P$. The resulting integral controls $\|P\|^2$ and the squared component of $J$ along $h$ at the same time. This allows both terms to be absorbed in a second estimate for $J$. A fully symmetric fourth-order remainder keeps track of the other derivatives.

At exact equality under the hypotheses of Theorem~\ref{thm:main}(ii), the shape operator would have eigenvalues $0,\pm\sqrt3$ in the unit sphere. Their common multiplicity is at most eight by Cartan's classification. An estimate strictly above $2n$ uniform in dimension requires a substitute for this classification when only averaged errors are small. We pass from curvature estimates to random matrices formed from three clusters of principal directions, and use the dimension of the space on which they act to bound those errors below. Approximate anticommutation can give exponential lower bounds for dimension when many matrices have uniformly small pairwise errors \cite[Lemma 16]{RV}. Here the errors tend to zero at an unspecified rate. Our argument instead uses the second moment of the whole family and compares products of lengths one and three.

For Theorem~\ref{thm:quant}, the first two squared derivative norms after normalization are $1$ and $1-1/\alpha$. If each further derivative multiplied the squared norm by $1-j/\alpha$ at step $j$, the first factor past $\alpha$ would force a negative squared norm unless an earlier factor vanished. Curvature commutators introduce errors in this argument. In Section~\ref{sec:quantization} we bound all of them in terms of $\chi$ by tracking the fourth powers of singular values of the differentiated tensors. Section~\ref{sec:conclusion} converts the exclusion of $\alpha\to2$ into both gap statements.

\subsection{The recurrence in the normal bundle}

In higher codimension a derivative can rotate among the normal directions. The relevant quantity is the endomorphism $G$ with entries $G_{\nu\beta}=\tr(A^\nu A^\beta)/S$. In place of a scalar recurrence we obtain a sequence of normal Gram matrices. Testing the $j$th matrix against functions of $G$ recovers, to order $\chi$, the polynomial
\[
 z\prod_{i=1}^j(z-i/\alpha)
\]
on its spectrum. Positivity of two consecutive matrices near each zero controls the signed displacement of the eigenvalues as well as its second moment. Summing over the normal directions recovers the integer approximation to $\alpha$.

There are two difficulties in this argument. Differentiating the identity $|h|^2=1$ controls the trace of a contraction in which the two normal indices are paired. To estimate these contractions with both normal indices free, we integrate by parts twice and use fourth norms for every partition of the tangent slots. The second difficulty is the integer one. At a point where $\alpha$ approaches one and $\Theta$ is small, Simons' identity makes $G$ almost a rank-one projection. Two evaluations of the Laplacian of $|\nabla h|^2$ then give opposing bounds for the derivatives parallel and perpendicular to that normal direction. Proposition~\ref{prop:codimgap} excludes this case by a pointwise argument.

To recover a local estimate we form a power series with positive semidefinite matrix coefficients, beginning with $I+zG$. Taking its determinant replaces the matrix recurrence by a scalar one, because $\tr G=1$. All coefficients of the determinant are nonnegative. Near an integer $a$, its coefficient of degree $a$ stays bounded below and the next $a$ coefficients are small. We use Cauchy--Binet to isolate the normal directions responsible for the leading coefficient. A differential inequality for the remaining eigenvalues then forces them to vanish exactly.

\subsection{The two curvature values near the second integer}

Suppose that $\mu=\sup_M\|\Theta\|_{\op}$ tends to zero and
$S/n$ tends to two. The reduction in Section~\ref{sec:reductiontwo}
leaves two independent shapes. Their commutator is the curvature
of the normal connection. On a product of spheres the commutator
vanishes. On $\mathcal V_d$ its divergence determines the full
first derivative of the second fundamental form.

Separating the two examples requires estimates relative to the
size of the commutator, which can itself tend to zero. A second
comparison must then resolve errors much smaller than that size.
We use a rank two estimate for sections whose Laplacian and
squared norm satisfy related scalar tests. The two applications
in Sections~\ref{sec:upper-two} and \ref{sec:normalsharp}
first determine the asymptotic size of the first derivative and
then force its exact form. The ambient Clifford system is recovered
directly from these identities.

\subsection{Tensor estimates for the higher integers}

At full essential codimension the determinant argument forces
the normal Gram matrix to be uniformly invertible. To decide
the sign of $S-an$ we need its traceless part to be small
relative to the energy of the first derivative. The bundle of
traceless symmetric endomorphisms has rank $a(a+1)/2-1$,
which exceeds two as soon as $a\ge3$. Differentiating a scalar
relation four times replaces a rank two argument by a quartic
tensor estimate in any fixed rank
(Lemma~\ref{lem:chaos-deriv}).

At the third integer with only two normal directions, the Gram
matrix has very different behavior. Its eigenvalues tend to
$2/3$ and $1/3$ in mean. The derivative associated with the
larger eigenvalue persists. We construct a cubic tensor whose
derivative is close to the symmetrized square of that
persistent derivative. A lower bound for this square follows
from the same dimension obstruction as in the hypersurface
argument. This time the three clusters of eigenvalues come
from contracting a cubic with a Gaussian vector. For
$p_*=a-1$ near an arbitrary $a\ge3$, the determinant singles
out one normal direction in which the first derivative can
persist. The same cubic inequality then controls this direction
when $\mu\sqrt n\to0$.

\section{Normalized curvature identities}

Throughout Sections~2--5 suppose the hypotheses of Theorem~\ref{thm:main}(ii) hold, and assume
\[
 0<t=1-\frac nS\le .50001,\qquad
 \epsilon^2=(t-1/2)_+ .
\]
It suffices to treat this range, since larger $t$ already gives $S-2n$ bounded below by a fixed positive multiple of $n$. The dimension satisfies $n\ge192$. In the original metric we have
\[
 \operatorname{Ric}\ge(n-1-S/192)g\ge(n-1-3n/192)g>0,
\]
so $M$ is closed by Bonnet--Myers. Pass to a two-sided cover if needed and scale lengths by $\sqrt S$. In this scale put
\[
 u=1/n,\qquad k=1/S=(1-t)u,\qquad m=1/192.
\]
The ambient curvature is $k$ and the new shape operator $h$ with eigenvalues $\lambda_i$ satisfies $\tr h=0$, $|h|^2=1$, $\lambda_i^2\le m$, $u\le m$. The symbol $|\cdot|$ on tensors denotes the pointwise Hilbert--Schmidt norm. All integrals are normalized by volume. The norm $\|\cdot\|$ without a subscript is the resulting $L^2$ norm. A colon contracts the requisite pair of indices and $\odot$ means full symmetrization of a tensor product with unit total weight.

Put $D_{ijk}=h_{ij;k}$ and $Q_{ijkl}=h_{ij;kl}$, so the last index is the outer derivative. Let $U=\operatorname{Sym}Q$. Write
\[
 T_{kl}=\sum_{ij}D_{ijk}D_{ijl},\qquad b=\tr h^3,\quad d=\tr h^4,\quad P=\nabla b/3,
\]
\[
 K=h^2-bh-uI,\qquad e=|K|^2=d-b^2-u .
\]
Here $K$ is orthogonal to $h,I$, $|b|\le\sqrt m$, $e\le d\le m$. In an orthonormal principal frame set
\[
 A_1=\sum\lambda_i^2 D_{ijk}^2,\quad B=\sum\lambda_i\lambda_jD_{ijk}^2,\quad C=\sum\lambda_iD_{ijk}^2.
\]
Put $F=A_1+2B$ and $G=A_1-2B$.
In all multiple sums each index runs from $1$ to $n$. Codazzi gives full symmetry of $D$. Simons' formula gives $\Delta h=-t h$ and $|D|^2=t$. Consequently
\[
 \frac13\Delta b=-tb+2C,\quad \Delta d=5F+3G-4td,\quad
 \int bC=\int(tb^2/2-3|P|^2/2).
 \tag{1}
\]
Indeed $\Delta d/4=-td+2A_1+B$. Also $3F=\sum(\lambda_i+\lambda_j+\lambda_k)^2D_{ijk}^2$, so $G\le2A_1\le2mt$.

The Peng--Terng identity and the orthogonal splitting of $Q$ give
\[
 |U|^2=t(2t-1)+3G-\tfrac32 e-3tu+\tfrac32 t^2u .
 \tag{2}
\]
For the unscaled identities see \cite[(2.2), (2.3), (2.13), (2.16a)]{LXXZ}. In detail
\[
 |Q|^2=(2t-1-3k)t+3G,\qquad |Q|^2-|U|^2=\tfrac32(d-b^2-2k+nk^2).
\]
From (2) we get $0\le t(2t-1+6m)$, whence $t>.484$ and $|U|^2\le3m+2\epsilon^2$.

Ricci commutation gives $Q_{iill}-Q_{llii}=(\lambda_i-\lambda_l)(k+\lambda_i\lambda_l)$. Thus
\[
 U:I=-t h/2,\qquad U:h=\tfrac12(K+tuI)-T,\qquad
 \|T\|_{\op}\le m+\sqrt{3m+2\epsilon^2} .
 \tag{3}
\]
pointwise. The first identity follows by tracing the four placements of the outer derivative, two traces being zero and two equal to $-th$. For the second, $\sum_i\lambda_i Q_{iikl}=-T_{kl}$ follows from differentiating $|h|^2$, and taking the symmetric average adds the diagonal matrix $(h^2-bh-kI)/2$. For the last, $T$ is positive semidefinite and the largest eigenvalue of this diagonal matrix is at most $m$.

Further,
\[
 h:\nabla P=2B-A_1+d-b^2-k,\qquad
 \int G=\int(e+tu),\qquad (3-4t)\int e=\int(4tb^2+tu-5F).
 \tag{4}
\]
The first follows by differentiating $P_l=\sum_i\lambda_i^2D_{iil}$ covariantly, yielding $2B+\sum_{i,l}\lambda_i^2\lambda_lQ_{iill}$ upon contraction with $h$. Interchange $i,l$ by Ricci commutation and differentiate $|h|^2$ as above. Integration uses $\operatorname{div}h=0$, then (1). The integral of (2) becomes
\[
 \int |U|^2=-\delta+\tfrac32\int(e+t^2u),\qquad \delta=t(1-2t).
\]

\subsection{The largest eigenvalue of the second moment}

In a principal frame we have
\begin{align}
 \Delta D_{ijk}
 &= (1-2t+3k_{\rm amb}+g_{ijk})D_{ijk},\tag{3a}\label{eq:deltaD}\\
 (\operatorname{div}T)_k&=-2\lambda_k P_k,\tag{3b}\label{eq:divT}\\
 g_{ijk}&=(\lambda_i+\lambda_j+\lambda_k)^2
               -2(\lambda_i^2+\lambda_j^2+\lambda_k^2).
 \notag
\end{align}
Here $k_{\rm amb}=1/S$. To check \eqref{eq:deltaD}, let
$\mathcal R_{pkiq}=k_{\rm amb}(\delta_{pi}\delta_{kq}
-\delta_{pq}\delta_{ki})+h_{pi}h_{kq}-h_{pq}h_{ki}$.
Commuting a derivative past the rough Laplacian gives
\[
 \begin{aligned}
 \Delta D_{ijk}={}&-tD_{ijk}+\operatorname{Ric}_{kq}D_{ijq}\\
 &+2\mathcal R_{pkiq}D_{qjp}+2\mathcal R_{pkjq}D_{iqp}\\
 &+(\nabla_p\mathcal R_{pkiq})h_{qj}
   +(\nabla_p\mathcal R_{pkjq})h_{iq},
 \end{aligned}
\]
with summation over $p,q$. The first curvature contraction on the
second line, before its factor two, is
$(k_{\rm amb}+\lambda_i\lambda_k)D_{ijk}$ since $D:I=D:h=0$.
The first term on the third line is
$(\lambda_i\lambda_j-\lambda_j^2)D_{ijk}$ by Codazzi and
$\operatorname{div}h=0$. Interchange $i,j$ for the other terms.
For \eqref{eq:divT}, differentiation of $T$ gives
$\sum_{ijl}D_{ijl}Q_{ijkl}$ since $D:h=0$. The contraction with
$Q_{ijlk}$ is zero as $|D|^2=t$ is constant. The difference is
\[
 2\sum_l D_{llk}(\lambda_k-\lambda_l)
                    (k_{\rm amb}+\lambda_l\lambda_k)
 =-2\lambda_kP_k.
\]

\begin{lemma}\label{lem:Tmax}
We have $\tau=\sup_M\|T\|_{\op}\leq6m+2\epsilon^2$.
\end{lemma}
\begin{proof}
Take a point and a unit vector $\xi$ where $T(\xi,\xi)=\tau$.
Use a local unit extension parallel to first order at that point.
The extra term from $\Delta\xi$ vanishes since $T\xi=\tau\xi$
and $\langle\Delta\xi,\xi\rangle=0$ there. Write $D_\xi$ for
contraction in the last slot. Since
$\langle Q_{\cdot\cdot\xi p},h\rangle=-T_{\xi p}$, we have
\[
 0\geq\tfrac12\Delta(T(\xi,\xi))
 \geq \tau^2+\langle D_\xi,(\Delta D)_\xi\rangle .
\]
Write $a_{ij}=(D_\xi)_{ij}$ and $b_{ij}=(D_{h\xi})_{ij}$.
The negative of the contribution of $g_{ijk}$ to the pairing is
\[
 \sum_{ij}\big((\lambda_i-\lambda_j)^2 a_{ij}^2
        -2(\lambda_i+\lambda_j)a_{ij}b_{ij}\big)
       +\langle D_\xi,D_{h^2\xi}\rangle .
\]
Since $(\lambda_i-\lambda_j)^2+(\lambda_i+\lambda_j)^2\leq4m$,
completing the square bounds this by
$4m\tau+|D_{h\xi}|^2+|D_\xi|\,|D_{h^2\xi}|\leq 6m\tau$.
Now apply \eqref{eq:deltaD} and use $2t-1\leq2\epsilon^2$.
\end{proof}

\section{A fourth-order remainder with variable cubic trace}

The constant-cubic-trace proofs in \cite{GTYZ,Guan} use a cubic tensor to estimate the error in a symmetric fourth-order square. We use a cubic expression related to \cite[(2.18)]{Guan}, with variable coefficients and a fixed term corresponding to the three-curvature case. We keep the errors from differentiating the coefficients.
Define
\[
 L=h^2-\tfrac54 b h-\tfrac32 uI,\qquad J=hL,\quad a=\langle h,J\rangle,\qquad R=U-3h\odot L .
\]
Use
\[
 X_{ijk}=(\lambda_i+\lambda_j+\lambda_k-\tfrac32 b)D_{ijk},\qquad
 Y=X-6h\odot P.
\]
Write $F_*=\tfrac13 |X|^2=F-3bC+\tfrac34 t b^2$.
Products involving $h$ and a vector are symmetrized after the metric identification. All these formulas are tensorial, including $X$ obtained by applying $h$ in each slot of $D$ and summing.

Since $L=K-bh/4-uI/2$, direct contractions give
\[
 \begin{aligned}
 |3h\odot L|^2&=\tfrac32(e+b^2/8+u/4)+6|J|^2,\\
 \langle U,h\odot L\rangle&=\tfrac12 e-A_1+\tfrac54 tu+\tfrac54 bC.
 \end{aligned}
\]
The first uses $6|h\odot L|^2=|L|^2+\langle h,L\rangle^2+4|hL|^2$, the second uses (3). Thus, writing $q=15/(3-4t)-3$,
\[
 \begin{aligned}
 \int |R|^2={}&-\delta+(\tfrac32t^2-\tfrac{15}2t+\tfrac38)u\\
 &+\int(6A_1+\tfrac3{16} b^2-\tfrac{15}2 bC+6|J|^2),\\
 \int(|R|^2+q F_*)={}&-\delta+
 (\tfrac32t^2-\tfrac92t+\tfrac38+\tfrac{3t}{3-4t})u\\
 &+\int\big[(\tfrac3{16}+t(\tfrac{3}{4(3-4t)}-\tfrac32)) b^2
 +(\tfrac{45}4+\tfrac92 q)|P|^2+6|J|^2\big].
 \end{aligned}
 \tag{5}
\]
The second equality uses $6A_1=3F+3G$, (4), $F=F_*+3bC-\tfrac34 t b^2$ and (1).
Set $\delta_+=\max(\delta,0)$. We have $11<q\le 12+61\epsilon^2$.
On \([.484,.5]\) the two coefficients of \(u,b^2\) in (5)
are at most \(0,-3/16\) by convexity. On \([.5,.50001]\)
their derivatives are at most \(20,3\), respectively.
Since \(X:h=2P\),
\(F_*=\tfrac13|Y|^2+4|P|^2-8|hP|^2\).
Writing \(p=\|P\|,\ \beta=\|b\|,\ j=\|J\|,\ r=\|R\|,\ y=\|Y\|/\sqrt3\),
we get
\[
 N^2:=r^2+11y^2+\tfrac3{16}\beta^2+\delta_+
   \leq 17.75 p^2+6j^2+2\epsilon^2. \tag{6}
\]
Indeed the coefficient of \(p^2\) is at most
\(45/4+q(1/2+8m)\leq17.75+34\epsilon^2\).
Here \(p^2\leq t m\) by \(P_k=\langle h^2,D_{\cdot\cdot k}\rangle\),
and \(2t+23m+34tm<2\).

\section{The cubic tensor and the derivative of the cubic trace}

\subsection{Exterior derivative and product estimates}

Let $W_{kij}=J_{ij;k}-J_{kj;i}$. The integrated Weitzenböck identity for symmetric two-tensors commuting with $h$ gives
\[
 \|\nabla J\|^2+(1-t)j^2=
 \|\operatorname{div}J\|^2+k\|\operatorname{tr}J\|^2+\|a\|^2+\tfrac12\|W\|^2.
 \tag{7}
\]
This follows by integrating the cross term in $|W|^2$ by parts twice, as in \cite[Lemma 2.2]{GTYZ}. If $J_i$ are the diagonal entries of $J$ in a principal frame, the curvature term is
\[
 \sum_{i<l}(k+\lambda_i\lambda_l)(J_i-J_l)^2=(1-t)|J|^2-k(\tr J)^2-a^2.
\]
Here $\operatorname{tr}J=-b/4$, and $\operatorname{div}h^2=0$, $\operatorname{div}h^3=P$ by Codazzi. In particular
\[
 \operatorname{div}J=(I-\tfrac{15}4 h^2)P .
 \tag{8}
\]
Taking the exterior derivative in a principal frame gives
\[
 W_{kij}=(\lambda_i-\lambda_k)(X_{ijk}+\tfrac14 bD_{ijk})
 -\tfrac{15}4((h^2)_{ij}P_k-(h^2)_{kj}P_i).
\]
Use the cancellation
\[
 \|Y+c bD\|^2=3y^2-9c p^2+c^2t\beta^2 . \tag{A}
\]
Indeed \(\langle Y,D\rangle=3(C-tb/2)\) since \(D:h=0\), and apply (1).
Write
\[
 B_1=\|Y+bD/4\|,\qquad B_2=\|Y+bD/2\| .
\]
Insert \(X=Y+6h\odot P\) in the formula for \(W\).
For a symmetric three-tensor the weight \((\lambda_i-\lambda_k)^2\)
can be averaged over the three pairs of indices. That average is
at most \(8m/3\), by convexity on the cube
\([-\sqrt m,\sqrt m]^3\) and evaluation at the vertices.
The remaining terms involving \(P\) are supported on \(i=j\ne k\)
and \(k=j\ne i\). On the former their value is
\[
 -\left(\tfrac74\lambda_i^2+2\lambda_i\lambda_k\right)P_k,
\]
and the latter follow by antisymmetry. Since the vector in parentheses
as \(i\) varies has norm at most \((7/4+2)\sqrt m\), we have
\[
 \tfrac12\|W\|^2\leq m\left(\sqrt{4/3}\,B_1+\tfrac{15}4p\right)^2
 \leq m\left(\tfrac{14}3 B_1^2+\tfrac{315}{16}p^2\right).
\]
Put \(\ell^2=p^2+\|a\|^2,\ g=\|\nabla J\|\), and
\(V^2=g^2+(1/2+\epsilon^2)j^2\). By (7), (8),
\[
 V^2\leq\ell^2-7\|hP\|^2+2\epsilon^2j^2+
   m\left(\tfrac{14}3B_1^2+\tfrac{315}{16}p^2+.033\beta^2\right).
 \tag{9}
\]
Here \(\operatorname{tr}J=-b/4\) and \(k/16\leq.033m\). We used $\|\operatorname{div}J\|^2\leq p^2-7\|hP\|^2$ by (8), since $15/2-225m/16\geq7$.

We also need a product estimate. Write $E=\int\sum_{ijk}J_k^2D_{ijk}^2$.
As $\Delta(h^2)=-2th^2+2T$,
\[
 E=t\int |hJ|^2-\tfrac12\int\langle \nabla(J^2),\nabla(h^2)\rangle
 \le tmj^2+2\sqrt{mE}\|\nabla J\|.
\]
For the inequality use $(J_i+J_j)(\lambda_i+\lambda_j)D_{ijk}$ in the mixed term, the bound $\sum(J_i+J_j)^2D_{ijk}^2\le4\sum J_k^2D_{ijk}^2$ and Cauchy--Schwarz. Solving this quadratic gives
\[
 \sqrt E\leq \sqrt m\left(g+\sqrt{g^2+tj^2}\right)
          \leq\sqrt m(g+V). \tag{10}
\]

\subsection{The Hessian of the cubic trace}

We now use (8) a second time. A cancellation in $\nabla P$ makes the integration against $J$ effective even when $b$ varies. Put
\[
 Z_{kl}=\sum_{ij}X_{ijk}D_{ijl}.
\]
Use the convention $(\nabla P)_{kl}=\nabla_lP_k$. The nonsymmetric terms in the following equalities are kept in this order. Differentiating $P_k=\langle h^2,D_{\cdot\cdot k}\rangle$ gives
\[
 \begin{aligned}
 \nabla P&=Z+(\tfrac32 b I-h)T+U:h^2+
 \tfrac12(kbI-kh+dh-bh^2)\\
 &=Z+(\tfrac12 b I-h)T+U:K+\tfrac12 e h .
 \end{aligned}
 \tag{11}
\]
The first line uses $\sum_i\lambda_i^2(Q_{iikl}-U_{iikl})$ as given by Ricci commutation. The second uses (3).

The contractions of $U=R+3h\odot L$ and (3) give
\[
 T=(\tfrac14+\tfrac t2)u I+\tfrac14 b h-R:h-2hJ,\quad
 U:K=R:K+\tfrac12 e h+2KJ .
\]
Inserting these in (11), using $a=d-5b^2/4-3u/2$, gives
\[
 \begin{aligned}
 \nabla P={}&Z+\tfrac12 b T+
 (a+\tfrac14 b^2+\tfrac14(1-2t)u)h-\tfrac14 b h^2\\
 &+h(R:h)+R:K+2(h^2+K)J.
 \end{aligned}
 \tag{12}
\]
For the term with $Z$, pair $Z+bT/2$ with $J$. The contribution
of \(Y+bD/2\) has integral bounded by \(B_2\sqrt E\), by
Cauchy--Schwarz. For the terms from $6h\odot P$, the summand with $h_{ij}P_k$ vanishes by $D:h=0$. The other two give $4\langle hJ,D(P)\rangle$ where $D(P)_{ij}=\sum_kD_{ijk}P_k$. Since $|D(P)|^2=\langle TP,P\rangle$ and $4\sqrt{\|T\|_{\op}}<.708$ by Lemma~\ref{lem:Tmax}, we get
\[
 \left|\int\langle J,Z+bT/2\rangle\right|
 \leq \sqrt m\,\big((V+g)B_2+.708jp\big).\tag{13}
\]
For the terms involving $R$, set $H=hJ$. Since $h,K,J$ commute and
$\langle h,K\rangle=0$, expansion of the symmetric products gives
\[
 \begin{aligned}
 6|h\odot H+K\odot J|^2
 ={}&|H|^2+e|J|^2+4|(h^2+K)J|^2\\
 &+\langle h,H\rangle^2+\langle K,J\rangle^2
          +2a\langle K,H\rangle .
 \end{aligned}
\]
The second line is at most $|H|^2+e|J|^2$. Indeed, when $e>0$,
put $z=\langle K,H\rangle/\sqrt e$ and project $H,J$ onto
the orthonormal pair $h,K/\sqrt e$. The two squares are at most
$|H|^2-z^2$ and $e(|J|^2-a^2)$, leaving the correction
$-(z-a\sqrt e)^2$. The case $e=0$ follows directly. Since
$-u-b^2/4\leq\lambda_i^2-b\lambda_i-u\leq 2m$ and $b^2+u\leq m$,
we have $\|h^2+K\|_{\op}\leq 3m$. Hence
\[
 |h\odot(hJ)+K\odot J|
 \leq\sqrt{(4+36m)m/6}\,|J|\leq .84\sqrt m\,|J|.
\]
Also $2(h^2+K)\geq-(2u+b^2/4)I\geq-2mI$
by completing the square and using \(b^2+u\leq m\).
The combination \(b^2h/4-bh^2/4\) pairs with \(-J\) to give
\(b\langle K,J\rangle/4-ub^2/16\).
Since \(-3m/4\leq a\leq m\), we have
\[
 -(1-2t)ua/4\leq m^2\delta_+/2+2m^2\epsilon^2.
\]
Thus contraction of (12) with \(-J\) and integration using (8) yield
\[
 \begin{aligned}
 \sqrt{192}\,\ell^2 \leq {}&
 (V+g)B_2+.708jp+\beta j/4+.84rj\\
 &+\tfrac{15}4\sqrt{192}\,\|hP\|^2+.145j^2
     +.0002\delta_++ .0008\epsilon^2 .
 \end{aligned}\tag{14}
\]
Apply \(2xy\leq d x^2+y^2/d\) to the five pairs
\[
 (V,B_2),\quad (g,B_2),\quad(j,p),\quad(j,\beta),\quad(j,r)
\]
with $d=3.2,14.8,.75,8,1.625$, respectively.
In the resulting expression use \(g^2\leq V^2-j^2/2\), (9), and (A)
with \(t/16\leq .032,\ t/4\leq.126\). The coefficient of $V^2$
before applying (9) is $9$, so the term in $\|hP\|^2$ has
coefficient at most $15\sqrt{192}/4-63<0$. Collecting terms gives
\[
 \begin{aligned}
 \sqrt{192}\,\ell^2\leq {}&
 9\ell^2+.048p^2-1.606j^2+1.227y^2+.0482\beta^2+.259r^2\\
 &+.0002\delta_++ .0008\epsilon^2\\
 \leq{}&9\ell^2+.048p^2-1.606j^2+.259N^2+.0008\epsilon^2\\
 \leq{}&13.646\ell^2-.052j^2+.519\epsilon^2.
 \end{aligned}
\]
Consequently $\ell^2+j^2\leq10\epsilon^2$. By (6) and (9) we have
$N+g=O(\epsilon)$ and therefore $\|X\|=O(\epsilon)$ as well.

The role of $\|a\|^2$ is worth emphasizing. The term $ah$ on the right of (12) contributes $-\|a\|^2$ after contraction with $-J$. It thus supplies exactly the term needed together with $p^2$ to control (7). Discarding the component of $J$ along $h$ early would lose this cancellation.

\setcounter{equation}{14}

\section{The separation in fixed dimension}\label{sec:point}

By (6) and the estimates following (14), $\delta_+=0$ when
$\epsilon=0$. Thus $t=1/2+\epsilon^2$ throughout the range under
consideration. Using also the expression for $T$ before (12), we have
\begin{equation}\label{eq:residual}
 \|R\|+\|b\|+\|X\|+\|T-tuI\|+\|J\|+\|\nabla J\|+\|P\|
   =O(\epsilon).
\end{equation}
In particular the estimate for $T-tuI$ uses the full tensor norm.
Set $w=\sqrt{3u/2}$.

We record a uniform estimate for the rough Laplacian on two-tensors.
For every smooth two-tensor $B$,
\begin{equation}\label{eq:rough}
 \|\nabla^2 B\|^2\leq\|\Delta B\|^2+
 100\|\nabla B\|(\|\nabla B\|+\|B\|).
\end{equation}
Indeed, write $[\Delta,\nabla_l]B$ as
$\nabla_i[\nabla_i,\nabla_l]B+[\nabla_i,\nabla_l]\nabla_i B$
in a normal frame, summing over $i$. The two derivatives of curvature
are divergences, bounded by $2|\nabla\operatorname{Ric}|$ each by
contracted Bianchi. The other terms involve four curvature contractions
and one Ricci contraction with $\nabla B$. The Gauss equation gives
$|\operatorname{Rm}|\leq4$, $\|\operatorname{Ric}\|_{\op}\leq2$
and $|\nabla\operatorname{Ric}|=|\nabla h^2|\leq2$.
Thus $|[\Delta,\nabla]B|\leq100(|\nabla B|+|B|)$, and integration
by parts gives \eqref{eq:rough}.

\begin{proposition}\label{prop:point}
For $J_0=h^3-w^2h$, at some point we have
\begin{equation}\label{eq:point}
 |R|+|b|+|X|+|T-tuI|+|J_0|+|\nabla J_0|+|\nabla^2J_0|
      \leq C\epsilon .
\end{equation}
\end{proposition}
\begin{proof}
We have $J_0=J+5bh^2/4$, $|\nabla h^2|\leq 2\sqrt{mt}$
and $\nabla b=3P$. Thus \eqref{eq:residual} bounds both
$\|J_0\|$ and $\|\nabla J_0\|$ by $O(\epsilon)$. Expanding
$\Delta h^3$ and using
$2\sum_i(\nabla_i h)h(\nabla_i h)=Z-hT+3bT/2$ gives
\[
 \Delta J_0=-3tJ_0+2(T-tuI)h+h(T-tuI)+Z+\tfrac32 bT .
\]
Since $|Z|\leq\sqrt t\,|X|$ and $|T|\leq t$, we get
$\|\Delta J_0\|=O(\epsilon)$. Apply \eqref{eq:rough} and take a
point where the sum in \eqref{eq:point} is at most its root mean square.
\end{proof}

\begin{proposition}\label{prop:fixed}
For each fixed $n$ the hypotheses of Theorem~\ref{thm:main}(ii) imply $S\ge2n+c_n$ for some $c_n>0$.
\end{proposition}
\begin{proof}
If $t\le1/2$, (6) and the estimates after (14) force $\delta_+=0$, hence $t=1/2$. If the proposition fails, we may therefore take a sequence with $t\to1/2$, including a constant sequence in case of equality. At points as in Proposition~\ref{prop:point}, choose principal frames. The arrays $h,D,Q$ are bounded by the identities in Section~2. Take a convergent subsequence in fixed dimension and work with its limiting arrays. Every quantity in \eqref{eq:point} is polynomial in these arrays and the scalar parameters, and vanishes in the limit.

The equation $h^3=w^2 h$, the trace condition and the norm give three eigenspaces $E_+,E_0,E_-$ with eigenvalues $w,0,-w$, each of dimension $n/3$. For unit vectors $x\in E_+$ and $y\in E_0$, write $D_y$ for contraction of $D$ with $y$ in one slot. The identity $X=0$ gives $D_y x\in E_-$. Since $R=0$ and $b=0$,
\[
 U(x,x,y,y)=-w^3/2,\qquad
 Q(x,x,y,y)=-w^3/2+wk/2=-wu/2 .
\]
The second equality uses Ricci commutation and $k=u/2$.

Pair the second derivative of $J_0$ in direction $y$ with $x\otimes x$. The three linear occurrences of $Q$ in the derivative of $h^3$ give $3w^2Q(x,x,y,y)$. The quadratic terms give
\[
 4\langle D_yx,D_yhx\rangle+2\langle hD_yx,D_yx\rangle=2w|D_yx|^2 .
\]
Consequently $0=2w^2Q(x,x,y,y)+2w|D_yx|^2$, and the bilinear map
\[
 E_+\times E_0\longrightarrow E_-,\qquad (x,y)\longmapsto
 \frac{\sqrt2}{w\sqrt u}D_y x
\]
preserves products of lengths. Identifying these three spaces with $\mathbb R^{n/3}$ gives a bilinear multiplication without zero divisors. By Bott and Milnor \cite[Corollary 1]{BM}, $n/3$ belongs to $\{1,2,4,8\}$. This contradicts $n\ge192$.
\end{proof}

\section{A pointwise bound for the first derivative}\label{sec:T}

We now consider all complete connected minimal hypersurfaces with constant $S\ge n$.
We keep the scale $|h|=1$ and pass to a connected two-sided cover if necessary.
The pointwise identities in (1)--(4) without their stable rank bounds, \eqref{eq:deltaD} and
\eqref{eq:divT} hold in this generality. Put
\[
 \rho=|2t-1|,\qquad \Lambda=|T|,\qquad \ell=\rho+\Lambda^2.
\]
The tensor $T$ is positive semidefinite with trace $t$, so
$t^2u\le\Lambda^2\le t^2$ and $\ell>0$.
We will prove a dimension-independent pointwise bound
\begin{equation}\label{eq:heatpoint}
 \ell\ge c>0 .
\end{equation}
Our argument proceeds by contradiction, beginning with a sequence
\begin{equation}\label{eq:vanish}
 \sigma=\inf_M\ell\longrightarrow0 .
\end{equation}
Then $t\to1/2$ and $n\to\infty$. We construct a probability measure
concentrated where $\ell$ is small. A cancellation in the equation for
the symmetric second derivative forces $\sigma=O(1/n)$. This gives
time for the heat equation to reduce the errors from integration
by parts. Section~\ref{sec:dimension} will rule out the sequence.

\subsection{Differential estimates}

By differentiating $|h|^2=1$ twice we have $h:Q=-T$ on the
original two slots. Also $|B|\le A_1=\langle h^2,T\rangle\le
\sqrt d\,\Lambda$. Thus the formula for $|Q|^2$ following (2) gives
\begin{equation}\label{eq:expQ}
 \Lambda^2\le |Q|^2\le \rho+6\sqrt d\,\Lambda,\qquad
 \ell\le C(\rho+d).
\end{equation}

In particular \eqref{eq:heatpoint} will give $\rho+d\ge c'$ as well.

View $D$ as a matrix with row $(i,j)$ and column $k$. Its operator
norm is bounded by $\sqrt\Lambda$ since $T=D^\top D$. Then
\begin{equation}\label{eq:expgrad}
 |\nabla T|\le 2\sqrt\Lambda\,|Q|,\qquad
 |\nabla\log\ell|\le \frac{4\Lambda^{3/2}|Q|}{\ell}
 \le C(\ell^{1/4}+d^{1/4})
\end{equation}
by \eqref{eq:expQ}. We claim that
\begin{equation}\label{eq:explap}
 \Delta\ell\le C\ell^{3/2}(1+\sqrt{d/\ell}).
\end{equation}
Indeed
\[
 \Delta\ell=2|\nabla T|^2+
 4\sum_p\tr\big(T(\nabla_p D)^\top\nabla_pD\big)
 +4\langle DT,\Delta D\rangle.
\]
The first two terms are at most $12\Lambda |Q|^2$ together. In
\eqref{eq:deltaD} write $gD$ for the componentwise product. Then
$|gD|^2\le36\sqrt d\,A_1\le36d\Lambda$, since
$|g_{ijk}|\le2(\lambda_i^2+\lambda_j^2+\lambda_k^2)$ and
$\lambda_i^2\le\sqrt d$. By $|DT|^2=\tr(T^3)\le\Lambda^3$,
\[
 |\langle DT,\Delta D\rangle|
 \le(\rho+3k+6\sqrt d)\Lambda^2.
\]
Using \eqref{eq:expQ} and $k\le u\le d\le1$ proves \eqref{eq:explap}.

The derivative of $d$ admits two useful estimates,
\begin{equation}\label{eq:expdg}
 |\nabla d|\le4\min\{\sqrt{dA_1},\ell^{1/4}d^{3/4}\},
 \qquad |P|\le\sqrt{\Lambda d}.
\end{equation}
Indeed $\nabla d/4$ and $P$ are contractions of $D$ with $h^3$
and $h^2$, respectively, and $|h^3|\le d^{3/4}$. The first
bound on $|\nabla d|$ follows by Cauchy--Schwarz on
$\sum_i\lambda_i^2\lambda_iD_{iik}$.

\subsection{Heat evolution from a point of small derivative moment}
\label{sec:heatweight}

Let $\mu$ be Riemannian volume and choose $x$ with $\ell(x)\le2\sigma$.
We use the minimal heat kernel $p_s$ from $x$, relative to $\mu$, for
\[
 \partial_s p_s=(\Delta-V)p_s,\qquad V=A(\sqrt\ell+d),
\]
where $A$ is a sufficiently large absolute constant.
It is smooth and positive for $s>0$ on the connected manifold.
Put $P_s f=\int_M p_s f\,d\mu$. We have $P_s1\le1$, as follows by
exhaustion with Dirichlet kernels since $V\ge0$.
For smooth bounded $f$ with bounded first derivative and Laplacian,
\[
 P_s f-f(x)=\int_0^s P_a((\Delta-V)f)\,da .
\]
Indeed $\operatorname{Ric}=(1-t-k)g-h^2$ is bounded below.
By \cite[Corollary~2.4, with $\alpha=0$]{BSheat} we can choose
$\psi_R\in C^\infty_c(M)$, $0\le\psi_R\le1$, eventually one on each
compact set, with $|\nabla\psi_R|+|\Delta\psi_R|\le 1/R$ after
passing to a subsequence. On a closed manifold take $\psi_R=1$.
Apply the identity first to $\psi_R f$ and then use dominated
convergence. All bounds needed for this limiting step may depend
on the individual manifold.

The potential serves two purposes. It controls the growth of $\ell$
and compensates for negative Ricci curvature where $d$ is large.
We claim that for an absolute constant $K$,
\[
 H=\ell^2\exp(K\sqrt d),\qquad (\Delta-V)H\le0.
\]
In fact, by \eqref{eq:expgrad} and \eqref{eq:explap},
$\Delta\ell^2/\ell^2\le C(\sqrt\ell+\sqrt d)$. By (1) and
\eqref{eq:expdg},
\[
 \Delta\sqrt d\le -2t\sqrt d+6\sqrt\ell,\qquad
 |\nabla\sqrt d|^2\le4A_1\le4\sqrt{d\ell}.
\]
In $\Delta H/H$ the mixed term is bounded in absolute value by
\[
 4K|\nabla\log\ell|\,|\nabla\sqrt d|
 \le4|\nabla\log\ell|^2+K^2|\nabla\sqrt d|^2 .
\]
The first term costs at most $C(\sqrt\ell+\sqrt d)$, the second
at most $4K^2\sqrt\ell$. Choose $K$ large to absorb the multiples of
$\sqrt d$ and then choose $A$ large to absorb those of $\sqrt\ell$.
This proves the claim and
\begin{equation}\label{eq:heatmom}
 P_s\ell^2\le 4e^K\sigma^2,\qquad
 P_sd^2\le C(\sigma^2+e^{-c s}).
\end{equation}
For the second bound use $\Delta d^2\le-8t d^2+56d A_1
\le -c d^2+C\ell^2$ and integrate the resulting differential
inequality.

Despite the killing, the mass stays bounded below as long as
$s\sqrt\sigma=o(1)$. Indeed $f=\exp(-B d)$ with $B$ large
depending on $A$ satisfies
\[
 (\Delta-V)f\ge f\big((4tB-A)d-12B\sqrt{\ell d}-A\sqrt\ell\big)
 \ge -C\sqrt\ell .
\]
Thus $P_s1\ge P_s f\ge e^{-B}-Cs\sqrt\sigma$ by
\eqref{eq:heatmom}.

\subsection{Bounded derivatives on complete hypersurfaces}

We shall integrate by parts against nonconstant probability densities. To justify taking limits, we first bound derivatives of the shape operator up to order three.

Indeed $|Q|$ is bounded by \eqref{eq:expQ}. Commuting the Laplacian as in \eqref{eq:comm-general} below and differentiating the Gauss equation shows that $\Delta Q$ and $\Delta\nabla Q$ are sums of metric terms and contractions of triples of derivatives of $h$, of total derivative orders at most two and three respectively. Thus $|\Delta Q|\le C_n$ and $|\Delta\nabla Q|\le C_n(1+|\nabla Q|)$, since a term of total order three contains at most one third derivative.

For $Y=|\nabla Q|^2$, the product rule yields
\[
 \Delta Y\ge2|\nabla^2 Q|^2-C_n(1+Y),\qquad
 \Delta |Q|^2\ge2Y-C_n .
\]
Set $F=(B+|Q|^2)Y$ with $B$ sufficiently large depending on $n$. The mixed term is bounded by $8|Q|Y|\nabla^2Q|\le Y^2+16|Q|^2|\nabla^2Q|^2$. Thus $\Delta F\ge c_n F^2-C_n$. Multiply by a smooth compactly supported cutoff $\psi_R^2$ with $0\le\psi_R\le1$, $\psi_R\to1$ and uniformly bounded gradient and Laplacian. At a positive maximum of $\psi_R^2F$, substituting $\nabla F=-2F\nabla\psi_R/\psi_R$ gives
\[
 0\ge c_n(\psi_R^2F)^2-C_n(1+\psi_R^2F)
\]
after multiplication by $\psi_R^2$. Letting $R\to\infty$ gives the required bound for $\nabla Q$.

\subsection{The equation for the symmetric second derivative}
\label{sec:heatU}

Put $s_0=L_0\log(1/\sigma)$ with $L_0$ a sufficiently large absolute
constant. Average the measures from \eqref{eq:heatmom} over
$s_0\le s\le 2s_0$ and normalize the result to a probability. From now
through Section~\ref{sec:dimension} write
\[
 \int F=\frac{\int_{s_0}^{2s_0}P_sF\,ds}
              {\int_{s_0}^{2s_0}P_s1\,ds},
 \qquad \|B\|^2=\int |B|^2,\qquad Z=\ell+d.
\]
Thus $P_s1$ is bounded below by an absolute positive constant and
$P_s Z^2=O(\sigma^2)$ throughout this interval. For every smooth scalar function with $|F|\le C Z$ and bounded gradient and Laplacian,
\begin{equation}\label{eq:heattest}
 \left|\int\Delta F\right|
 \le C'\left(\frac{\sigma}{s_0}+\sigma^{3/2}\right)
 =o(\sigma).
\end{equation}
Indeed $(P_sF)'=P_s(\Delta F-VF)$, and $V\le C\sqrt Z$.
In particular, the estimate uses no derivatives of the heat kernel.

First we control $C=\langle h,T\rangle$ and the cubic trace $b$.
By \eqref{eq:expQ}, $|Q|^2=O(Z)$. The pointwise bounds
\[
 |\Delta D|=O(Z^{3/4}),\qquad |\nabla T|=O(Z^{3/4}),
 \qquad |\Delta T|=O(Z)
\]
follow from \eqref{eq:deltaD}, the bound on $|gD|$ above, and
differentiation of $T=D^\top D$ using $\|D\|_{\op}\le\sqrt\Lambda$.
Thus
\[
 \Delta C=-tC+O(Z^{3/4}),\qquad
 |\nabla C|+|\nabla b|=O(Z^{3/4}).
\]
In the derivative of $C$ the contraction of $D$ with $T$ has norm
at most $\sqrt\Lambda\,|T|$, and $|\nabla b|\le3\sqrt{\Lambda d}$.
Since $C^2\le\ell$ and $b^2\le d$, apply \eqref{eq:heattest} to
$C^2$ and $b^2$ in succession. The first test gives
$2t\int C^2=O(\int Z^{5/4})+o(\sigma)=o(\sigma)$.
The second uses $\Delta b=-3tb+6C$ and yields
\begin{equation}\label{eq:heatb}
 \|C\|+\|b\|=o(\sqrt\sigma).
\end{equation}

The relevant fourth-order tensor is
\[
 R_* = U-3h\odot\big(h^2-(1+t)uI\big).
\]
Its coefficient of $h\odot I$ retains the contribution of ambient
curvature. We claim the pointwise identity with a uniform error
\begin{equation}\label{eq:heatR}
 \Delta R_*=(2-3t)R_*+6b\,h\odot h+O(Z^{3/4}).
\end{equation}
We give the contractions explicitly. Put $q=2-3t$ and use the
commutator \eqref{eq:comm-general} below on $D$. Two contractions
in that formula join the last slot of $Q$ to one of its first three
slots. They are
\begin{equation}\label{eq:heatcross}
 \sum_p Q_{pjkp}=-th_{jk},\qquad
 \sum_{p,l}h_{pl} Q_{pjkl}=(h^2-T-bh-kI)_{jk}.
\end{equation}
The first follows from symmetry of the first three slots and
$\Delta h=-th$. For the second, on the original two slots one
has $h:Q=-T$. The average of this contraction and the one displayed
is $h:U$, given in (3).

In $\nabla\Delta D$ the constant term from \eqref{eq:deltaD} is
$(1-2t+3k)Q$. The Ricci action on the last slot contributes
$(1-t-k)Q$ and the action of $-h^2$. For the old slot $i$ in
$D_{ijk}$ the two curvature actions combine to give
\[
 2\sum_{p,l}\big[k(g_{pa}g_{il}-g_{pl}g_{ia})+
           h_{pa}h_{il}-h_{pl}h_{ia}\big]Q_{pjkl}
\]
in $(\Delta Q)_{ijka}$, with $g$ the metric. By \eqref{eq:heatcross}
the two terms involving $g_{pl}$ and $h_{pl}$ give
\[
 2tk g_{ia}h_{jk}-2h_{ia}(h^2-T-bh-kI)_{jk}.
\]
The other terms cost $O((k+\sqrt d)|Q|)=O(Z^{3/2}+Z)$,
as do $2k Q$ and the action of $-h^2$.

To bound the remaining terms, view each $\lambda_i$ in
\eqref{eq:deltaD} as the action of $h$ on the corresponding slot
before differentiating. When the derivative falls on $D$, the two
actions of $h$ cost at most $C\sqrt d\,|Q|$. Otherwise we obtain two
copies of $D$ and one of $h$, joined by two single contractions.
The divergence of curvature acting on $D$ gives the same type
of term by contracted Bianchi and
$\operatorname{Ric}=(1-t-k)g-h^2$.
If the two copies of $D$ are adjacent, contracting them gives
$DD^\top$ up to permutation, of norm $|D^\top D|=\Lambda$.
The remaining action of $h$ costs at most $d^{1/4}\Lambda$.
If $h$ is in the middle, we have
\[
 |DhD^\top|^2=\tr(ThTh)
 \le\|T\|_{\op}\tr(Th^2)\le\Lambda A_1=O(Z^{3/2}).
\]
Collect the three old slots and symmetrize to obtain
\begin{equation}\label{eq:heatU}
 \Delta U=qU-6h\odot(h^2-T-bh-kI)+6tk\,h\odot I
              +O(Z^{3/4}).
\end{equation}

On the other hand $\Delta h^2=-2th^2+2T$ and
$|\nabla h^2|^2\le4A_1$. The product rule therefore gives
\[
 \Delta(3h\odot h^2)=-9t\,h\odot h^2+6h\odot T+O(Z^{3/4}),
\]
since contracting the derivative slot of $D$ against $\nabla h^2$
costs at most $\sqrt\Lambda\,|\nabla h^2|$. Subtracting this identity
from \eqref{eq:heatU} cancels $6h\odot T$. The coefficient of
$h\odot h^2$ is $-6+9t=-3q$. Finally
$6k(1+t)=3(1+t)u(q+t)$, proving \eqref{eq:heatR}.

Now $|R_*|^2=O(Z)$ and $q\to1/2$. Apply \eqref{eq:heattest}
to $|R_*|^2$. By \eqref{eq:heatb} and \eqref{eq:heatR},
\[
 2\|\nabla R_*\|^2+2q\|R_*\|^2
 \le o(\sigma)+12\|b\|\|R_*\|+O\left(\int Z^{5/4}\right)
 =o(\sigma).
\]
Contract with $h$. By (3) and
$6(h\odot L):h=L+\langle h,L\rangle h+4h^2L$ for symmetric
$L$ commuting with $h$,
\[
 h:R_* = -(T-tuI)-bh-2h^4+2(1+t)u h^2.
\]
As $|h^4|\le d$, we have proved
\begin{equation}\label{eq:heatT}
 \|T-tuI\|+\|R_*\|=o(\sqrt\sigma).
\end{equation}

We can now compare $\sigma$ with the dimension. The preceding
estimate implies $\int\Lambda^2=t^2u+o(\sigma)$. Testing $d$ in
\eqref{eq:heattest} gives
\[
 4t\int d\le12\int A_1+o(\sigma)
 \le12\left(\int\Lambda^2\int d\right)^{1/2}+o(\sigma).
\]
Thus $\int d=O(u)+o(\sigma)$ and
$\|U\|^2=O(u)+o(\sigma)$ by the definition of $R_*$.
The formula for $|Q|^2-|U|^2$ after (2) gives the same bound for
$\|Q\|^2$. Since $t\rho\le |Q|^2+3kt+9A_1$, this yields
\[
 \sigma\le\int\ell=\rho+\int\Lambda^2=O(u)+o(\sigma).
\]
In particular
\begin{equation}\label{eq:heatUscale}
 c_1 u\le \sigma\le C_1 u,
\end{equation}
where the lower bound follows from $\ell\ge t^2u$.

\subsection{The logarithmic derivative of the heat kernel}

It remains to control the logarithmic derivative. Set $z=\log p_s$,
$v_s=\nabla z$ and $I(s)=P_s|v_s|^2$. Since
$\partial_s z=\Delta z+|v_s|^2-V$, the Bochner formula gives
\[
 (\partial_s-\Delta)(p_s|v_s|^2)=
 -p_s\big(2|\nabla^2 z|^2+(2\operatorname{Ric}+Vg)(v_s,v_s)
                    +2\langle v_s,\nabla V\rangle\big).
\]
Here $2\operatorname{Ric}+Vg\ge c g$ for $A$ large, by
$\|h^2\|_{\op}\le\sqrt d$. Also \eqref{eq:expgrad},
\eqref{eq:expdg} and \eqref{eq:heatmom} give
\[
 P_s|\nabla V|^2\le C P_s\big(\ell^{3/2}+\ell\sqrt d+d\sqrt{d\ell}\big)
 \le C(\sigma^{3/2}+e^{-c s}).
\]
To justify the integral estimate without a boundary condition at
infinity, write $\psi=\psi_R$ and set
\[
 I_R=P_s(\psi^4|v_s|^2),\quad
 J_R=P_s(\psi^2|v_s|^2),\quad
 H_R=P_s(\psi^4|\nabla^2z|^2).
\]
Since $|\Delta\psi^4|\le C\psi^2/R$ for $R\ge1$, integration of
the pointwise formula yields
\[
 I_R'\le-2 H_R-cI_R+C P_s|\nabla V|^2+(C/R) J_R.
\]
Integrating $\operatorname{div}(p_s\psi^2 v_s)$ gives
$J_R\le\sqrt{n H_R}+(2/R)\sqrt{J_R}$, as $P_s1\le1$.
Thus $J_R\le 2\sqrt{nH_R}+4/R^2$. Substituting this bound for the
last term, and using $I_R\le J_R$ to bound $H_R$ from below, gives
\[
 I_R'\le -c I_R^2/n-cI_R+C(\sigma^{3/2}+e^{-c s})+C n/R^2.
\]
The quadratic term gives $I_R(1)\le Cn$ without any initial estimate.
Indeed above a sufficiently large multiple of $n$,
$(1/I_R)'\ge c'/n$, and the derivative of $I_R$ is negative at the threshold.
The linear term then gives
$I_R(s)\le C(n e^{-c'' s}+\sigma^{3/2}+n/R^2)$ for $s\ge1$
and some $c''>0$. Fatou's lemma as $R\to\infty$ yields
$I(s)\le C(n e^{-c'' s}+\sigma^{3/2})$.
By \eqref{eq:heatUscale}, taking $L_0$ sufficiently large in the
definition of $s_0$ gives $I(s)=o(u)$ uniformly on
$[s_0,2s_0]$. This choice is consistent with the preceding estimates,
which held for every sufficiently large fixed $L_0$.
Let $W$ denote the density of our time-averaged probability with
respect to $\mu$. By Cauchy--Schwarz in time,
\begin{equation}\label{eq:heatfisher}
 \|\nabla\log W\|^2
 \le \frac{\int_{s_0}^{2s_0} I(s)\,ds}
          {\int_{s_0}^{2s_0} P_s1\,ds}=o(u).
\end{equation}

Put $v=\nabla\log W$. For a bounded smooth vector field $Y$ with bounded divergence, inserting $\psi_R$ and passing to the limit by \eqref{eq:heatfisher} gives
\[
 \int\operatorname{div}Y=-\int\langle v,Y\rangle .
\]
All fields to which we apply this formula below satisfy these bounds for each fixed manifold. Derivatives of $h$ through order three suffice, using the commutator identities for Laplacians.

Set $w=\sqrt{3u/2}$ as before.

\begin{proposition}\label{prop:T}
Along the sequence \eqref{eq:vanish}, in the probability just
constructed, we have
\begin{align}
 \|T-tuI\|+\|b\|+\|X\|&=o(\sqrt u),\label{eq:Tsmall}\\
 \int d&=(3/2+o(1))u,\qquad\|R\|=o(1).\label{eq:dsmall}
\end{align}
\end{proposition}
\begin{proof}
The estimates for $T$ and $b$ follow from \eqref{eq:heatb},
\eqref{eq:heatT} and \eqref{eq:heatUscale}. The definition of $R$
and $\int d=O(u)$ give $\|R\|=O(\sqrt u)$. It remains to identify
the leading term of the fourth moment and to estimate $X$.
Since $\operatorname{div}h=0$, integration by parts gives
\[
 \left|\int h:\nabla P\right|
 \le\|\nabla\log W\|\,\|hP\|=o(u).
\]
Indeed $|hP|\le d^{1/4}\sqrt{\Lambda d}\le Z$ and
$\|Z\|=O(u)$. It follows from (4), \eqref{eq:heattest} and
$A_1=\langle T,h^2\rangle$ that
\[
 \int G=\int d-(1-t)u+o(u),\qquad
 4t\int d=5\int F+3\int G+o(u),\qquad
 \int A_1=tu+o(u).
\]
Inserting $F=2A_1-G$ gives $(4t+2)\int d=(8t+2)u+o(u)$.
Thus $\int d=(3/2+o(1))u$ and $\int F=o(u)$.
The definition of $X$ and
$3F=\sum_{ijk}(\lambda_i+\lambda_j+\lambda_k)^2D_{ijk}^2$
give $\|X\|=o(\sqrt u)$.
\end{proof}

\section{Concentration at the three Cartan curvatures}\label{sec:clusters}

By Proposition~\ref{prop:T}, the putative sequence with $S/n\to2$
satisfies
\begin{equation}\label{eq:weakjet}
 t\to\tfrac12,\qquad
 \|R\|+\|v\|=o(1),\qquad
 \|b\|+\|X\|+\|T-tuI\|=o(\sqrt u).
\end{equation}
We also have $\int d=(3/2+o(1))u$. The matrix argument below needs
second derivatives of size $o(u)$. To gain this factor we identify
a limiting distribution of principal curvatures, then modify the
cubic polynomial outside the support of that distribution.

Write $z_i=\lambda_i/w$. Consider two probabilities, defined by
averaging with the weighted probability of Section~\ref{sec:T},
\[
 \zeta_n=\int\frac1n\sum_i\delta_{z_i},\qquad
 \pi_n=\int\frac1t\sum_{i,j,k}D_{ijk}^2\,\delta_{(z_i,z_j,z_k)} .
\]
The second is symmetric in its three coordinates. These measures
are independent of the choice of frame within a principal space,
since we sum squared norms over the corresponding blocks.

\begin{lemma}\label{lem:clusters}
Under the estimates of Proposition~\ref{prop:T}, the measures $\pi_n$ converge weakly to the
uniform probability on the six permutations of $(-1,0,1)$.
The measures $\zeta_n$ converge to the common marginal of this law.
\end{lemma}
\begin{proof}
We have $\int z^2\,d\zeta_n=2/3$. The fourth moment satisfies
\begin{equation}\label{eq:fourth}
 \limsup_n\int z^4\,d\zeta_n\leq\tfrac23 .
\end{equation}
Indeed $\int z^4\,d\zeta_n=(u/w^4)\int d=2/3+o(1)$. Each coordinate
marginal of $\pi_n$ differs from $\zeta_n$ in total variation by
at most $\sqrt n\,\|T-tuI\|/t=o(1)$.
These bounds give tightness. Along a weakly convergent subsequence
write $\pi$ for the limiting joint law and $\zeta$ for its common
marginal. Uniform integrability of the second moment of $\zeta_n$
and lower semicontinuity of the fourth give
\[
 \int z^2\,d\zeta=2/3,\qquad \int z^4\,d\zeta\leq2/3 .
\]

Write $(x,y,z)$ for a triple with law $\pi$. Since
$3\int F\leq 2\|X\|^2+(9/2)t\|b\|^2=o(u)$, the mean square of
the coordinate sum under $\pi_n$ is $3\int F/(tw^2)=o(1)$.
Thus $x+y+z=0$ almost surely. On this plane,
$x^4+y^4+z^4=(x^2+y^2+z^2)^2/2$, whence
\[
 \tfrac23\geq \mathbb E x^4
   =\tfrac16\mathbb E(x^2+y^2+z^2)^2\geq\tfrac23 .
\]
Equality implies $x^2+y^2+z^2=2$ almost surely. Consequently
the three coordinates are the roots, counted with multiplicity,
of $s^3-s-\gamma=0$ with $\gamma=xyz$.

We now eliminate the possible variation of $\gamma$.
Take a smooth function $g$ whose derivative is compactly supported
and equals $s^5$ for $|s|\leq2$. Integrating
$\Delta\operatorname{tr} g(h/w)$ gives
\begin{equation}\label{eq:sixthtest}
 \int xg'(x)\,d\zeta_n(x)
   =\frac23\int\frac{g'(x)-g'(y)}{x-y}\,d\pi_n(x,y,z)+o(1).
\end{equation}
The quotient on the diagonal denotes $g''(x)$. Indeed the linear
term in the Laplacian is $-t\sum_i z_i g'(z_i)$, and the quadratic
term is $w^{-2}\sum_{ijk} (g')^{[1]}(z_i,z_j) D_{ijk}^2$,
where the superscript denotes the first divided difference.
This follows first by differentiating polynomials under the trace,
then by approximation in $C^2$ on the spectral interval for each
fixed $n$. Division by $nt$ gives \eqref{eq:sixthtest}. Indeed, integration by parts with the weight contributes an error at most
\[
 \frac{\|\nabla\log W\|}{nt}\,
 \|\nabla\tr g(h/w)\|
 \le\frac{\sqrt{nt}\,\sup|g'|}{ntw}\|\nabla\log W\|=o(1).
\]

Both integrands are bounded and continuous, so the identity passes
to the weak limit. All three coordinates have absolute value below
$2$. The left side in the limit is
$\mathbb E x^6=2/3+\mathbb E\gamma^2$, since $x^3=x+\gamma$
and the three coordinates sum to zero. For the right side the
average over the three unordered pairs is determined by
\[
 \sum_{\rm cyc}(x^4+x^3y+x^2y^2+xy^3+y^4)=4-2+1=3 .
\]
Indeed $x^4+y^4+z^4=2$, $\sum_{\rm cyc}x^3(y+z)=-2$ and
$x^2y^2+y^2z^2+z^2x^2=1$. Thus the right side is $2/3$,
forcing $\gamma=0$. Symmetry identifies $\pi$ uniquely and
proves convergence of the full sequence.
\end{proof}

Choose $\tau_n\downarrow0$ slowly enough that, with
\[
 I_s=\{i: |z_i-s|\leq \tau_n\}\quad(s=-1,0,1),
\]
the integrated mass of triples missing one of the three clusters
tends to zero. This follows by first fixing the radius and then
using a diagonal sequence in Lemma~\ref{lem:clusters}.
We write $I_-,I_0,I_+$ for the three sets and call a triple mixed
if it has one index in each. In particular
\begin{equation}\label{eq:discard}
 \int\sum_{(i,j,k)\ \mathrm{not\ mixed}}D_{ijk}^2=o(1).
\end{equation}
Let $s_i$ denote the center of the cluster of $i$, and set $s_i=0$
outside the clusters. Put $S_0=\operatorname{diag}(s_i)$.

\subsection{A smooth truncation of the cubic polynomial}

Choose $\varphi\in C_c^\infty(\mathbb R)$ equal to $s^3-s$
for $|s|\leq2$, and put
\[
 \mathcal J=w^3\varphi(h/w).
\]
The cutoff is fixed as $n$ varies. Its derivatives as a matrix
function can be written using divided differences, understood by
continuity when some arguments coincide. In a principal frame,
\begin{align}
 \mathcal J_{ij;a}&=w^2\varphi^{[1]}(z_i,z_j)D_{ija},\notag\\
 \mathcal J_{ij;ac}
   &= w^2\varphi^{[1]}(z_i,z_j)Q_{ijac}
   \notag\\
   &\quad + w\sum_l\varphi^{[2]}(z_i,z_l,z_j)
       (D_{ila}D_{jlc}+D_{ilc}D_{jla}).
 \label{eq:jet}
\end{align}
For monomials these are the product rules for matrix powers.
Polynomial approximation in $C^2$ on a fixed spectral interval
proves the smooth case in each dimension, since the divided
differences converge uniformly there. We will also use
\begin{equation}\label{eq:simplex}
 \varphi^{[2]}(x,y,z)=
 \int_{\substack{a,b\geq0\\a+b\leq1}}
 \varphi''(ax+by+(1-a-b)z)\,da\,db .
\end{equation}
This follows by integrating twice. In particular, Fourier inversion
of $\varphi''$ writes this divided difference as an integral of
products of three functions of modulus one, one in each variable,
against a complex measure of bounded total variation. The bound
depends only on the fixed cutoff since its second derivative has
integrable Fourier transform.

\begin{lemma}\label{lem:truncated}
Under the estimates of Proposition~\ref{prop:T} we have
\[
 \|\mathcal J\|+\|\nabla \mathcal J\|+\|\nabla^2 \mathcal J\|=o(u).
\]
\end{lemma}
\begin{proof}
The first two bounds follow from Lemma~\ref{lem:clusters} since
\[
 \|\mathcal J\|^2=nw^6\int\varphi(x)^2\,d\zeta_n,\qquad
 \|\nabla \mathcal J\|^2=w^4t\int|\varphi^{[1]}(x,y)|^2\,d\pi_n .
\]
Both integrands are bounded and vanish on the respective limiting
supports. The estimate \eqref{eq:rough} requires one adjustment for the weighted measure. Write $v=\nabla\log W$. The two integrations by parts in its proof introduce terms bounded by
\[
 \big\||v|\,|\nabla B|\big\|\,(\|\nabla^2 B\|+\|\Delta B\|).
\]
Indeed, the first integration pairs $\nabla B$ against $\Delta\nabla B$ and the second pairs $\nabla B$ against $\nabla\Delta B$ after commuting. Each differentiation of $W$ therefore leaves one factor of $\nabla B$. By Young's inequality we obtain
\[
 \|\nabla^2 B\|^2\le C\left(\|\Delta B\|^2+\|\nabla B\|^2+
  \|\nabla B\|\|B\|+\big\||v|\,|\nabla B|\big\|^2\right).
\]
For $B=\mathcal J$ we have $|\nabla\mathcal J|\le C_\varphi w^2\sqrt t=O(u)$ pointwise by \eqref{eq:jet}. Thus the final product norm is $o(u)$ since $\|v\|=o(1)$, and it suffices to show $\|\Delta \mathcal J\|=o(u)$.
Tracing \eqref{eq:jet} gives
\[
 \Delta \mathcal J=-tw^3\operatorname{diag}(z_i\varphi'(z_i))+2w\,K_D,
 \qquad
 (K_D)_{ij}=\sum_{l,k}\varphi^{[2]}(z_i,z_l,z_j)D_{ilk}D_{jlk}.
\]
The diagonal matrix in the first term differs from $2S_0$ by
$o(\sqrt n)$ in $L^2$ Frobenius norm. Indeed the difference is
uniformly small entrywise on the clusters, and the mean proportion
of indices outside them tends to zero by the marginal estimate in
the proof of Lemma~\ref{lem:clusters} and \eqref{eq:discard}.

To estimate $K_D$, regard $D$ as a matrix with row $i$ and column
$(l,k)$, so $DD^\top=T$. Write $D^\circ$ for the matrix obtained
by keeping just the mixed triples. For any matrix field $A$ use
\[
 [A]_4=\left(\int\operatorname{tr}((AA^*)^2)\right)^{1/4}.
\]
We have $[D]_4=O(u^{1/4})$ since $\|T-tuI\|=o(\sqrt u)$.
We claim that $[D-D^\circ]_4=o(u^{1/4})$.
Separate the removed entries by their row class, one of the
three clusters or the complement. In each class the removed
matrix $A$ is obtained from $D$ by a row projection $P_0$ and
a column projection, so $H=AA^\top\leq P_0 T P_0$.
By \eqref{eq:discard}, $\int\operatorname{tr}H=o(1)$.
It follows that
\[
 \|H\|^2\leq\int\operatorname{tr}(HT)
   \leq tu\int\operatorname{tr}H+\|H\|\,\|T-tuI\|
   =o(u)+o(\sqrt u)\|H\|.
\]
This gives $[A]_4^4=o(u)$ and proves the claim by summing the
four classes.

In particular, $\|D^\circ(D^\circ)^\top-tuI\|=o(\sqrt u)$.
Here and below the product estimate is
$\|A L^*\|\leq[A]_4[L]_4$, by Cauchy--Schwarz on the two
Gram matrices and then on the base manifold. The same estimate
and \eqref{eq:simplex} give
\[
 \|K_D-K_{D^\circ}\|\leq
 C_\varphi [D-D^\circ]_4\big([D]_4+[D^\circ]_4\big)=o(\sqrt u).
\]
In fact each separated product in the Fourier integral acts by
unitary diagonal multipliers on the rows and columns and hence
preserves the fourth norms.

For the retained triples the multiplier is exactly $z_i+z_l+z_j$.
Replacing each by its cluster center costs $O(\tau_n)[D^\circ]_4^2$
in $L^2$ Frobenius norm, again by the product estimate.
If both triples $(i,l,k)$ and $(j,l,k)$ are mixed, then $s_i=s_j$
and $s_l+s_k=-s_i$. Symmetry in $l,k$ therefore replaces
$s_i+s_l+s_j$ by $3s_i/2$ in the sum. We obtain
\[
 \left\|K_D-\tfrac32tu S_0\right\|=o(\sqrt u).
\]
The two leading terms of $\Delta \mathcal J$ cancel because $2w^2=3u$.
This proves the lemma.
\end{proof}

\section{Random matrices from the three clusters}\label{sec:matrices}

By \eqref{eq:weakjet}, \eqref{eq:discard} and
Lemma~\ref{lem:truncated}, for each $n$ there is a point where
\begin{equation}\label{eq:Tclose}
 \begin{aligned}
  |R|&=o(1),\quad |b|+|T-tuI|=o(\sqrt u),\quad |\nabla^2 \mathcal J|=o(u),\\
  \sum_{(i,j,k)\ \mathrm{not\ mixed}}D_{ijk}^2&=o(1).
 \end{aligned}
\end{equation}
Indeed the sum of the squares in the first line divided by the
respective squared scales, plus the last line, has mean $o(1)$.
Work in a principal frame there. Put $d_s=|I_s|$. By symmetry
each cluster contributes one third of the mixed mass in the first
slot. Hence
\[
 t/3+o(1)=\sum_{i\in I_s} T_{ii}=tu d_s+o(1),
 \qquad d_s=n/3+o(n).
\]
The trace error here is at most $\sqrt n\,|T-tuI|$.

For $i\in I_+$ form the $d_-$ by $d_0$ matrices
\[
 (M_i)_{la}=\frac{\sqrt2}{w\sqrt u}D_{ila},
 \qquad l\in I_-,\quad a\in I_0 .
\]
Pad with zeros to square size $d_*=\max(d_-,d_0)$. Write
$\widehat M_i$ for the matrix with all $n$ rows allowed and the
same $d_*$ columns, including the zero columns. Throughout this
section use
\[
 f(L)=\|L\|_{\rm F}/\sqrt{d_*},\qquad
 \nu(L)=\|L\|_1/d_* ,
\]
where $\|\cdot\|_{\rm F}$ is the Frobenius norm and $\|\cdot\|_1$
the sum of singular values. Thus $\nu(L)\leq f(L)$ for square
matrices of size $d_*$ and $\nu(L^\top N)\leq f(L)f(N)$ also for
rectangular factors, by trace duality and Cauchy--Schwarz.

Take independent uniform signs $\sigma_i$ and put
\[
 x_i=\sigma_i/\sqrt{d_+},\qquad
 M(x)=\sum_{i\in I_+}x_i M_i,\qquad
 \widehat M(x)=\sum_{i\in I_+}x_i\widehat M_i.
\]
Let $x'$ be an independent copy of $x$. Signs ensure that the
diagonal weights $x_i^2$ are deterministic. This separates the
first moment, controlled by $T$, from the off-diagonal second
derivatives.

\begin{proposition}\label{prop:mat}
The random matrices satisfy
\begin{align}
 \E \nu(M(x)^\top M(x)-I)&=o(1),\label{eq:almostiso}\\
 \E \nu(M(x)^\top M(x')+M(x')^\top M(x))&=o(1).
 \label{eq:almostanti}
\end{align}
\end{proposition}
\begin{proof}
On the columns indexed by $I_0$,
\[
 \E M(x)^\top M(x)=\frac{T|_{I_0}-H}{w^2u d_+}.
\]
Here $T|_{I_0}$ denotes the principal block and $H$ is the Gram
matrix from the pairs $(i,l)$ outside
$(I_+\times I_-)\cup(I_-\times I_+)$. The two ordered mixed
blocks contribute equally by symmetry. We have $H\geq0$ and
$\tr H=o(1)$ by \eqref{eq:Tclose}. The scalar
$t/(w^2d_+)$ tends to one and $1/(w^2u d_+)=O(n)$.
Using \eqref{eq:Tclose}, the trace bound on $H$ and the
$o(n)$ possible zero columns gives
\begin{equation}\label{eq:firstmoment}
 \nu(\E M(x)^\top M(x)-I)=o(1).
\end{equation}

For $i,j\in I_+$ and $a,c\in I_0$ multiply \eqref{eq:jet} by
$2/(w^3u)$. The sum in that identity becomes a weighted version of
$M_i^\top M_j+M_j^\top M_i$ with all rows allowed and weights
$\varphi^{[2]}(z_i,z_l,z_j)$. We contract in $i,j$ with $x_i x'_j$
or with $x_i x_j$ followed by subtraction of the expectation.

First remove the weights. Independence of the signs gives
\[
 \E f(\widehat M(x))^2
 =\frac{2}{w^2u d_+d_*}
 \sum_{i\in I_+,\,a\in I_0,\,l} D_{ila}^2=O(1).
\]
The same bound holds if each summand $x_i\widehat M_i$ is multiplied
by a complex scalar of modulus at most one and the matrices are
restricted to any common set of rows. If we take only rows outside
$I_-$ the bound improves to $o(1)$ by \eqref{eq:Tclose}.
Use the separated integral for $\varphi^{[2]}$ in
\eqref{eq:simplex}. Each factor in the $i$ or $j$ variable
modifies the corresponding sign coefficient by a phase, and
the factor in $l$ acts by a unitary diagonal matrix. The product
inequality for $\nu$ and Cauchy--Schwarz therefore discard all rows
outside $I_-$ at cost $o(1)$ in expected normalized trace norm.
On the retained rows the coefficient is $z_i+z_l+z_j$.
Replacing the three variables separately by $1,-1,1$ costs
$O(\tau_n)$ by the same product estimate, since each replacement
inserts a multiplier bounded by $\tau_n$. These estimates apply
also with $x'=x$, and centering costs at most a factor two by convexity.

It remains to bound the scaled difference between $\mathcal J_{ij;ac}$
and the first term on the right of \eqref{eq:jet}.
In $Q_{ijac}$ the part other than $R_{ijac}$ vanishes unless
$i=j$ and $a=c$, by the diagonal form of $h,L$, the disjoint
index sets and Ricci commutation. Its entries are then
\[
 \tfrac12(\lambda_i L_{aa}+\lambda_a L_{ii})
 +\tfrac12(\lambda_i-\lambda_a)(k+\lambda_i\lambda_a)=O(w^3).
\]
After multiplication by $2\varphi^{[1]}(z_i,z_j)/(wu)$
these entries are $O(1)$. They disappear in the centered contraction,
and each diagonal output of the independent contraction has
second moment $O(1/d_+)$.

The remaining scaled array $A_{ijac}$, from $\mathcal J_{ij;ac}$ and
$R_{ijac}$, has total Euclidean norm at most
\[
 \frac{2}{w^3u}\big(|\nabla^2 \mathcal J|+C_\varphi w^2 |R|\big)
     =o(n^{3/2})
\]
by \eqref{eq:Tclose}. The independent contraction has expected
squared $f$-norm $|A|^2/(d_*d_+^2)=o(1)$. The centered same-vector
contraction costs at most twice this amount, since the two distinct
sign indices can pair in just two orders. As $\nu\leq f$, these
estimates give \eqref{eq:almostanti} and show that
$2(M(x)^\top M(x)-\E M(x)^\top M(x))$ tends to zero in expected
normalized trace norm. Now apply \eqref{eq:firstmoment}.
\end{proof}

\section{A dimension obstruction from products of three matrices}
\label{sec:dimension}

The matrices in Proposition~\ref{prop:mat} have one further property.
Their second moment in the space of matrices is spread over
approximately $d_*$ directions. A single matrix and a product of
three matrices detect opposite signs of the same self-adjoint map.
We compare their contributions to its Hilbert--Schmidt norm.

\begin{lemma}\label{lem:average-anticommutation}
Let $\mathcal H_d$ be the real $d$ by $d$ matrices with inner product
$\langle X,Y\rangle=d^{-1}\operatorname{tr}(X^\top Y)$ and norm $f$.
For a random matrix $M$ let
\[
 P X=\mathbb E\langle M,X\rangle M .
\]
Use $\operatorname{Tr}$ and $\|\cdot\|_{\rm HS}$ for the trace and
Hilbert--Schmidt norm on endomorphisms of $\mathcal H_d$.
There is no sequence of pairs $(M,O)$ as $d\to\infty$ with $O$
orthogonal and
\begin{align}
 \|P\|_{\rm HS}^2&\leq(1+o(1))/d,\qquad
 \|\mathbb E MM^\top\|_{\rm op}=O(1),\label{eq:spread}\\
 \mathbb E f(M-O)^2
     &+\mathbb E f(O^\top O'+(O')^\top O)^2=o(1),\label{eq:nearwords}
\end{align}
where $O'$ is an independent copy of $O$.
\end{lemma}

\begin{proof}
Assume such a sequence exists. Then $\E f(M)^2=1+o(1)$
by \eqref{eq:nearwords}. Define the self-adjoint map
\[
 C X=\mathbb E M X^\top M .
\]
Indeed $\operatorname{tr}(Y^\top M X^\top M)$ is symmetric in $X,Y$,
and Cauchy--Schwarz gives
\[
 |\langle Y,C X\rangle|\leq
   (\mathbb E f(Y^\top M)^2)^{1/2}(\mathbb E f(X^\top M)^2)^{1/2}
   \leq \|\mathbb E MM^\top\|_{\rm op}\, f(Y) f(X).
\]
Thus $\|C\|_{\rm op}=O(1)$. The entries of $P$ in the orthonormal
basis $\sqrt d\,E_{ab}$ are $d^{-1}\mathbb E M_{ab}M_{ij}$,
while those of $C$ are $\mathbb E M_{aj}M_{ib}$. Hence
\begin{equation}\label{eq:reshuffle}
 \|C\|_{\rm HS}^2=d^2\|P\|_{\rm HS}^2
 \leq(1+o(1))d .
\end{equation}

Write $X\simeq Y$ for
$\mathbb E f(X-Y)^2=o(1)$. Multiplication on either side by
any orthogonal matrix preserves this relation. Taking independent copies of $(M,O)$ at distinct indices gives
\[
 O_i^\top O_j\simeq-O_j^\top O_i,\qquad
 O_i O_j^\top\simeq-O_j O_i^\top,\qquad
 O_i O_j^\top O_i\simeq-O_j .
\]
The second relation follows by multiplying the first on the left
and right by $O_i$ and $O_i^\top$, respectively.
For four independent samples indexed by $i,j,k,l$ put
$W=O_jO_k^\top O_l$. Then
\begin{align*}
 O_i W^\top O_i
  &=(O_i O_l^\top O_i)(O_i O_k^\top O_i)^\top
    (O_i O_j^\top O_i)\\
  &\simeq -O_l O_k^\top O_j
   \simeq O_k O_l^\top O_j
   \simeq -O_k O_j^\top O_l
   \simeq W .
\end{align*}

Consequently
\[
 \mathbb E\langle O_j,C O_j\rangle=-1+o(1),\qquad
 \mathbb E\langle W,C W\rangle=1+o(1).
\]
In fact, for either orthogonal test $X=O_j,W$, independence
lets us use $M_i$ in $C$. Replacing $M_i$ by $O_i$ changes
the expected pairing by at most
$\mathbb E[f(M_i-O_i)(f(M_i)+1)]=o(1)$.
In the tests themselves we can replace $O_j$ by $M_j$, since
$\|C\|_{\rm op}=O(1)$ and $\mathbb E f(M_j-O_j)^2=o(1)$.

Let $Q$ be the second moment defined as for $P$ with $M_j O_k^\top O_l$
in place of $M$. Conditional on $O_k,O_l$ this is an orthogonal
conjugate of $P$ on $\mathcal H_d$, since right multiplication
by $O_k^\top O_l$ is an isometry. Thus
$\|Q\|_{\rm HS}\leq\|P\|_{\rm HS}$ and
$\|Q-P\|_{\rm HS}^2\leq 2\|P\|_{\rm HS}^2$
because $\operatorname{Tr}(PQ)\geq0$. The two pairings now give
\[
 2+o(1)=\operatorname{Tr}\big(C(Q-P)\big)
 \leq \|C\|_{\rm HS}\|Q-P\|_{\rm HS}
 \leq \sqrt2+o(1)
\]
by \eqref{eq:reshuffle}, a contradiction.
\end{proof}

\begin{proof}[Exclusion of the sequence in \eqref{eq:vanish}]
Take $d=d_*$ and write $N=M(x)$, $N'=M(x')$.
Choose orthogonal polar factors $O,O'$ by the same rule.
For singular values $s\geq0$ we have $(s-1)^2\leq |s^2-1|$, so
\eqref{eq:almostiso} gives $\E f(N-O)^2=o(1)$. The identity
\[
 N^\top N'-O^\top O'=(N-O)^\top O'+N^\top(N'-O')
\]
and the product inequality for $\nu$ show that the left side tends
to zero in expected normalized trace norm. Consequently
\eqref{eq:almostanti} gives
$\E\nu(O^\top O'+(O')^\top O)=o(1)$. This matrix has operator norm
at most two, so its expected squared $f$-norm is also $o(1)$.

Consider the matrices
\[
 G=(\langle M_i,M_j\rangle)_{i,j\in I_+},\qquad
 \Sigma=\E NN^\top .
\]
As in the first moment calculation \eqref{eq:firstmoment}, the two
ordered mixed blocks contribute equally to each principal block of
$T$. Thus in positive semidefinite order,
\begin{equation}\label{eq:rowcov}
 0\leq G\leq\frac{T|_{I_+}}{w^2u d_*},\qquad
 0\leq\Sigma\leq\frac{T|_{I_-}}{w^2u d_+},
\end{equation}
padding the second bound with zeros if necessary. By
\eqref{eq:Tclose} the two upper bounds differ from identity
matrices by $o(\sqrt d)$ in Frobenius norm. Indeed the error from
$T-tuI$ is $o(\sqrt n)$, the scalar factors
$t/(w^2d_*)$ and $t/(w^2d_+)$ tend to one, and $o(d)$ entries
may be padded on the diagonal. In particular
$\|G\|_{\rm F}^2\leq(1+o(1))d$ by eigenvalue monotonicity.

Let $P_N$ be the second moment on $\mathcal H_d$ defined by $N$.
Independence of the signs gives
$P_N X=d_+^{-1}\sum_i\langle M_i,X\rangle M_i$, so
\[
 \|P_N\|_{\rm HS}^2=d_+^{-2}\|G\|_{\rm F}^2\leq(1+o(1))/d .
\]
The row bound in \eqref{eq:rowcov} need not be uniform in operator
norm. Let $\Pi$ project onto eigenvalues of $\Sigma$ at most $2$.
Eigenvalue monotonicity gives
\[
 \tr((I-\Pi)\Sigma)
 \leq 2\sum_i(\lambda_i(\Sigma)-1)_+^2=o(d),
\]
where $\lambda_i(\Sigma)$ are the eigenvalues of $\Sigma$.
Set $M=\Pi N$. Then $\E f(M-N)^2=o(1)$ and
$\|\E MM^\top\|_{\op}\leq2$. Left multiplication by $\Pi$ is
an orthogonal projection on $\mathcal H_d$, so the second moment
$P$ of $M$ is a compression of $P_N$. Thus
$\|P\|_{\rm HS}\leq\|P_N\|_{\rm HS}$. This gives both
\eqref{eq:spread} and \eqref{eq:nearwords}, contradicting
Lemma~\ref{lem:average-anticommutation}.

This rules out the sequence in \eqref{eq:vanish}.
\end{proof}

\section{Quantization of the normalized curvature}\label{sec:quantization}

Write $H_j=\nabla^j h$, appending each new derivative as the last slot, and $\|\cdot\|_\infty$ for the supremum of the pointwise Hilbert--Schmidt norm. We return to unweighted normalized volume. In this section we allow any closed minimal hypersurface with constant $S\ge n$ and $0\le t<1$. Work on a two-sided cover if necessary. The normalization $|h|^2=1$ and notation of Section~2 remain in force. We first treat bounded $S/n$, then track the dependence on this ratio explicitly.

\begin{lemma}\label{lem:uniform}
For each fixed $j\ge0$, both $\|H_j\|_\infty$ and $\|\Delta H_j\|_\infty$ are bounded independently of dimension.
\end{lemma}
\begin{proof}
For a covariant tensor $B_I$, put $I(s:b)$ for replacement of its $s$-th entry $i_s$ by $b$. Commuting derivatives gives
\begin{align}
 ([\Delta,\nabla]B)_{Ia}
 & = \sum_b\operatorname{Ric}_{ab}(\nabla_b B)_I \notag\\
 &\quad +\sum_{s,b,l}\big[2R_{b i_s a l}(\nabla_l B)_{I(s:b)}
       +(\nabla_l R_{b i_s a l})B_{I(s:b)}\big].
 \label{eq:comm-general}
\end{align}
Commuting the inner derivative first and differentiating its curvature term gives the divergence and one action on $\nabla B$. The outer derivative contributes a second such action and Ricci acting on the derivative slot. We use
\[
 R_{b i a l}=k(g_{ba}g_{il}-g_{bl}g_{ia})+h_{ba}h_{il}-h_{bl}h_{ia}.
\]

Thus $|\operatorname{Rm}|\le4$. The divergence of curvature in \eqref{eq:comm-general} is a difference of first derivatives of Ricci by contracted Bianchi. Positive-order derivatives of Ricci and curvature are sums of tensor products and contractions of two $H_i$. The undifferentiated Ricci term acts as a bounded operator.

Starting with $\Delta h=-th$, repeatedly use \eqref{eq:comm-general} and the product rule. Assuming the assertion at orders below $j$ gives $|\Delta H_j|\le C_j(1+|H_j|)$. Indeed each differentiated curvature term has total derivative order at most $j$ on its factors and at most one factor of top order. A contraction between distinct factors is bounded by the product of their Hilbert--Schmidt norms. Consequently $\Delta|H_j|^2\ge-C'_j(1+|H_j|^2)$ and $\Delta|H_{j-1}|^2\ge2|H_j|^2-C''_j$. Apply the maximum principle to $|H_j|^2+(1+C'_j)|H_{j-1}|^2$ and use the lower-order bound. This proves the induction.
\end{proof}

\begin{proposition}\label{prop:fourth}
Write $\chi=\int d=\int\tr h^4$ and $q=1-t$. For every fixed $j$, let $F_j$ be any matrix obtained by partitioning the $j+2$ slots of $H_j$ into two nonempty lists, using the Hilbert norms on both tensor powers. Then
\begin{align}
 \|F_j^\top F_j\|&=O_j(\sqrt\chi),\label{eq:fourthnorm}\\
 E_j=\Delta H_j-(jq-t)H_j,\qquad
 \|E_j\|&=O_j(\sqrt\chi),\qquad
 \int |\langle E_j,H_j\rangle|=O_j(\chi).
 \label{eq:fourtherror}
\end{align}
\end{proposition}
\begin{proof}
For a tensor $B$ put $m_4(B)=\max_F |F^\top F|^{1/2}$, the maximum Schatten $4$-norm of its matrices as above. For a contraction of $B$ with $C$ along a nonempty proper subset of each set of slots we have
\[
 |F^\top G|^2=\langle FF^\top,GG^\top\rangle
 \le m_4(B)^2m_4(C)^2,
\]
where the contracted slots are the rows. Thus every such contraction between tensors satisfying \eqref{eq:fourthnorm} has $L^2$ norm $O_j(\sqrt\chi)$ by Cauchy--Schwarz. This bound also holds for the maximum over any fixed finite list of choices of slots. The case $j=0$ follows from the definition of $\chi$ and $\Delta h=-th$. In particular, $\chi\ge1/n$ since $|h|=1$.

Suppose the proposition holds below order $j$. Any permutation of the slots of $H_j$ changes it by $O_j(\sqrt\chi)$ in $L^2$. Indeed, the first three slots are symmetric by Codazzi. Interchanging two successive derivatives introduces a curvature action on one slot, followed by outer derivatives. The Gauss equation and the product rule give terms of the form
\[
 k g\otimes H_{j-2},\qquad
 H_a\otimes H_b\otimes H_c\ \text{with one contraction},\qquad a+b+c=j-2,
\]
up to permutations. The first costs $O_j(k\sqrt n)$, and the second has a proper contraction between two factors of lower order. Use Lemma~\ref{lem:uniform} for the remaining factor. In consequence, on any pair of slots,
\[
 \frac{\|\tr H_j\|}{\sqrt n}+\|h:H_j\|=O_j(\sqrt\chi).
\]
Indeed the trace vanishes on the original slots and $g/\sqrt n$ has norm one. For the second assertion, differentiate $|h|^2=1$ to express $2h:H_j$ on those slots as a sum of signed double contractions between $H_i$ and $H_{j-i}$, $0<i<j$. Both factors have at least three slots.

We next bound $E_j$ using \eqref{eq:comm-general}. The constant part of Ricci contributes $j(q-k)H_j$. The remaining metric terms are multiples of $k$ times permutations of $H_j$ or $g\otimes\tr H_j$. Their $L^2$ norms are $O_j(\sqrt\chi)$, and their absolute pairings with $H_j$ integrate to $O_j(\chi)$ by the trace bound.

Each remaining term has three factors $H_a,H_b,H_c$ with $a+b+c=j$ and two contractions. When both join the same pair, the expression is
\[
 H_b\otimes(H_a:H_c),\qquad c\ge1,
\]
since it comes from the curvature acting on $\nabla B$ in \eqref{eq:comm-general}. When $a>0$, both $H_a$ and $H_c$ are of lower order and the contraction is proper on both. When $a=0$, use the estimate for $h:H_c$ just proved. This gives $L^2$ norm $O_j(\sqrt\chi)$.

In all other terms the two contractions form a path through the three factors. This includes derivatives of the Ricci product $h^2$, and also the divergence of curvature by contracted Bianchi. If a pair of adjacent factors are both of lower order, contract them first. The other factor is uniformly bounded in Hilbert--Schmidt norm. Otherwise the middle factor is $H_j$ and both ends are $h$, so the cost is at most $\|h\|_{\op}^2|H_j|\le\sqrt d\,|H_j|$. This proves $\|E_j\|=O_j(\sqrt\chi)$.

It remains to transfer \eqref{eq:fourthnorm} to order $j$. By transposing we may assume the column list has $r\le\lfloor(j+2)/2\rfloor\le j$ slots. By the permutation bound we may take these to be the first $r$ slots. Indeed, the difference of the two Gram matrices then has norm at most twice the product of $|H_j|$ and the norm of the permutation error.

Take $F_{j-1}$ with the same column slots, which still form a proper subset. Put $G_i=F_i^\top F_i$ for $i=j-1,j$ and use $E_i$ also for its corresponding matrix. Since the last derivative of $H_j$ is in the row list,
\[
 \sum_l(\nabla_l F_{j-1})^\top\nabla_l F_{j-1}=G_j .
\]
The product rule gives, for a fixed sufficiently large constant $A$,
\[
 Z=G_j+A G_{j-1},\qquad
 \Delta Z\ge Z-C\big(G_{j-1}+E_j^\top E_j+E_{j-1}^\top E_{j-1}\big)
\]
in positive semidefinite order. Indeed $iq-t\ge-1$ and $F_i^\top E_i+E_i^\top F_i\ge-G_i-E_i^\top E_i$, so $A=3$ suffices. The parenthesis has $L^2$ norm $O_j(\sqrt\chi)$ by the induction hypothesis and the uniform bounds on $E_i$ from Lemma~\ref{lem:uniform}. Since $Z$ is positive semidefinite, integration yields
\[
 0\ge\int\tr(Z\Delta Z)\ge\|Z\|^2-O_j(\sqrt\chi)\|Z\|.
\]
Thus $\|G_j\|\le\|Z\|=O_j(\sqrt\chi)$, proving \eqref{eq:fourthnorm}.

There is one more type of contraction needed for the pairing estimate. For $0\le b<j$, contract \emph{all} $b+2$ slots of $H_b$ with any $b+2$ slots of $H_j$. We claim
\begin{equation}\label{eq:fullcontract}
 \|H_b:H_j\|=O_j(\sqrt\chi).
\end{equation}
Here we have already proved the first bound in \eqref{eq:fourtherror} and \eqref{eq:fourthnorm} for every order, independently of the pairing estimate.

To make the effect of further differentiations explicit, use products of $H_i$ and $\gamma=g/\sqrt n$ with contractions between distinct factors, permutations and bounded constant coefficients. Call a contraction between two factors proper if the slots joining those two factors form a nonempty proper subset of each. Every such product containing a proper contraction between two $H_i$ has $L^2$ norm $O(\sqrt\chi)$ by contracting those slots first. The other factors have bounded Hilbert--Schmidt norm, and one may successively contract all edges joining each new factor to the previous ones. The same estimate holds with an explicit factor $n^{-1/2}$ in place of a proper contraction.

The expressions for $E_i$ above are sums of these two kinds. In particular $kg\otimes H_{i-2}$ in a permutation error contains the small coefficient $k\sqrt n$. Thus a normalized trace $\gamma:H_i$, or $h:H_i$ for $i\ge1$, is of these kinds by its exact expression using permutation errors and the identities $\tr h=0$, $|h|^2=1$. This also covers $kg\otimes\tr H_i=q\gamma\otimes(\gamma:H_i)$.

These sums are closed under $\nabla$ and $\Delta$. A derivative adds a slot. A cross term of the Laplacian adds a slot to each of two factors and joins those slots, preserving every proper contraction. A Laplacian on a single $H_i$ replaces it by $(iq-t)H_i+E_i$. Each term from $E_i$ carries its own proper contraction or small coefficient. Its original output slots are connected only to factors outside this replacement.

Starting with $|h|^2=1$, the identities
\[
 |H_b|^2=\tfrac12\Delta|H_{b-1}|^2+
 (t-(b-1)q)|H_{b-1}|^2-\langle E_{b-1},H_{b-1}\rangle
\]
therefore express $|H_b|^2$ as a constant plus a sum of these kinds. Apply $\nabla^{j-b}$. The two extreme terms on the left give twice $H_b:H_j$ on the innermost slots. Each middle term contracts $H_{b+l}$ with $H_{j-l}$ in $b+2$ slots, proper on both since $0<l<j-b$. The permutation bound proves \eqref{eq:fullcontract} for arbitrary slots.

We now pair the cubic terms in $E_j$ with $H_j$. In a path, contract one end factor with the middle factor along their common edge. Contract the opposite end $H_c$ with $H_j$ along their $c+1$ common slots. These are two disjoint contractions, each proper on both factors. Both resulting tensors therefore have $L^2$ norm $O_j(\sqrt\chi)$. In $H_b\otimes(H_a:H_c)$ the contraction $H_a:H_c$ already has this bound. The other contraction, between $H_b$ and $H_j$, uses $b+2<j+2$ slots of $H_j$. By \eqref{eq:fullcontract} this second contraction has the same bound. Cauchy--Schwarz now gives the last bound of \eqref{eq:fourtherror} in each case.
\end{proof}

Put $a_j=\int|H_j|^2$ and $\alpha=S/n$. Integration by parts yields
\[
 a_{j+1}=(t-jq)a_j+O_j(\chi).
\]
For $\alpha\le L$ and $p=\lfloor\alpha\rfloor$, starting at $a_0=1$ gives
\[
 0\le a_{p+1}=\alpha^{-p-1}\prod_{i=1}^{p+1}(\alpha-i)+O_L(\chi).
\]
The factors preceding $\alpha-p$ are at least one. Hence $(\alpha-p)(p+1-\alpha)=O_L(\chi)$, giving the claimed estimate for the distance to the integers.

\subsection{Dependence on the curvature ratio}\label{sec:quartic-growth}

\begin{theorem}\label{thm:quartic-growth}
For every closed minimal hypersurface with constant \(S\ge n\),
there is a bound with an absolute constant \(C\),
\[
 \operatorname{dist}(\alpha,\mathbb Z)
 \le \chi\exp\!\big(C\alpha\log(2\alpha)\big),\qquad
 \alpha=S/n,\qquad \chi=\int\tr h^4 .
\]
In particular the distance tends to zero if \(\chi\to0\) and
\(\alpha\log(2\alpha)=o(\log(1/\chi))\).
\end{theorem}

\begin{proof}
We track the constants in Proposition~\ref{prop:fourth}. The point of
using factorial weights is that a high-order product rule may occur
at many successive steps. Counting the summands afresh without
weights at each step would give a much larger loss.

\emph{Uniform bounds on the derivatives.}
Put \(M_j=\|H_j\|_\infty\). There is an absolute integer \(A\)
such that
\begin{equation}\label{eq:growth-hs}
 M_j\le (j!)^A,\qquad \|\Delta H_j\|_\infty\le C(j+1)^2(j!)^A.
\end{equation}
To verify this, expand
\[
 \Delta H_j=-tH_j+
 \sum_{r=1}^j\nabla^{j-r}\big([\Delta,\nabla]H_{r-1}\big).
\]
In \eqref{eq:comm-general} the choice of commutation step and slot
gives at most \(Cj^2\) terms before distributing the outer derivatives.
In the extrinsic terms the three orders \(a,b,c\) sum to \(j\).
For a fixed term before distribution, the multiplicity of a given
triple is at most \(\binom{j}{a,b,c}\). Indeed the inner derivatives
already belong to prescribed factors. The metric terms have
operator cost at most an absolute constant, since even
\(kg\otimes\operatorname{tr}H_j\) has norm at most \(kn|H_j|\).

Assume \eqref{eq:growth-hs} at lower orders. The terms with a
factor of order \(j\) are linear in that factor. For the others the
multinomial coefficient is at least \(j\), and there are at most
\((j+1)^2\) triples. Thus for \(j\ge2\), with \(D_j=C_0j^2\) and
an absolute \(C_0\ge1\) independent of \(A\ge5\),
\[
 |\Delta H_j|\le D_j |H_j|+D_j j^{3-A}(j!)^A .
\]
At a maximum of \(|H_j|^2+4D_j|H_{j-1}|^2\), the product rule gives
\[
 0\ge 6D_j|H_j|^2-2D_j j^{3-A}(j!)^A|H_j|
                -16D_j^2((j-1)!)^{2A}.
\]
Here we used \(\|\Delta H_{j-1}\|_\infty
\le2D_{j-1}((j-1)!)^A\), with \(C_0\) enlarged to cover order
one. Solving the quadratic and bounding the maximum gives
\[
 M_j\le C_1\big(j^{3-A}(j!)^A+j((j-1)!)^A\big).
\]
Taking \(A\) sufficiently large proves the induction, starting at
\(M_0=1,\ M_1=\sqrt t\).

\emph{Bounds for the Gram matrices.}
Write \(G(j)=\max_{F_j}\|F_j^\top F_j\|\), the maximum of the
individual \(L^2\) norms. Fix an integer \(B>A+2\). We claim that
for a sufficiently large absolute \(K\),
\begin{equation}\label{eq:growth-gram}
 G(j)\le K^j(j!)^{2B}\sqrt\chi .
\end{equation}
The claim is exact at order zero. Let \(P_j\) be the largest
\(L^2\) norm of a permutation error for \(H_j\).
Before the Gram matrix step in Proposition~\ref{prop:fourth},
the induction at lower orders gives
\begin{equation}\label{eq:growth-error}
 P_j+\|E_j\|\le C_2^j K^{j/2}(j!)^B\sqrt\chi
 \qquad (j\ge1),
\end{equation}
where \(C_2\) is independent of \(K\). In fact, a proper contraction
of lower orders \(a,b\) has \(L^2\) norm at most
\(\sqrt{G(a)G(b)}\). A remaining factor of order \(c\) costs
\((c!)^A\). Their product is bounded by
\(K^{j/2}(j!)^B\sqrt\chi\) if \(a+b+c\le j\).
The path with the middle factor \(H_j\) costs \(M_j\sqrt\chi\).
In the normalized trace and the contraction with \(h\), first
expand the permutation errors and differentiate \(|h|^2=1\) as in
the proposition. These expansions still involve total order at
most \(j\). There are at most exponentially many summands at this
stage. Each adjacent interchange or Laplacian commutation distributes
at most \(j\) derivatives among three factors, a permutation uses at
most \((j+2)^2\) interchanges, and differentiation of \(|h|^2\)
uses at most \(2^j\) terms. This proves \eqref{eq:growth-error}.

In the estimate for \(Z\) in Proposition~\ref{prop:fourth}, use
\(\|E_i^\top E_i\|\le\|E_i\|_\infty\|E_i\|\) for \(i=j-1,j\).
Passing to arbitrary slots adds at most \(2M_jP_j\).
Equations~\eqref{eq:growth-hs} and \eqref{eq:growth-error} give
\[
 G(j)\le C_3G(j-1)+C_4^jK^{j/2}(j!)^{A+B}\sqrt\chi
\]
with constants independent of \(K\). Taking
\(C_3/K\le1/2,\ C_4/\sqrt K\le1/2\) gives
\eqref{eq:growth-gram}.

\emph{Repeated differentiation of the contracted products.}
To control \eqref{eq:fullcontract} assign to a product with factors
\(H_{i_1},\ldots,H_{i_d}\) and copies of \(\gamma=g/\sqrt n\)
the weight
\[
 \prod_{\ell=1}^d K^{i_\ell/2}(i_\ell!)^B .
\]
Multiply the weight by the absolute coefficient and add over
summands. Leave an explicit factor \(n^{-1/2}\), when present,
outside the weight. Thus a sum of the two kinds used to prove
\eqref{eq:fullcontract} has \(L^2\) norm bounded by \(\sqrt\chi\)
times its weight, by \eqref{eq:growth-hs} and
\eqref{eq:growth-gram}.

Replacing one \(H_i\) by the expanded \(E_i\) increases total
weight by at most a fixed polynomial in \(i+2\).
Indeed a distributed product with three orders \(a+b+c=i\) has
weight ratio, including its multiplicity, at most
\[
 \binom{i}{a,b,c}\frac{(a!b!c!)^B}{(i!)^B}\le1 .
\]
Only polynomially many triples, commutation steps and slots occur.
This argument applies to a permutation error as well, with total
order \(i-2\) in place of \(i\). The only further expansions needed
in a single replacement are the normalized trace or a contraction
with \(h\), each using at most one such permutation expansion
per summand and the two-factor version of the same factorial bound.
In particular a replacement adds only a bounded number of factors
in each summand and never increases total derivative order.

In the recursion for \(|H_b|^2\) and its \(j-b\) subsequent
derivatives, \(0\le b<j\), any branch of the expansion uses at most
\(j\) differentiation or Laplacian steps. It has \(O(j+1)\)
factors and total derivative order at most \(2j\). A derivative has
at most \(O(j+1)\) choices and increases one factorial weight by
at most \(\sqrt K(2j+1)^B\). A cross term of the Laplacian makes
two such choices. A Laplacian on one factor uses the polynomial
replacement bound just proved and the linear term with coefficient
\(iq-t\). The initial terms \(\langle E_i,H_i\rangle\) in the
recursion have weight at most a polynomial in \(i+2\) times
\(K^i(i!)^{2B}\). Thus the total weight is at most
\(\exp(C_5 j\log(2j))\), since each step multiplies the weight by
at most a fixed polynomial in \(j+2\). The middle terms of the
product rule for \(\nabla^{j-b}|H_b|^2\) satisfy the same bound
by \eqref{eq:growth-gram}, and so does the final permutation error.
This proves
\[
 \|H_b:H_j\|\le \exp(C_6 j\log(2j))\sqrt\chi
 \qquad(0\le b<j)
\]
for full contraction of the lower order tensor against any slots.
Applying the two disjoint contractions in the final step of
Proposition~\ref{prop:fourth} now gives
\[
 \int|\langle E_j,H_j\rangle|
 \le\exp(C_7 j\log(2j))\chi\qquad(j\ge1).
\]

Finally let \(p=\lfloor\alpha\rfloor\). The multipliers
\(t-jq=1-(j+1)/\alpha\) have absolute value at most one for
\(0\le j\le p\). The accumulated error in \(a_{p+1}\) is therefore
at most \(\chi\exp(C_8p\log(2p))\). Since
\[
 -\prod_{i=1}^{p+1}(1-i/\alpha)
 \ge \frac{(\alpha-p)(p+1-\alpha)}{\alpha^{p+1}},
\]
nonnegativity of \(a_{p+1}\) proves the theorem after increasing
the absolute constant.
\end{proof}

\section{The normalized quadratic defect}\label{sec:defect}

We return to unweighted normalized volume. The tensor $K=h^2-bh-uI$ is the part of $h^2$ orthogonal to $I,h$. Its squared norm vanishes exactly when the principal curvatures satisfy a common quadratic equation. We prove a lower bound comparable to the entire fourth moment.

\begin{proof}[Proof of Theorem~\ref{thm:defect}]
We may take $t\ge1/3$. For $n\ge4$ this follows from \cite[Theorem 1.1]{LXXZ}, and for $n=3$ from \cite{PT}. For $n=2$, trace and norm constancy force $D_{11i}=D_{22i}=0$ in a principal frame, hence $D=0$ by symmetry. This would contradict $t>0$.

Let $a_1=\int A_1$. Write $D$ as a matrix with rows $(i,j)$ and columns $k$. The multiplier $g$ in \eqref{eq:deltaD} satisfies
\begin{equation}\label{eq:gram-mult}
 -\langle DT,gD\rangle\le 6t A_1.
\end{equation}
Indeed,
\[
 -g_{ijk}=(\lambda_i-\lambda_j)^2+\lambda_k^2-
             2(\lambda_i+\lambda_j)\lambda_k .
\]
The first term contributes at most $t(2A_1-2B)$ because $0\le T\le t I$. The second contributes $\tr(T^2h^2)\le tA_1$. For the last term put $H_{ijk}=(\lambda_i+\lambda_j)D_{ijk}$. Its absolute contribution is bounded by
$2|\langle H,DTh\rangle|\le2t\sqrt{(2A_1+2B)A_1}$.
The inequality $2\sqrt{(2A_1+2B)A_1}\le3A_1+2B$ proves \eqref{eq:gram-mult}.

Write $s^2=\int|T|^2$. The equation for $\Delta D$ gives
\[
 \|\nabla T\|^2=-\int\langle\Delta T,T\rangle
 \le -2\int\langle DT,\Delta D\rangle
 \le 2(2t-1)s^2+12t a_1 ,
\]
where we dropped a nonpositive term since $T\ge0$. On the other hand,
$\Delta(h^2)=2T-2th^2$, so
\[
 2(s^2-t a_1)=-\int\langle\nabla T,\nabla h^2\rangle,\qquad
 \|\nabla h^2\|^2=2(t\chi-a_1).
\]
Put $z=a_1/(t\chi)\in[0,1]$ and $y=s^2/(t^2\chi)$. By Cauchy--Schwarz,
\[
 (y-z)^2\le (1-z)\big((2-1/t)y+6z/t\big).
\]
We claim $y<5/2$. The left side minus the right side increases for $y\ge5/2$. At $y=5/2$ it is affine in $1/t\in[1,3]$. For $1/t=1,3$ its minima over real $z$ are respectively $15/4-(17/2)^2/28$ and $35/4-(51/2)^2/76$, both positive. This proves the claim.

Let $\mathcal D=\int e=\chi-\int b^2-u$ and $p=\|P\|$. Equations (1) and (4) give
\[
 5a_1=2t\chi+\mathcal D+tu,\qquad
 \int\langle K,T\rangle=a_1-\tfrac t2\int b^2+\tfrac32p^2-tu .
\]
The first follows by eliminating $\int B$ using $\int G=\mathcal D+tu$.
Combining these equations gives the exact relation
\[
 t(\chi+3u)=(5t+2)\mathcal D+15p^2-10\int\langle K,T\rangle.
\]
Since $P=K:D$ on the first two slots, $p^2\le t\mathcal D$. By $t\ge1/3$ and the bound on $s$,
\[
 \chi\le 26\mathcal D+10\sqrt{5\chi\mathcal D/2}.
\]
This gives $\mathcal D>\chi/300$, since $26/300+\sqrt{250/300}<1$. The lower bound $\chi\ge1/n$ is Cauchy--Schwarz on the squared principal curvatures.
\end{proof}

\subsection{The defect on isoparametric hypersurfaces}

On a minimal Cartan hypersurface with three principal curvatures one has $d=3/(2n)$ and $e=1/(2n)$. For examples in growing dimension consider minimal members of the families of Ferus, Karcher and Münzner \cite[Sections 2, 3.5 and 4.1]{FKM}. Write their four principal curvatures as $\cot(\theta+j\pi/4)$, $0\le j\le3$, with alternating multiplicities $r,s$ and $0<\theta<\pi/4$. The two opposite pairs each have product $-1$, and their sums are $2\cot(2\theta)$ and $-2\tan(2\theta)$. Minimality makes these $2\sqrt{s/r}$ and $-2\sqrt{r/s}$, respectively. Thus $n=2(r+s)$ and $S=3n$. For a pair of sum $v$ and product $-1$, its cubic and quartic power sums are $v^3+3v$ and $v^4+4v^2+2$. This gives
\[
 d=\frac1{36}\left(\frac{16(r+s)}{rs}-\frac{30}{r+s}\right),\qquad
 e=\frac4{27}\left(\frac{r+s}{rs}-\frac{1}{r+s}\right).
\]
Take $r\to\infty$ and $s=\delta(r)-r-1$ for the Clifford module dimension $\delta(r)$ in \cite[Section 3.5]{FKM}. Since $\delta(r+8)=16\delta(r)$, both $\chi$ and $\mathcal D$ are of order $1/\log n$ and $\mathcal D/\chi\to1/3$. These examples show that the dependence on $\chi$ is of the correct order. Whether $1/n$ is the optimal order for a lower bound depending only on dimension remains open.

\section{The curvature gap estimates}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
Section~\ref{sec:dimension} rules out the sequence in \eqref{eq:vanish}. Thus \eqref{eq:heatpoint} holds uniformly. In the scale $|h|=1$ we have $D_{ijk}=A_{ij;k}/S$ in the corresponding orthonormal frames. Hence $|\mathcal T|=|T|$. By \eqref{eq:expQ}, $\ell\le C(\rho+d)$, which establishes the assertion.
\end{proof}

On closed hypersurfaces, averaging the result gives
\begin{equation}\label{eq:uniform}
 |1-2n/S|+\chi\ge a .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For part (i), write $\alpha=S/n>1$. If $\alpha\le2$, (2) with $G\le2A_1\le2t\sqrt d$ gives $1-2t\le6\sqrt d$. Thus $a\le 7\sqrt d$ everywhere. If $2<\alpha\le2+a$, then $|1-2n/S|\le a/2$ and $d\ge a/2$. Since $d\le\operatorname{sr}(A)^{-1}$, any $r_0>\max\{49/a^2,2/a\}$ suffices.

For part (ii), if the conclusion failed, Proposition~\ref{prop:fixed} would give a sequence with $n\to\infty$ and $S/n\to2$. In normalized volume, \eqref{eq:residual} gives $\|b\|\to0$. Formula (4) with $F\ge0$ shows $\chi=u+\|b\|^2+\int e\to0$. This contradicts \eqref{eq:uniform}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
If $\alpha\ge3$, apply Theorem~\ref{thm:quartic-growth} directly. Suppose $1<\alpha<3$. By (2), $\int G\le2\int A_1\le2t\sqrt\chi$ gives $2t\ge1-6\sqrt\chi$. Thus any sequence in this range with $\chi\to0$ has $\liminf\alpha\ge2$. By \eqref{eq:uniform} no subsequence tends to $2$. Theorem~\ref{thm:quartic-growth} therefore forces $\alpha\to3$. Hence for all sufficiently small $\chi$ the nearest integer is $3$ in this interval. We obtain $3-\alpha\le C\chi$, and enlarging $C$ covers the remaining values of $\chi$ since $3-\alpha<2$. This proves both bounds.
\end{proof}

\section{Local quantization by heat averages}\label{sec:localquant}

We now localize the approximation theorem. Throughout this section
the hypersurface is complete, connected and minimal with constant
$S\ge n$. All differential operators, distances and heat times in
the proof refer to the metric multiplied by $S$. Write
$P_s=\exp(s\Delta)$ for the ordinary heat semigroup in this metric,
without a potential. In the original metric this is heat time $s/S$.
Set $\alpha=S/n$, $q=1/\alpha$ and $d=\tr h^4$. All Gram matrices and scalar tests are independent of the local choice of normal, so the heat evolution takes place on $M$ itself.

\begin{theorem}\label{thm:localquant}
For $S>n$, every $x\in M$ and every $s>0$,
\[
 \operatorname{dist}(\alpha,\{3,4,5,\ldots\})
 \le \exp\!\big(C\alpha\log(2\alpha)\big)
       \min\{s,1\}^{-\lfloor\alpha\rfloor} P_s d(x)
\]
with an absolute constant $C$. In particular
\[
 \alpha\ge 3-C\min\{s,1\}^{-2} P_s d(x).
\]
\end{theorem}

The right side is defined even
on a complete immersion of infinite volume. One may choose the
starting point after prescribing the heat time. For a closed
immersion integration in $x$ gives Theorem~\ref{thm:quant}.

\begin{corollary}\label{cor:ball}
Fix $r>0$ and $L<\infty$. Let $B_r(x)$ be an intrinsic ball in
the original metric. If $n<S\le Ln$, then
\[
 \operatorname{dist}(\alpha,\{3,4,5,\ldots\})
 \le C_{r,L}\sup_{B_r(x)}\frac{\tr A^4}{S^2}
\]
at every point. In particular a bound on the principal curvatures
on just one such ball puts $S$ at bounded additive distance from an
integer multiple of $n$ at least $3n$.
\end{corollary}

The proof tracks the derivatives of $h$ at the starting point.
For a fixed heat time, one heat average controls the fourth powers
of the singular values of every matrix formed from these derivatives.
Spatial differentiation gives the successive orders. Testing a sum
of two adjacent orders with a time-dependent coefficient permits us
to control the initial value without any initial derivative bound
in terms of $d$.

\subsection{Uniform bounds on complete immersions}

We use the minimal heat kernel as in Section~\ref{sec:heatweight}.
The cutoff argument there with $V=0$ gives $P_s1=1$ and, for
bounded smooth $f_a$ with bounded gradient, time derivative and
Laplacian on a compact time interval,
\begin{equation}\label{eq:dynkinlocal}
 P_b f_b(x)-P_a f_a(x)=
 \int_a^b P_v\big((\partial_v+\Delta)f_v\big)(x)\,dv.
\end{equation}
Bounds for this identity can depend on a fixed immersion and on
the derivative order. It suffices to use $0<s\le1$ in the theorem,
since the semigroup property gives the result at later times by
averaging the estimate at time one.

The uniform derivative bounds \eqref{eq:growth-hs} hold also for
complete immersions. Indeed the argument in Section~\ref{sec:T}
for $|\nabla Q|$ first gives finiteness of $\sup|H_j|$ for each
fixed order. Induct on $j$ with
$F=(B+\lvert H_{j-1}\rvert^2)\lvert H_j\rvert^2$.
The commutation argument gives $|\Delta H_j|\le C_j(1+|H_j|)$
assuming the preceding bounds. Thus
$\Delta|H_j|^2\ge2|H_{j+1}|^2-C_j(1+|H_j|^2)$ and
$\Delta|H_{j-1}|^2\ge2|H_j|^2-C_j$. Young's inequality and a
large enough $B$ give $\Delta F\ge c_jF^2-C_j$, to which the
cutoff argument applies. The quantitative proof of
\eqref{eq:growth-hs} then works unchanged with an approximate
maximum. More explicitly, for
$f=|H_j|^2+4D_j|H_{j-1}|^2$ use a maximum of $\psi_R f$.
Here $f$ and $\nabla f$ are bounded for each $j$, the maxima
tend to $\sup f$ and $\psi_R$ at the maximizing points tends to
one unless $f=0$. Hence $\Delta f\le o(1)$ there. Passing to the
limit in the quadratic inequality gives the same constants.

\subsection{Initial and integrated fourth norms}

Fix $x$ and $0<s\le1$ and abbreviate $\eta=P_s d(x)$.
By (1) and $|B|\le A_1$,
$\Delta d=-4td+8A_1+4B\ge-4d$. Consequently
\begin{equation}\label{eq:backwardmoment}
 P_a d(x)\le e^{4(s-a)}\eta\quad(0\le a\le s),\qquad
 \eta\ge1/n .
\end{equation}
For $j\ge0$ put $s_j=s(1/2+1/(j+2))$. Define
\[
 N_j(B)^2=|B(x)|^2+s^{-1}\int_0^{s_j}P_a|B|^2(x)\,da,\qquad
 \mathcal G(j)=\max_{F_j}N_j(F_j^\top F_j),
\]
where the maximum runs through all partitions of the slots as in
Proposition~\ref{prop:fourth}. This is an $L^2$ norm for a measure
of mass between one and two, with an atom at $x$. We claim
\begin{equation}\label{eq:localgram}
 \mathcal G(j)\le C_0(K/s)^j(j!)^{2B}\sqrt\eta
\end{equation}
for absolute $C_0,K,B$. The estimate holds at order zero by
\eqref{eq:backwardmoment}. Choose $B>A+3$ where $A$ is the
exponent in \eqref{eq:growth-hs}.

The permutation and commutation estimates before the Gram step in
Proposition~\ref{prop:fourth} are algebraic. In
\eqref{eq:growth-error} we may thus use $N_{j-1}$ at order $j$ with
$\sqrt\chi$ replaced by $\sqrt\eta$ and $K$ replaced by $K/s$.
Indeed every lower-order bound holds on the time interval up to
$s_{j-1}$ by nesting, and the only new low-order terms are
$N_{j-1}(\sqrt d)$ and $N_{j-1}(n^{-1/2})$, controlled by
\eqref{eq:backwardmoment}. In particular, for $j\ge1$ and
$E_j=\Delta H_j-(jq-t)H_j$,
\begin{equation}\label{eq:localpre}
 \max_{\pi}N_{j-1}(H_j-\pi H_j)+N_{j-1}(E_j)
 \le C_1^j(K/s)^{j/2}(j!)^B\sqrt\eta ,
\end{equation}
with $C_1$ independent of $s,K$. Here $\pi$ permutes the slots.

Choose the columns of $F_j$ to be the first $r$ slots with
$1\le r\le\lfloor(j+2)/2\rfloor$, as in the Gram step.
Use the same columns for $F_{j-1}$ and write $G_i=F_i^\top F_i$.
For $b=(s_j+s_{j-1})/2$ choose $b'\in[b,s_{j-1}]$ with
\[
 P_{b'}|G_{j-1}|^2(x)
 \le \frac{s}{s_{j-1}-b}\mathcal G(j-1)^2
 \le C(j+2)^2\mathcal G(j-1)^2 .
\]
This follows by averaging. Choose a smooth function
$0\le\psi\le1$ equal to one up to $s_j$ and zero from $b$ onward,
with $|\psi'|\le C(j+2)^2/s$. Set
\[
 Z(a)=\psi(a)G_j+D G_{j-1},
 \qquad D=C_2(j+2)^2/s ,
\]
where $C_2$ is a sufficiently large absolute constant.

The product rule gives $\Delta G_i\ge-3G_i-E_i^\top E_i$
in positive semidefinite order, with the extra term $2G_j$ when
$i=j-1$. Therefore
\[
 (\partial_a+\Delta)Z\ge
 D G_j-3D G_{j-1}-E_j^\top E_j-D E_{j-1}^\top E_{j-1}.
\]
Since $G_j\ge Z-DG_{j-1}$, pairing with $2Z$ and applying Young's
inequality yields
\[
 (\partial_a+\Delta)|Z|^2\ge
 D|Z|^2-C\big(D^3|G_{j-1}|^2+D^{-1}|E_j|^4+D|E_{j-1}|^4\big).
\]
Use \eqref{eq:dynkinlocal} between $0$ and $b'$. The terminal
quantity is $D^2P_{b'}|G_{j-1}|^2(x)$, while
$|Z(a)|\ge|G_j|$ up to $s_j$ and $D\ge1/s$. Consequently
\[
 \begin{aligned}
 N_j(G_j)
 &\le C\frac{(j+2)^3}{s}\mathcal G(j-1)\\
 &\quad+C(j+2)\sum_{i=j-1}^j\|E_i\|_\infty N_{j-1}(E_i).
 \end{aligned}
\]
Transposition preserves the Hilbert--Schmidt norm of the Gram
matrix. Passing to arbitrary columns therefore costs at most
$2M_j\max_\pi N_{j-1}(H_j-\pi H_j)$. Using
\eqref{eq:growth-hs} and \eqref{eq:localpre}, we obtain
\[
 \mathcal G(j)\le
 C_3\frac{(j+2)^3}{s}\mathcal G(j-1)+
 C_4^j(K/s)^{j/2}(j!)^{A+B}\sqrt\eta .
\]
The constants are independent of $s,K$. Taking $K$ large in terms
of $C_3,C_4$ proves \eqref{eq:localgram} by induction.

\subsection{Pointwise errors in the derivative recurrence}

We next show that, for all integers $j\ge1$, at the starting point
\begin{equation}\label{eq:pointrec}
 \left|\ |H_{j+1}|^2-\prod_{i=1}^{j+1}(1-i/\alpha)\right|
 \le \eta\,s^{-j}\exp\!\big(Cj\log(2j)\big).
\end{equation}
For the proof, call two factors of a contracted product a pair
when they are joined by at least one index and at least one of them
has a slot outside all their mutual contractions. Each factor is
an $H_i$ or $\gamma=g/\sqrt n$. Every pair of total derivative
order $a+b$ can be contracted along all its shared indices at
pointwise cost
\begin{equation}\label{eq:localpair}
 \sqrt\eta\,s^{-(a+b)/2}
 \exp\!\big(C(a+b+1)\log(2+a+b)\big).
\end{equation}
For two proper subsets of slots this follows from
\eqref{eq:localgram} and Cauchy--Schwarz on the Gram matrices.
For a contraction with $\gamma$ along one index, use its operator
norm $n^{-1/2}$. For a trace on two indices use the normalized
trace bound in Proposition~\ref{prop:fourth}, with the permutation
error of \eqref{eq:localpre}. Finally, for a full contraction
$H_a:H_b$ with $a<b$, the proof of \eqref{eq:fullcontract} works
at $x$ using \eqref{eq:localgram}. In that proof every product with
a proper contraction has the factor $\sqrt\eta$. An explicit
$n^{-1/2}$ is also at most $\sqrt\eta$. For the time factor, each
$H_i$ costs at most $s^{-i/2}$ in the factorial weights used in
Section~\ref{sec:quartic-growth}. Starting with $|H_a|^2$, the
derivative order in $\nabla^{b-a}|H_a|^2$ is at most
$2a+(b-a)=a+b$, including the terms arising from the Laplacian
recursion for $|H_a|^2$. Single-factor Laplacians never raise
this order, while a cross term adds two. Thus the time factor is
at most $s^{-(a+b)/2}$. The remaining weights are bounded exactly
as in Section~\ref{sec:quartic-growth}. This proves
\eqref{eq:localpair} for every pair.

Put $L_i=\langle H_i,E_i\rangle$. For $i\ge1$ and $m\ge0$ we claim
\begin{equation}\label{eq:localdouble}
 |\Delta^m L_i(x)|
 \le\eta\,s^{-(i+m)}
 \exp\!\big(C(i+m)\log(2(i+m))\big).
\end{equation}
Before differentiating, use the raw commutator expansion
\eqref{eq:comm-general}, with the curvature divergence expressed
via Ricci. Aside from terms with an explicit coefficient $k\le\eta$,
each summand of $L_i$ has two disjoint pairs. A metric trace
term pairs each copy of $\gamma$ with an $H_i$ of rank at least
three. In a path of three curvature factors pair one end with
the middle factor and the other end with $H_i$. For a double
contraction $H_b\otimes(H_a:H_c)$ with $c\ge1$, the first pair
is $H_a,H_c$ and the second is $H_b,H_i$, as $b<i$.

These two disjoint pairs persist in the following sense. A cross
term from a Laplacian adds new slots and a contraction without
removing any existing slot or edge. A Laplacian on one $H_l$
replaces it by $(lq-t)H_l+E_l$. Each summand of $E_l$ either
has a coefficient $k$ or contains a pair made entirely of new
factors. This is immediate for a path and for a double contraction,
and the metric term contains $\gamma:H_l$ with $l\ge1$.
At most one of the old pairs is affected by this replacement.
Thus two disjoint pairs remain available at every step, except
in terms with a coefficient $k$. Contract both pairs first by
\eqref{eq:localpair} and estimate the remaining contractions by
Hilbert--Schmidt norms. If there is a coefficient $k$, the latter
norms alone suffice.

For clarity, the weight estimate in this argument is applied only
once, after all Laplacians have been expanded. The total order is
at most $2(i+m)$ and the number of factors is $O(i+m+1)$.
Each of the two pair costs after removing $\sqrt\eta$ and its
time factor is at most $\exp(C(i+m)\log(2(i+m)))$. For all other
factors use the weights $(l!)^B$ at order $l$. Including such a
weight even on the paired factors only enlarges the bound. The
multinomial estimate in Section~\ref{sec:quartic-growth} bounds
the total weighted coefficient after each Laplacian by a fixed
polynomial in $i+m+2$ times its previous value. Thus
\eqref{eq:localdouble} follows.

Iterate the scalar relation
\[
 |H_{i+1}|^2=
 \big(\tfrac12\Delta+t-iq\big)|H_i|^2-L_i
\]
starting at $|H_0|^2=1$, $L_0=0$. The term $L_i$ receives at most
$j-i$ further Laplacians. The sum of absolute coefficients in
this iteration is at most $(2j+3)^{j+1}$. Equation
\eqref{eq:localdouble} proves \eqref{eq:pointrec}.

\begin{proof}[Proof of Theorem~\ref{thm:localquant}]
Let $p=\lfloor\alpha\rfloor$. Since $|H_{p+1}|^2\ge0$,
\eqref{eq:pointrec} and the product estimate at the end of
Section~\ref{sec:quartic-growth} give
\[
 \operatorname{dist}(\alpha,\mathbb Z)
 \le \eta\,s^{-p}\exp\!\big(C\alpha\log(2\alpha)\big).
\]
For $\alpha\ge3$ this proves the claim. For $1<\alpha\le2$,
(2) implies $1-2t\le6\sqrt d$ everywhere, so
Theorem~\ref{thm:inverse} gives $d\ge c>0$ and the assertion
holds by $P_s1=1$. The same positive lower bound, with a different
absolute constant, holds up to $\alpha\le2+c'$ by that theorem.
For $2+c'\le\alpha<3$ the distance to $3$ is at most a constant
multiple of the distance to $\mathbb Z$. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ball}]
Write $R$ for distance from $x$ in the rescaled metric and $U=R^2$.
Since $\operatorname{Ric}\ge-g$, Laplacian comparison gives
\[
 \Delta U\le 2n+2\sqrt{n-1}\,R\le3n+U,\qquad
 |\nabla U|^2=4U
\]
in the weak and almost everywhere senses respectively. Indeed in
polar coordinates the logarithmic derivative of the volume density
is bounded above by $(n-1)/R+\sqrt{n-1}$ before the cut time.
Integration by parts along the rays contributes a nonpositive
boundary term for nonnegative test functions at the cut time.

For $0\le v\le1$ put $a(v)=e^{-5v}$ and
$F(v,y)=\exp(a(v)U(y)-3nv)$. Then
$(\partial_v+\Delta)F\le0$ weakly, since
$a'+a+4a^2\le0$ and $a\le1$.
Consequently $P_s F(s,\cdot)(x)\le1$ for $s\le1$.
To see this, compose $F$ with a smooth nondecreasing concave
function equal to the identity up to a large level and constant
after twice that level. The inequality is preserved. After
subtracting the terminal constant the test has compact support
uniformly in time. Pair the weak inequality with the positive heat
kernel between times $\varepsilon$ and $s$ and let
$\varepsilon\downarrow0$. The constant is preserved by $P_s$.
Fatou's lemma removes the truncation.

Take $s=\min\{1,e^{-5}r^2/6\}$. Since $S\ge n$,
\[
 P_s\mathbf 1_{\{R\ge r\sqrt S\}}(x)
 \le \exp(3ns-e^{-5}r^2 S)
 \le \exp(-e^{-5}r^2 n/2).
\]
Using $1/n\le d\le1$ bounds $P_s d(x)$ by
$C_r\sup_{B_r(x)}d$. Apply Theorem~\ref{thm:localquant}.
If $|\kappa_i|\le K$ on this ball, then
$\alpha\le K^2$ by constancy of $S$, and $d\le K^2/S$
there. Multiplication by $n$ proves the last assertion.
\end{proof}

\section{Quantization in arbitrary codimension}\label{sec:codim}

Let $M^n\to\mathbb S^{n+p}$ be a closed connected minimal immersion
with constant $S>0$. We allow the codimension $p$ to vary. Write
$A^\nu$ for the shape operators in an orthonormal normal frame, and put
\[
 \alpha=S/n,\qquad q=1/\alpha,\qquad
 \Theta=S^{-1}\sum_\nu(A^\nu)^2,\qquad
 \chi=\mathbb E_M|\Theta|^2.
\]
Thus $\Theta$ is positive semidefinite of trace one, and in the
original metric $S\Theta=(n-1)g-\operatorname{Ric}$.
The Gram matrix $G_{\nu\beta}=S^{-1}\tr(A^\nu A^\beta)$ is an
endomorphism of the normal bundle. It too is positive semidefinite
of trace one. Write $\lambda_1,\ldots,\lambda_p$ for its eigenvalues,
including zeros.

\begin{theorem}\label{thm:codim}
For every $L\ge1$ there exists a constant $C_L$ independent of
dimension and codimension such that if $1\le\alpha\le L$, then
\[
 \operatorname{dist}(\alpha,\mathbb Z)\le C_L\chi .
\]
In addition,
\begin{equation}\label{eq:gramspectral}
 \mathbb E_M\left(
 \sum_{\lambda_a\le q/2}\lambda_a+
 \sum_{\lambda_a>q/2}\operatorname{dist}(\lambda_a,q\mathbb Z)^2
 \right)\le C_L\chi .
\end{equation}
\end{theorem}

All integrals in this section use normalized volume. We scale lengths
by $\sqrt S$ as before, put $k=1/S$ and denote the new second
fundamental form by $h$, so $|h|=1$. In a local orthonormal normal
frame $h^\nu=A^\nu/\sqrt S$. The covariant derivatives
$H_j=\nabla^j h$ have $j+2$ tangent slots and one normal slot.
Here $k\le1/n\le |\Theta|^2$ pointwise.

\subsection{Commutation in the normal bundle}

In the convention of \eqref{eq:comm-general}, the Gauss
and normal curvature terms are
\[
 \begin{aligned}
 R_{bial}&=k(g_{ba}g_{il}-g_{bl}g_{ia})
 +\sum_\beta(h^\beta_{ba}h^\beta_{il}-h^\beta_{bl}h^\beta_{ia}),\\
 R^\perp_{ij\nu\beta}&=[h^\nu,h^\beta]_{ij}.
 \end{aligned}
\]
Codazzi and minimality give
$\Delta h^\nu_{ij}=\sum_l([\nabla_l,\nabla_j]h)^\nu_{il}$.
The action on the first tangent slot gives
$kh^\nu-(Gh)^\nu+\sum_\beta h^\beta h^\nu h^\beta$.
The action on the second gives $(q-k)h^\nu-h^\nu\Theta$.
The normal action is $\sum_\beta h^\beta [h^\nu,h^\beta]$.
Consequently
\begin{equation}\label{eq:normsim}
 \Delta h^\nu=q h^\nu-\sum_\beta G_{\nu\beta}h^\beta
 +\sum_\beta\big(2h^\beta h^\nu h^\beta
 -(h^\beta)^2h^\nu-h^\nu(h^\beta)^2\big).
\end{equation}

For each fixed $j$, the bounds
\begin{equation}\label{eq:normaluniform}
 \sup_M(|H_j|+|\Delta H_j|)\le C_j
\end{equation}
hold uniformly in both dimensions. In the commutation
identity \eqref{eq:comm-general} for a normal-valued tensor $B_I^\nu$
include the extra terms
\[
 \sum_{\beta,l}\big(
 2 R^\perp_{la\nu\beta}\nabla_l B_I^\beta+
 (\nabla_l R^\perp_{la\nu\beta})B_I^\beta\big).
\]
The product rule and \eqref{eq:normsim} give
$|\Delta H_j|\le C_j(1+|H_j|)$ once lower orders are bounded.
In particular every contraction between distinct factors, including
a joint contraction in tangent and normal indices, costs at most the
product of their Hilbert--Schmidt norms. Join two factors along all
their common indices before continuing. This creates no trace within
a single factor. A metric trace occurs with a compensating $kg$ and
costs at most $kn\le1$. The maximum principle argument of
Lemma~\ref{lem:uniform} gives \eqref{eq:normaluniform}.

Let $A_j$ be the Gram endomorphism of $H_j$ in its normal slot,
so $A_0=G$. Define
\[
 E_j=\Delta H_j-\big((j+1)qI-G\big)H_j .
\]
For a normal endomorphism $F$ the product $FH_j$ acts in the normal
slot.
The metric terms of $E_j$ are multiples of $k$ times permutations of
$H_j$ or permutations of $q\gamma\otimes(\gamma:H_j)$ with
$\gamma=g/\sqrt n$, $j\ge1$. Here the constant part of Ricci in
the commutator contributes $j(q-k)H_j$.

All extrinsic terms in $E_j$ have three factors $H_a,H_b,H_c$,
where $a+b+c=j$, two tangent contractions and one contracted
normal index. The tangent contractions either form a path or
both join two factors. In the latter case we can label the factors
so that $H_a$ and $H_c$ share two tangent indices with $c\ge1$.
Indeed this case comes from one of the following sources.
\begin{itemize}
\item The curvature action on $\nabla B$ contracts a differentiated
factor against one of the shape operators.
\item The divergence of normal curvature contains a shape operator
contracted with its first derivative. The term with a divergence on the first
shape operator vanishes by $\sum_l\nabla_l h^\nu_{li}=0$.
\item A derivative falls on $G$ in \eqref{eq:normsim}. At least
one of the two factors in that differentiated Gram matrix has
positive order. The undifferentiated $G$ term has already been
removed.
\end{itemize}
The divergence of tangent curvature is reduced by contracted
Bianchi to derivatives of $(q-k)g-\Theta$. These and the cubic
matrix products in \eqref{eq:normsim} give paths.
Further derivatives preserve the description.

In particular a term with the two tangent contractions on the
same pair never has two undifferentiated factors on that pair.
We now bound all the resulting contractions in mean square.
\subsection{Contractions of different orders in the normal bundle}

Write $\chi=\int|\Theta|^2$. Let $\mathcal G_i$ be the largest $L^2$ norm
of the Gram matrix $F^\top F$ over the flattenings $F$ of $H_i$ that
have at least one tangent slot on each side. The normal index may
belong to either side. Thus $\mathcal G_0=\sqrt\chi$. Contracting
two factors along all the indices they share has $L^2$ cost at most
$(\mathcal G_i\mathcal G_j)^{1/2}$ whenever the shared tangent
slots form a nonempty proper subset of the tangent slots of both
factors. This follows by Cauchy--Schwarz on the two Gram matrices.
We call this a proper contraction.

For $0\le a<b$, let $K_{a,b}$ denote any contraction of all the tangent slots of $H_a$ against $H_b$, with the two normal indices left free or paired. There is a second estimate when all the tangent slots of one factor
are shared. It is essential here that the normal indices can be
left free. Differentiating $|h|^2=1$ would control only their trace.

\begin{lemma}\label{lem:normalfull}
Fix $b\ge1$. Assume $\mathcal G_i=O_b(\sqrt\chi)$ for $i<b$,
the uniform Hilbert--Schmidt bounds through order $b$, the estimate $\|K_{a',b'}\|=O_b(\sqrt\chi)$ below order $b$ in both
normal conventions, and the following three estimates.
\begin{enumerate}[label=(\roman*)]
\item Permuting tangent slots in $H_b$ costs $O_b(\sqrt\chi)$ in $L^2$.
\item For $1\le i<b$, the divergence in the last derivative slot of
$H_i$ is $B_i H_{i-1}$,
where $B_i$ acts on the normal index and is a bounded scalar
multiple of the identity plus a uniformly Hilbert--Schmidt bounded map,
up to $O_b(\sqrt\chi)$ in $L^2$.
\item $[\nabla_i,\nabla_p]H_{b-1}$, including $i,p$ as free slots,
is $O_b(\sqrt\chi)$ in $L^2$.
\end{enumerate}
Then for $0\le a<b$
\[
 \|K_{a,b}\|^2\le C_b(\chi+\sqrt\chi\,\mathcal G_b).
\]
In particular $\|K_{a,b}\|\le\varepsilon\mathcal G_b+
C_{b,\varepsilon}\sqrt\chi$ for every $\varepsilon>0$.
\end{lemma}
\begin{proof}
Induct on $a$ at this fixed $b$. Put $U=H_a$, $W=H_{b-1}$.
Let $I,P$ be lists of $a+1$ indices and $J$ a list of $b-a$ indices.
Place the last slot of $U$ first in the notation. Up to an
$O_b(\sqrt\chi)$ error in norm by (i), we may estimate the
contraction whose squared norm is
\[
 \int U_{iI}(\nabla_i W_{IJ})\,U_{pP}(\nabla_p W_{PJ}).
\]
We suppress normal indices. For free indices, the two $U$ factors
share one normal index and the two $W$ factors share the other.
For the trace, the first two factors share one normal index and
the last two share the other. These pairings are preserved throughout.
Set $D_b^2=\chi+\sqrt\chi\,\mathcal G_b$.

Integrate the first derivative in $i$ by parts. A derivative on
$U_{iI}$ gives zero for $a=0$. Otherwise $(\nabla_i U_{iI})W_{IJ}$
has norm $O_b(\sqrt\chi)$ by (ii) and the estimate at $(a-1,b-1)$.
For the trace, apply the estimate with contracted normal indices
to the scalar part of $B_a$ and the free estimate to the rest.
The resulting integral costs $O_b(\sqrt\chi)$ times the norm being
estimated and can be absorbed by Young's inequality.
A derivative on $U_{pP}$ gives the four factors
\[
 U_{iI}W_{IJ}\,(\nabla_i U_{pP})(\nabla_p W_{PJ}).
\]
Pair the first two over $I$ and the last two over $p,P$.
Both contractions are proper, since $J$ is nonempty.
The costs in $L^2$ are $O_b(\sqrt\chi)$ and
$O_b(\sqrt\chi+\mathcal G_b)$ respectively.

It remains to treat $\nabla_i\nabla_p W_{PJ}$. Interchange
the two derivatives. By (iii), pairing $U_{iI}$ with $W_{IJ}$
as before and using the uniform bound on $U_{pP}$ gives cost
$O_b(\chi)$ for the commutator. Integrate by parts in $p$.
When the derivative falls on $U_{pP}$, its contraction with
$\nabla_i W_{PJ}$ is zero for $a=0$ and otherwise has norm
$O_b(D_b)$ by (ii) and the current induction at $(a-1,b)$.
The other pair costs $O_b(\sqrt\chi)$. The two remaining products are
\[
 (\nabla_p U_{iI})W_{IJ}\,U_{pP}(\nabla_i W_{PJ}),\qquad
 U_{iI}(\nabla_p W_{IJ})\,U_{pP}(\nabla_i W_{PJ}).
\]
In both products pair the first two factors over $I$ and the
last two over $P$. Each contraction is proper and has norm
$O_b(D_b)$ since one member of each pair has order below $b$.
Whenever a pair shares a normal index we include it among the
contracted indices. The remaining sum is a Hilbert--Schmidt
pairing up to permutation. This bounds all the integrals by
$O_b(D_b^2)$ after absorption and proves the lemma.
\end{proof}

\subsection{Fourth norms of all matrix splittings}

For every fixed $j$ we have
\begin{align}
 \mathcal G_j+\|E_j\|+\max_{a<j}\|K_{a,j}\|
   &\le C_j\sqrt\chi,\label{eq:normalop}\\
 \int|\langle E_j,FH_j\rangle|
   &\le C_j\chi\sup_M\|F\|_{\op},\qquad
 \|\nabla A_j\|\le C_j\sqrt\chi .
 \label{eq:normerror}
\end{align}
The maximum over the empty family is zero. We prove
\eqref{eq:normalop} first, by induction on $j$. At order zero
$\mathcal G_0=\sqrt\chi$ and each summand of $E_0$ in
\eqref{eq:normsim} contains a proper contraction, giving the result.

Suppose \eqref{eq:normalop} holds below order $j$.
The assumptions of Lemma~\ref{lem:normalfull} hold with $b=j$.
Indeed Codazzi permits permuting the first three tangent slots.
Interchanging two derivative slots gives either a metric term
$kg\otimes H_{j-2}$ of norm $O_j(1/\sqrt n)$ or three factors
of total order $j-2$ with one proper tangent contraction, including
the action of normal curvature. The outer derivatives preserve
that contraction, so this gives (i). The same calculation on
$H_{j-1}$ proves (iii), since all derivative orders are still below
$j$. For (ii) take $B_i=iqI-G$ in
$\operatorname{div}H_i=\Delta H_{i-1}$, using $|G|\le1$.
Here divergence is on the last derivative slot.
Consequently
\[
 \|K_{a,j}\|\le C_j\big(\chi+\sqrt\chi\,\mathcal G_j\big)^{1/2}
 \qquad(a<j).
\]

The description of $E_j$ now implies
\begin{equation}\label{eq:normpre}
 \|E_j\|\le C_j\big(\chi+\sqrt\chi\,\mathcal G_j\big)^{1/2}.
\end{equation}
Indeed a proper contraction has at least one factor of order below
$j$, so its $L^2$ norm has this bound. The double contraction with
$a=0$ is $K_{0,c}$, estimated just above for $c=j$ and by induction
otherwise. The normalized trace $\gamma:H_j$ has norm
$O_j(\sqrt\chi)$ by (i) and the trace-free identity on the
original two slots. All remaining factors are uniformly bounded.

For a matrix $F_j$ in the definition of $\mathcal G_j$, transpose
if necessary so that the row list contains at least two tangent
indices. By the permutation estimate we may put the last derivative
in the rows, at a cost of $O_j(\sqrt\chi)$ in the $L^2$ norm of
the Gram matrix. Write $F_{j-1}$ using the same column list and
$Z_i=F_i^\top F_i$ for $i=j,j-1$. The product rule gives
\[
 \Delta Z_i=2\sum_l(\nabla_l F_i)^\top\nabla_l F_i+Y_i,\qquad
 |Y_i|\le C_j(|Z_i|+|E_i|).
\]
Indeed the left or right action of $(i+1)qI-G$ contributes products
of the form $F_i^\top B F_i$ or $B Z_i$ and their transposes.
The first has Hilbert--Schmidt norm at most
$\|B\|_{\op}|Z_i|$ by the Schatten norm product inequality, and
the second has the same bound. For $E_i$ use
\eqref{eq:normaluniform}. The sum at $i=j-1$ is $Z_j$.

Set $Z=Z_j+D Z_{j-1}$. Since $0\le Z_j\le Z$, we have
$|Z_j|\le|Z|$ and $\langle Z,Z_j\rangle
=|Z|^2-D\langle Z,Z_{j-1}\rangle$. Thus
\[
 0\ge\int\langle Z,\Delta Z\rangle\ge
 (2D-C_j)\|Z\|^2-C_{j,D}\|Z\|
      (\|Z_{j-1}\|+\|E_{j-1}\|+\|E_j\|).
\]
Fix $D>C_j+1$ and use \eqref{eq:normpre} to obtain
\[
 \mathcal G_j\le C'_j\big(\sqrt\chi+
                    \sqrt{\sqrt\chi\,\mathcal G_j}\big).
\]
Solving gives $\mathcal G_j=O_j(\sqrt\chi)$, and the estimates
for $K_{a,j}$ and $E_j$ now close the induction.

Differentiating $A_j$ uses $K_{j,j+1}$ with free normal slots,
giving the gradient bound in \eqref{eq:normerror}. To estimate
the pairing with $FH_j$ we use two disjoint contractions. In a
path contract the middle factor with one end and the opposite
end with $FH_j$. Both contractions are proper. A normal multiplier
on either side of a matrix costs at most $\|F\|_{\op}$ in the
Schatten fourth norm. In the double case contract $H_a$ with
$H_c$ and $H_b$ with $H_j$, using $b<j$. The first is proper
if $a>0$, and is $K_{0,c}$ otherwise. The second is $K_{b,j}$.
In these double terms the two normal indices within each chosen
pair are free. Indeed in the tangent curvature action the two
shape operators pair with each other, whereas in the normal
divergence and differentiated $G$ terms the two shape operators
carry the input and output normal indices. Thus the multiplier
$F$ acts between the two resulting tensors. There is no loss
depending on the dimension of the normal space. Both contractions
have norm $O_j(\sqrt\chi)$, so Cauchy--Schwarz gives the desired
estimate. For the metric terms use $k\le\chi$ or the normalized
trace estimate twice. This finishes \eqref{eq:normerror}.

\subsection{Testing the spectrum of the normal Gram matrix}

Define polynomials by
\[
 P_0(z)=z,\qquad
 P_j(z)=z\prod_{i=1}^j(z-iq).
\]
For every smooth real $f$ on $[0,1]$ we claim
\begin{equation}\label{eq:spectest}
 \left|\int\tr(f(G)A_j)-\int\tr(f(G)P_j(G))\right|
 \le C_j\|f\|_{C^1}\chi .
\end{equation}
Indeed $A_0=G$. The product rule gives
\[
 \tfrac12\Delta A_j=A_{j+1}+(j+1)q A_j
 -\tfrac12(GA_j+A_jG)+\operatorname{Sym}(E_j H_j^\top),
\]
with the normal slot taken as the row index.
After testing against $f(G)$, the last term integrates to
$O_j(\|f\|_\infty\chi)$ by \eqref{eq:normerror} and
\eqref{eq:normalop}. For the left side integrate by parts.
The bound $|\nabla f(G)|\le\|f'\|_\infty|\nabla G|$ follows by
the divided difference formula, as in Section~\ref{sec:clusters}.
Both $\|\nabla A_j\|$ and $\|\nabla G\|$ are $O_j(\sqrt\chi)$.
Since $f(G)$ commutes with $G$, the resulting recurrence proves
\eqref{eq:spectest} by applying the preceding estimate at order
$j$ to $z\mapsto(z-(j+1)q)f(z)$. In particular,
\begin{equation}\label{eq:specpos}
 \int\sum_a f(\lambda_a)P_j(\lambda_a)\ge-C_j\|f\|_{C^1}\chi
 \qquad(f\ge0)
\end{equation}
by positivity of $A_j$.

\begin{proof}[Proof of Theorem~\ref{thm:codim}]
All cutoffs below have $C^1$ norms bounded in terms of $L$ alone.
Use \eqref{eq:specpos} at $j=1$ with a nonnegative cutoff equal
to one on $[0,q/2]$ and zero from $3q/4$ onward. As
$P_1(z)=z(z-q)$, this bounds the first sum in
\eqref{eq:gramspectral}.

For $1\le m\le\lceil L\rceil$ take a nonnegative smooth cutoff
$\psi_m$ equal to one for $|z-mq|\le q/2$, supported where
$|z-mq|<3q/4$. For any nonnegative smooth $w$ supported in the
same interval, use \eqref{eq:specpos} with
\[
 (j,f)=(m,w),\quad
 (m+1,w/((m+1)q-z)).
\]
Since $P_{m+1}(z)=(z-(m+1)q)P_m(z)$ these give
\[
 \left|\int\sum_a w(\lambda_a)P_m(\lambda_a)\right|
 \le C_L\|w\|_{C^1}\chi.
\]
Use $w=\psi_m/P_{m-1}$ and
$w=(1+z-mq)\psi_m/P_{m-1}$. Both choices are smooth and
nonnegative, since $P_{m-1}$ has a positive lower bound on the
support. Subtraction yields
\[
 \left|\int\sum_a\psi_m(\lambda_a)(\lambda_a-mq)\right|
 +\int\sum_a\psi_m(\lambda_a)(\lambda_a-mq)^2
 \le C_L\chi .
\]
This proves \eqref{eq:gramspectral}.

Round $\lambda_a/q$ to its nearest integer $m_a$, taking the
smaller integer at ties. Put $N=\sum_a m_a$. At most $2L$ of the
$\lambda_a$ exceed $q/2$. Outside the bands
$|\lambda_a-m_a q|<q/4$, the preceding estimates bound the
integrated number of eigenvalues by $C_L\chi$.
Inside those bands only the cutoff at the nearest positive
multiple contributes, or none if $m_a=0$. Hence the signed
estimates, including the bound on the small eigenvalues, give
\[
 |\mathbb E_M(\alpha-N)|\le C_L\chi .
\]
Also $\mathbb E_M|\alpha-N|^2\le C_L\chi$ by
\eqref{eq:gramspectral} and Cauchy--Schwarz on the at most $2L$
large eigenvalues, using $\sum_a\lambda_a=1$ for the small ones.
Let $N_0$ be a nearest integer to $\alpha$. On $\{N\ne N_0\}$
we have $|N-N_0|\le2|N-\alpha|\le4|N-\alpha|^2$.
The two mean bounds give $|\alpha-N_0|\le C_L\chi$ as claimed.
\end{proof}

\subsection{Pointwise exclusion near the first gap}\label{sec:codimgap}

The preceding argument permits approximation by the integer one.
We exclude this integer by an estimate at a single point. Neither
closedness nor completeness enters the proof.

\begin{proposition}\label{prop:codimgap}
There is an absolute constant $c>0$ such that for every minimal
immersion into a unit sphere of any codimension with constant $S>n$,
\[
 1-\frac nS+\|\Theta\|_{\op}\ge c
\]
at each point.
\end{proposition}

\begin{proof}
Suppose that along a sequence of such points
$t=1-q\to0^+$ and $m=\|\Theta\|_{\op}\to0$.
Write $D=H_1$, $f=|D|^2$, $C_{\nu\beta}=[h^\nu,h^\beta]$ and
$J=\sum_{\nu,\beta}|C_{\nu\beta}|^2$. Use a normal frame parallel
at the point and diagonalizing $G$ there, with largest eigenvalue
$\lambda_1$. Put
\[
 e=1-\lambda_1,\quad f_1=|D^1|^2,\quad
 f_\perp=\sum_{\nu>1}|D^\nu|^2,\quad
 L_{\nu\beta k}=\sum_{ij}h^\nu_{ij} D^\beta_{ijk}.
\]
In particular $f=f_1+f_\perp$ and $\nabla G=L+L^\top$, with
transpose in the normal indices. For every matrix $B$,
\[
 \sum_\nu |[h^\nu,B]|^2
 \le 2\sum_\nu (|h^\nu B|^2+|B h^\nu|^2)\le4m|B|^2.
\]
Every nonzero commutator in $J$ uses an index above one.
Hence $J\le8me$. Pairing \eqref{eq:normsim} with $h$ yields
\[
 f=|G|^2-q+J\le t-e+8me
\]
since $|G|^2\le\lambda_1$. Thus $f+e=O(t)$ and
\begin{equation}\label{eq:codimt}
 t=f+2e+o(t).
\end{equation}

All rows of $L$ except the first have total squared norm at most $ef$.
Since $|h|^2=1$, the vector $L_{11}$ is the negative sum of the
other diagonal entries, so $|L_{11}|^2\le ef_\perp$ by
Cauchy--Schwarz on the underlying tensors. For $\beta>1$,
full symmetry of $D^\beta$ gives
\[
 |L_{1\beta}|^2\le \tfrac13(\lambda_1+2m)|D^\beta|^2 .
\]
Indeed contract against a unit vector $\xi$ and use
$|h^1\odot\xi|^2=(\lambda_1+2|h^1\xi|^2)/3$. Consequently
\begin{equation}\label{eq:codimL}
 |L|^2\le\tfrac13 f_\perp+o(t),\qquad
 |\nabla G|^2\le\tfrac23 f_\perp+o(t).
\end{equation}

We compute $\Delta f$ in two ways. For the first we record
\begin{equation}\label{eq:codimD}
 \langle D,\Delta D\rangle=
 2qf-\sum_\nu\lambda_\nu|D^\nu|^2-6|L|^2+O(mf).
\end{equation}
To verify the coefficient, put
$T_L=\sum_{\nu,\beta}\langle L_{\nu\beta},L_{\beta\nu}\rangle$.
The term $-(\nabla G)h$ obtained by differentiating
\eqref{eq:normsim} contributes $-|L|^2-T_L$.
In the tangent curvature action of \eqref{eq:comm-general},
each of the two slots contributes $-2|L|^2$ from the contraction
of $h^\beta$ with $D^\nu$ in two tangent indices. The divergence
of the normal curvature is
\[
 \sum_l \nabla_l R^\perp_{lk\nu\beta}
   =L_{\nu\beta k}-L_{\beta\nu k}.
\]
It acts on $h^\beta$, giving $T_L-|L|^2$.
These are all the double contractions.
The other metric terms after the leading $2qf$ cost $O(kf)$
because $D$ is trace free. Each remaining extrinsic product
contains two $h$ and two $D$ factors. The two tangent edges before
pairing with $D$ form a path, so we can pair each $h$ with a
different $D$ over exactly one tangent index. Whether or not the
pair also shares a normal index, the cost is at most
$\sqrt m\,|D|$ by the operator norm of $h$ across that splitting.
This proves \eqref{eq:codimD}. Thus by \eqref{eq:codimL},
\[
 \tfrac12\Delta f\ge\langle D,\Delta D\rangle
 \ge f_1+2f_\perp-6|L|^2+o(t)\ge f_1+o(t).
\]

For the second computation we show $\Delta J=O(mt)$.
Write $N^\nu=\sum_\beta[h^\beta,C_{\nu\beta}]$ for the cubic
commutator term of \eqref{eq:normsim}. By duality and the
commutator bound above, $|N|\le2\sqrt{mJ}$. The product rule gives
\[
 \begin{aligned}
 \Delta C_{\nu\beta}
  &=(2q-\lambda_\nu-\lambda_\beta)C_{\nu\beta}
    +[N^\nu,h^\beta]+[h^\nu,N^\beta]\\
  &\quad+2\sum_l[D^\nu_l,D^\beta_l],
 \end{aligned}
\]
where $D_l^\nu=\nabla_l h^\nu$.
Pair with $C$ and sum. The first line costs $O(J)$.
The second line costs $O(mf)$ by the same two pairings between
$h$ and $D$, using the two edges between adjacent $h$ and $D$
in each trace of four matrix factors. Also
$|\nabla C|^2\le16mf$ by the commutator bound. This proves the
claim since $f=O(t)$ and $J\le8me$.

Finally $\langle N^\nu,h^\nu\rangle
=-\sum_\beta|C_{\nu\beta}|^2$. From $f=|G|^2-q+J$ and
\eqref{eq:normsim},
\[
 \begin{aligned}
 \tfrac12\Delta f
 &=|\nabla G|^2+2\sum_\nu\lambda_\nu|D^\nu|^2+
   2q|G|^2-2\tr G^3+O(mt)\\
 &=|\nabla G|^2+2f_1-2t+2e+o(t)\\
 &\le -\tfrac43 f_\perp-2e+o(t)
 \end{aligned}
\]
by \eqref{eq:codimt} and \eqref{eq:codimL}.
Comparing the two calculations yields
$f_1+\tfrac43 f_\perp+2e=o(t)$, contradicting \eqref{eq:codimt}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allgap}]
Take $0<c<1/2$ as in Proposition~\ref{prop:codimgap}.
If $1<\alpha\le1+c/2$, then $\|\Theta\|_{\op}\ge c/2$
everywhere. Hence $\chi\ge c^2/4$ and both bounds follow.
For $\alpha\ge1+c/2$ the distance from $\alpha$ to the integers
starting at two is at most $2/c$ times its distance to
$\mathbb Z$. Theorem~\ref{thm:codim} proves the distance bound.
Applying it with $L=2$ gives the first assertion when $\alpha<2$.
\end{proof}

\subsection{Sharp order from Clifford systems}\label{sec:codimsharp}

Every integer $r\ge2$ occurs as a limit of $S/n$ from below,
already in fixed codimension $r$. The examples are the focal
manifolds $M_+$ of Ferus, Karcher and M\"unzner
\cite[Sections 4.2 and 4.5]{FKM}. We compute the quantities in
Theorem~\ref{thm:codim} to determine the order of its error.

Take real symmetric matrices $P_1,\ldots,P_r$ on $\R^N$ with
$P_aP_b+P_bP_a=2\delta_{ab}I$. For arbitrarily large $N$ one may
use direct sums of the exterior algebra of $\R^r$, with $P_a$
exterior multiplication by the $a$th basis vector plus its adjoint.
Take a connected component of
\[
 M_+=\{x\in\mathbb S^{N-1}:\langle P_a x,x\rangle=0,\ 1\le a\le r\}.
\]
This set contains a unit scalar in one summand. The vectors $P_ax$
are an orthonormal normal frame in the sphere, so $n=N-1-r$.
The shape operator $A^a$ in direction $P_ax$ is the tangential
compression of $-P_a$. Its trace vanishes, since $P_a$ is conjugate
to $-P_a$ by any $P_b$ with $b\ne a$, and the diagonal entries on
$x,P_1x,\ldots,P_rx$ all vanish.

For fixed $a$ the $r-1$ vectors $P_aP_bx$, $b\ne a$, are
orthonormal and tangent. Indeed a product of three distinct
generators is skew-symmetric. Let $\Pi_a$ project onto their span.
The normal component of $P_a v$ for tangent $v$ has squared length
$|\Pi_a v|^2$, and its radial component vanishes. Thus
\[
 (A^a)^2=I-\Pi_a,\qquad S=r(n-r+1),\qquad
 \Theta=\frac{rI-\sum_a\Pi_a}{r(n-r+1)}.
\]
The same calculation applies after any orthogonal change of the generators. The shape operators are therefore mutually orthogonal by polarization. All the ranges of $\Pi_a$ together span at most $\binom r2$
dimensions. For $n>\binom r2$ we obtain
\[
 \|\Theta\|_{\op}=\frac{1}{n-r+1},\qquad
 \frac1n\le\chi\le\frac{1}{n-r+1}.
\]
As $n\to\infty$ with $r$ fixed, $\operatorname{dist}(S/n,\mathbb Z)$
equals $r(r-1)/n$ eventually. Its ratio to $\chi$ therefore tends
to $r(r-1)$. In particular the power one of $\chi$ is sharp even
in codimension two, and any admissible $C_L$ for $L\ge2$ satisfies
\[
 C_L\ge\lfloor L\rfloor(\lfloor L\rfloor-1).
\]
For $r=2$ one may take $P_1(u,v)=(u,-v)$ and $P_2(u,v)=(v,u)$
on two equal Euclidean summands. This gives the Stiefel manifold
of orthogonal two-frames scaled by $1/\sqrt2$, with
$S=2n-2$ and $\chi=1/(n-1)$.

\section{A determinant identity for local quantization in arbitrary codimension}
\label{sec:localnormal}

We prove Theorem~\ref{thm:localnormal}. We return to the notation of
Section~\ref{sec:codim}, allowing a complete minimal immersion of
any codimension with constant $n<S\le Ln$, and put $m=\|\Theta\|_{\op}$. Use the heat
operator $P_s$ in the scaled metric as in Section~\ref{sec:localquant}.

The obstacle in transferring the spectral argument to one ball is
that even the first step contains $\Delta G$, a matrix whose trace
vanishes but whose entries have no corresponding pointwise identity.
We use the coefficients of a determinant instead. All the leading
terms will be nonnegative, and the single trace $\tr G=1$ will
suffice at every order.

\subsection{Operator norms under heat averaging}

For each $j$, let $b_j$ be the maximum of $\|F\|_{\op}^2$ over
the matrix splittings of $H_j$ with at least one tangent index
on each side, and put $M_j=\max_{0\le i\le j}b_i$. Thus
$b_0=m\ge1/n$. We claim
\begin{equation}\label{eq:localop}
 P_v M_j(x)\le C_j(s-v)^{-j}P_s m(x)
 \qquad (0\le v<s\le1).
\end{equation}
The bounds \eqref{eq:normaluniform} for fixed $j$ hold on complete
immersions by the cutoff argument of Section~\ref{sec:localquant},
as the pointwise commutation estimates used for
\eqref{eq:normaluniform} are unchanged and $\operatorname{Ric}\ge-g$
in the scaled metric.

Here $|\cdot|_*$ denotes the trace norm. The commutation identities yield the following pointwise estimates.
\begin{align}
 |E_i|&\le C_i\sqrt{M_i},&
 |E_i H_i^\top|_*&\le C_i M_i,\label{eq:localE}\\
 |\nabla A_i|+|\nabla\tr A_i|&\le C_i\sqrt{M_{i+1}},&
 |H_{i+1}-\pi H_{i+1}|&\le C_i\sqrt{M_i}.\label{eq:localgrad}
\end{align}
In the second expression of \eqref{eq:localE}, the normal index
is the row index. In \eqref{eq:localgrad}, $\pi$ is any permutation
of the tangent slots. Indeed, any proper contraction between
orders at most $i$ costs at most $C_i\sqrt{M_i}$ by using the
operator norm on one factor and the Hilbert--Schmidt norm on
the other. The same bound holds for $K_{a,b}$, $a<b\le i$,
by using the operator norm on $H_b$. Put the normal index of
$H_b$ with the shared slots in the trace convention and with the
unshared slots in the free convention. This proves both gradient
estimates, including the separate estimate on the trace.
The curvature commutations proving the permutation bound in
Section~\ref{sec:codim} contain a proper contraction of lower
orders or a metric term of size $O_i(n^{-1/2})$.
For $E_i$ use the path and double contractions from the same
section and the normalized trace bound obtained by permutation.
Pairing with $F H_i$ for any normal multiplier $\|F\|_{\op}\le1$
permits two disjoint contractions exactly as in
\eqref{eq:normerror}, now pointwise. This gives the trace norm
by duality, also at $i=0$ where only paths occur.

We give the heat comparison in detail. For splittings $F_i$ put
$Z_i=F_i^\top F_i$. The estimates above and the product rule give
\begin{equation}\label{eq:opproduct}
 \Delta Z_i=2\sum_l(\nabla_lF_i)^\top\nabla_lF_i+Y_i,
 \qquad \|Y_i\|_{\op}\le C_i M_i .
\end{equation}
For the error term use $\|F_i\|_{\op}|E_i|\le C_i M_i$.
The action of $(i+1)qI-G$ on either side costs at most
$(i+2)\|F_i\|_{\op}^2$ for each product.

For a finite family of self-adjoint matrices on metric
bundles, use their direct sum $\mathcal Z$ and write
\[
 U_\tau=\tau^{-1}\log\tr\exp(\tau\mathcal Z),\qquad
 W_\tau=\frac{\exp(\tau\mathcal Z)}{\tr\exp(\tau\mathcal Z)}
 \quad(\tau>0).
\]
For $R$ the total rank and $B$ the largest eigenvalue of
$\mathcal Z$,
\[
 B\le U_\tau\le B+\tau^{-1}\log R,\qquad
 \tr(W_\tau\mathcal Z)\ge B-\tau^{-1}\log R.
\]
The latter estimate follows from the entropy bound for the
eigenvalues of $W_\tau$. The function defining $U_\tau$ is convex
with differential $W_\tau$. In a diagonal frame the diagonal
part of its Hessian is $\tau$ times a weighted variance, and the
off-diagonal coefficients are the nonnegative divided differences
of the exponential divided by its trace. Thus for a time variable $u$,
\[
 (\partial_u+\Delta)U_\tau
 \ge\tr\big(W_\tau(\partial_u+\Delta)\mathcal Z\big).
\]
One can take the spatial second derivatives in parallel frames
along geodesics. We apply \eqref{eq:dynkinlocal} before letting
$\tau\to\infty$, so all derivative bounds needed for smooth
testing may depend on the fixed immersion and on $\tau$.
At order zero take the single matrix $\Theta$. By
\eqref{eq:opproduct}, $\Delta U_\tau\ge-C m\ge-C U_\tau$,
which proves \eqref{eq:localop} for $j=0$ upon applying the heat
identity to $e^{Cu}U_\tau$.

Suppose $j\ge1$. Use the family of splittings of $H_j$ with
the last derivative in the rows and at least one more tangent
slot in the rows. Keep at least one tangent slot in the columns.
Each has a corresponding splitting of $H_{j-1}$ with the same
columns. Denote the maximum of $\|Z_j\|_{\op}$ in this family
by $b'_j$. By transposition and \eqref{eq:localgrad},
\[
 M_j\le 2b'_j+C_j M_{j-1}.
\]
Fix $w=(v+s)/2$, $\phi(u)=(w-u)/(w-v)$ on $[v,w]$, and
$D=C'_j/(s-v)$ with $C'_j$ sufficiently large. Use the family
$\phi Z_j+D Z_{j-1}$. As the derivative in the rows gives
$\sum_l(\nabla_l F_{j-1})^\top\nabla_l F_{j-1}=Z_j$,
each block satisfies
\[
 (\partial_u+\Delta)(\phi Z_j+D Z_{j-1})
 \ge D Z_j-C_j\big(\phi M_j+D M_{j-1}\big)I .
\]
For the maximum $B$ of the block eigenvalues we have
$\phi M_j\le2B+C_j M_{j-1}$. Moreover,
\[
 \tr\big(W_\tau\operatorname{diag}(Z_j)\big)
 \ge B-\tau^{-1}\log R-D M_{j-1},
\]
since $0\le\phi\le1$. Hence
\[
 (\partial_u+\Delta)U_\tau
 \ge (D-2C_j)B-C''_jD^2M_{j-1}-D\tau^{-1}\log R .
\]
For $D\ge2C_j+1$ we may drop the first term.
At $w$ the largest eigenvalue is at most $D M_{j-1}$ and at $v$
it is at least $b'_j$. Integrate from $v$ to $w$ with
\eqref{eq:dynkinlocal} and take $\tau\to\infty$. This yields
\[
 P_v b'_j(x)\le D P_w M_{j-1}(x)
     +C''_jD^2\int_v^w P_u M_{j-1}(x)\,du .
\]
Since $s-u\ge(s-v)/2$ throughout, induction proves
\eqref{eq:localop}.

\subsection{Nonnegative coefficients of the normal determinant}

We use the formal series
\[
 B(z)=I+\sum_{l\ge1}\frac{z^l}{l!}A_{l-1},\qquad
 \det B(z)=\sum_{r\ge0}\frac{z^r}{r!}T_r .
\]
Then $T_0=T_1=1$ and $T_r\ge0$. For any fixed coefficient we
may truncate the matrix polynomial at that order. Write each
positive semidefinite coefficient as a sum of rank-one matrices
and apply Cauchy--Binet to the Gram matrix formed from their
vectors and an orthonormal basis for the constant term. Each
minor contributes a square times a nonnegative monomial.

With $\mathcal D=\Delta/2$ the recurrence for $A_i$ gives
\[
 \mathcal D B=(1+qz)B'-\tfrac12(GB+BG)+\mathcal E(z).
\]
The constant coefficient cancels since $A_0=G$.
By \eqref{eq:localE}, the trace norm of the coefficient of $z^l$
in $\mathcal E$ is at most $C_l M_{l-1}$ for $l\ge1$.
Apply the differential of the determinant at $B$ to this identity.
The first two terms yield
$(1+qz)(\det B)'-(\tr G)\det B$.
The chain rule thus gives, for $r\ge1$,
\begin{equation}\label{eq:detheat}
 \mathcal D T_r=T_{r+1}+(rq-1)T_r+R_r,\qquad
 |R_r|\le C_r M_{r-1}.
\end{equation}
To verify the dimension independence of the remainder, use
$\det(I+X)=\exp(\tr\log(I+X))$ formally with $X=B-I$.
Each coefficient is a fixed polynomial in traces of words in
the $A_i$, with total weight $r$ when $A_i$ has weight $i+1$.
All undifferentiated factors have bounded trace norm by
\eqref{eq:normaluniform}. Any term with one error insertion
is bounded by its trace norm times a constant. The Hessian
in the chain rule inserts two gradients of weights $l,l'$ with
$l+l'\le r$. In a trace of length one use the trace gradient
in \eqref{eq:localgrad}. In every longer trace use
Hilbert--Schmidt norms for the two gradients if they occur together,
or for a gradient and one other factor if they occur separately.
Cauchy--Schwarz in the derivative index bounds these terms by
$C_r\sqrt{M_lM_{l'}}\le C_r M_{r-1}$. This proves
\eqref{eq:detheat}. For example the first nontrivial coefficient
is $T_2=|H_1|^2+1-\tr G^2=1-q+J$, so that $R_1=-J$ in the
notation of Section~\ref{sec:codimgap}.

\begin{proof}[Proof of Theorem~\ref{thm:localnormal}]
Take $s\le1$ and $a=\lfloor\alpha\rfloor$. Set $y_r(v)=P_v T_r(x)$.
The heat identity and \eqref{eq:detheat} give
\[
 y_{r+1}=(\tfrac12\partial_v+1-rq)y_r-P_v R_r(x).
\]
Integrate the iteration from $y_1=1$ to $y_{a+2}$ against
$s^{-1}\psi(v/s)$, where $\psi$ is a nonnegative smooth function
supported in $(0,1/2)$ with integral one. By \eqref{eq:localop},
$|P_v R_r(x)|\le C_r s^{-(r-1)}P_s m(x)$ on the support.
Each such term receives at most $a+1-r$ derivatives, transferred
to the test function by integration by parts. Since $T_{a+2}\ge0$,
\[
 \prod_{i=1}^{a+1}(1-iq)\ge -C_L s^{-a}P_s m(x).
\]
The product is nonpositive. Its absolute value is at least
$c_L\operatorname{dist}(\alpha,\mathbb Z)$, since the last two
factors contribute $(\alpha-a)(a+1-\alpha)/\alpha^2$ in absolute
value and all earlier factors are bounded below in terms of $L$.
Proposition~\ref{prop:codimgap} and \eqref{eq:localop} at $j=0$ and $v=0$
bound $P_s m(x)$ from below by a positive constant when $\alpha$
is sufficiently close to one. This excludes the integer one after
adjusting $C_L$. The semigroup property treats $s>1$.

On the stated ball $S\Theta\le K I$, so $\alpha\le K$ by taking
traces. As $1/n\le m\le1$, the heat tail estimate in the proof
of Corollary~\ref{cor:ball} gives $P_s m(x)\le C_r K/S$ at its
center for a fixed $s=s(r)>0$. Multiplication by $n$ completes
the proof.
\end{proof}

\section{Reduction to codimension two near the second integer}
\label{sec:reductiontwo}

We first prove reduction near $2n$. In this case the first
normal space already supplies every normal direction and
its dimension is determined. The next section treats arbitrary
integers using higher derivatives.

\begin{theorem}\label{thm:reductiontwo}
There exists an absolute $\delta>0$ with the following property.
Let a complete connected minimal immersion in the unit sphere
have constant $S>n$. Assume
\[
 \|\Theta\|_{\op}\le\delta\quad\text{everywhere},\qquad
 S\le(2+\delta)n .
\]
Then the image lies in a totally geodesic $\mathbb S^{n+2}$,
and the first normal space has dimension two everywhere.
Writing $\mu=\sup_M\|\Theta\|_{\op}$, the two nonzero
eigenvalues of $G$ satisfy
\[
 |\alpha-2|+\sup_M\left(
 |\nabla h|^2+\sum_{a=1}^2(\lambda_a-1/2)^2\right)\le C\mu.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:localnormal}, $|\alpha-2|\le C\mu$ for
small enough $\delta$. The scaled Ricci curvature is bounded
below by $(q-k-\mu)g$, so $M$ is compact by Bonnet--Myers.
We may arrange the eigenvalues in decreasing order, appending
zeros by a totally geodesic inclusion if necessary. Use
$f=|H_1|^2$, $J=\sum_{\nu,\beta}|[h^\nu,h^\beta]|^2$
as in Section~\ref{sec:codimgap}.

We first distinguish the possible spectra at a point.
The first determinant coefficients are
\[
 T_2=f+1-\tr G^2=1-q+J,\qquad
 T_3=\tr A_2+3\tr((I-G)A_1)+6e_3(G),
\]
where $e_3$ is the third elementary symmetric polynomial.
By \eqref{eq:localop}, $M_1\le C\mu$. The commutator
calculation for $\Delta J$ in Section~\ref{sec:codimgap} gives
$|\Delta J|\le C(J+\mu f)\le C\mu$, using $J\le4\mu$
and the uniform bound on $f$. Applying \eqref{eq:detheat} at
$r=2$ yields
\[
 3(1-\lambda_1) f+6 e_3(G)\le T_3\le C\mu.
\]
Since $f=\tr G^2-q+J\ge0$, we have
$\lambda_1\ge\tr G^2\ge 1/2-C\mu$.
If $\lambda_1\ge 4/5$, then $f\ge\lambda_1^2-q$
is bounded below by an absolute positive constant, giving
$1-\lambda_1\le C\mu$. Otherwise $f\le C\mu$. In that case
$\sum_{a>1}\lambda_a>1/5$, and
\[
 2e_3(G)\ge
 \lambda_1\left((1-\lambda_1)^2-\sum_{a>1}\lambda_a^2\right)
 \ge\lambda_1(1-\lambda_1)\sum_{a>2}\lambda_a .
\]
It follows that $\sum_{a>2}\lambda_a\le C\mu$ and hence
$\sum_{a=1}^2(\lambda_a-1/2)^2\le C\mu$ from $\tr G^2=q+O(\mu)$.
The two alternatives are disjoint and separated, so by
connectedness a single alternative holds throughout $M$.

Let $l=1$ or $2$ be the number of large eigenvalues, and write
$a\le l$ and $b>l$ for the two index ranges. Put
$e=\sum_{b>l}\lambda_b$ and $f_w=\sum_{b>l}|D^b|^2$, where
$D=H_1$ and we diagonalize $G$ at the point. The function $e$ is
smooth by separation. The spectral derivative formula gives
\[
 \tfrac12\Delta e=
 f_w+qe-\sum_{b>l}\lambda_b^2
 -\sum_{b>l,\nu}|[h^b,h^\nu]|^2
 -\sum_{a\le l<b}\frac{|\nabla G_{ab}|^2}{\lambda_a-\lambda_b}.
\]
Indeed the derivative of the small spectral projection in a
mixed entry is $\nabla G_{ab}/(\lambda_b-\lambda_a)$, by
differentiating its commutation with $G$. Its two diagonal
blocks have zero derivative by idempotence. The first four
terms follow from \eqref{eq:normsim}.

Write $\nabla G_{ab}=L_{ab}+L_{ba}$ as in
Section~\ref{sec:codimgap}. For the first term, full symmetry
of $D^b$ gives
\[
 \sum_{a\le l<b}\frac{|L_{ab}|^2}{\lambda_a-\lambda_b}
 \le \left(\frac{l}{3}+C\mu\right)f_w
\]
by $|L_{ab}|^2\le (\lambda_a+2\mu)|D^b|^2/3$.
For the other term use the operator norm of the splitting of
$D$ with two tangent indices in the columns and the remaining
tangent and normal indices in the rows. This gives
\[
 \sum_{a\le l<b}|L_{ba}|^2\le M_1\sum_{b>l}|h^b|^2\le C\mu e.
\]
In particular the error is proportional to $e$ even when $f$
is bounded away from zero. The commutator sum costs at most
$4\mu e$. Combining the estimates with
$|X+Y|^2\le(6/5)|X|^2+6|Y|^2$ gives
\[
 \tfrac12\Delta e\ge (1/5-C\mu)f_w+(q-C\mu)e .
\]
Compactness forces $e=f_w=0$.

The first normal space, the span of the values of $h$, now has
constant rank $l$. It is parallel in the normal bundle since all
values of $\nabla h$ lie in it. The subbundle of the trivial
Euclidean bundle spanned by the position vector, the tangent
bundle and this first normal space is therefore parallel for
the Euclidean connection, by the Gauss and Weingarten formulas.
It is a fixed subspace of dimension $n+1+l$. For $l=1$ this
would give a hypersurface with stable rank at least $1/\mu$
everywhere and $\alpha=2+O(\mu)$, contrary to
Theorem~\ref{thm:main} for sufficiently small $\delta$.
Thus $l=2$, proving all assertions.
\end{proof}

\section{A sharp codimension bound at every integer}
\label{sec:allreduction}

We prove Theorem~\ref{thm:allreduction}. Sharpness follows from
the examples of Section~\ref{sec:codimsharp}, since their shape
operators are orthogonal and nonzero. At higher integers we allow
higher derivatives to supply additional normal directions.
We use the degree of the determinant from
Section~\ref{sec:localnormal} to find a uniform spectral gap
for all these directions together.

\subsection{Separation of the normal spaces}

By Theorem~\ref{thm:localnormal} we have $a\ge2$ and
$|q-1/a|\le C_L\mu$ when $\delta_L$ is small. Constants below
may depend on $L$. The manifold is compact by the scaled Ricci
bound $(q-k-\mu)g$. By \eqref{eq:localop}, $M_i\le C_i\mu$
everywhere. We claim the pointwise bounds
\begin{equation}\label{eq:detcoefflimit}
 T_a\ge c_L>0,\qquad 0\le T_r\le C_L\mu\quad(a<r\le2a).
\end{equation}
Indeed for $y_r(v)=P_vT_r(x)$ the test function argument in
Theorem~\ref{thm:localnormal} with $s=1$ gives
\[
 \int\psi(v)y_r(v)\,dv=\prod_{i=1}^{r-1}(1-iq)+O_L(\mu)
 \quad(1\le r\le2a).
\]
Each $T_r$ is bounded by the trace polynomial formula.
Since $y_r'\ge-C_L(y_r+\mu)$ by \eqref{eq:detheat} and
positivity, the estimates for $r>a$ follow by comparison
with the value at zero. At order $a$ the recurrence now gives
$|y_a'|\le C_L\mu$, proving the remaining estimate.

Choose a number $0<\varepsilon<1$ to be fixed in terms of $L$,
and put
\[
 B_\varepsilon=\sum_{i=0}^{a-1}\varepsilon^i A_i.
\]
We show that at every point some $1\le l\le a$ satisfies
\begin{equation}\label{eq:Bsplit}
 \beta_l\ge c_{L,\varepsilon},\qquad
 \sum_{b>l}\beta_b\le C_{L,\varepsilon}\mu,
\end{equation}
where $\beta_b$ are the eigenvalues of $B_\varepsilon$ in
decreasing order.
At a point take a list of vectors $u_j$ of weights
$d_j\in\{1,\ldots,a\}$ with
$\sum_{d_j=d}u_j u_j^\top=A_{d-1}/d!$.
For any subset $I$ of this list let $V_I$ be the squared
volume of its parallelepiped and $d(I)=\sum_{j\in I}d_j$.
By Cauchy--Binet
\[
 \sum_{d(I)=a}V_I=T_a/a!,\qquad
 \sum_{d(I)=r}V_I\le T_r/r!\quad(r>a),
\]
where the inequality allows for the omitted higher weights.
Some $l$ thus satisfies
\[
 \sum_{d(I)=a,\ |I|=l}V_I\ge c_L .
\]
Each such $I$ with $V_I>0$ spans an $l$-plane $W_I$.
Adjoining one vector gives
\[
 V_I\tr(\Pi_{W_I^\perp}B_\varepsilon)
 =\sum_{j\notin I}\varepsilon^{d_j-1}d_j!\,V_{I\cup\{j\}} .
\]
The trace is at least the sum of the eigenvalues past $l$.
Summing on $I$, each extended set occurs at most $l+1$ times,
and its weight is between $a+1$ and $2a$.
This proves the tail estimate. Also
$e_l(B_\varepsilon)\ge c_{L,\varepsilon}$
by the same volume formula, while
$e_l(B_\varepsilon)\le(\tr B_\varepsilon)^{l-1}\sum_{b\ge l}\beta_b$.
Together these prove \eqref{eq:Bsplit}.
For small enough $\mu$ the two spectral ranges are separated,
so the rank $l$ is constant by connectedness.

\subsection{Vanishing of the small spectral part}

Let $P$ be the small spectral projection of $B_\varepsilon$ and set
\[
 e_i=|P H_i|^2,\quad
 e=\tr(P B_\varepsilon)=\sum_{i=0}^{a-1}\varepsilon^i e_i,
 \qquad F=\sum_{i=0}^{a-1}\varepsilon^i e_{i+1}.
\]
The projections act on normal indices. At a point in a
diagonal frame, use $b>l$ for small directions and $c\le l$
for large ones. As in Section~\ref{sec:reductiontwo},
\begin{equation}\label{eq:etail}
 \tfrac12\Delta e=\tr(P\mathcal D B_\varepsilon)
       -\sum_{c\le l<b}\frac{|\nabla (B_\varepsilon)_{cb}|^2}
                                     {\beta_c-\beta_b}.
\end{equation}
The expansion of $E_i$ gives
\[
 |P E_i|\le C_L\sum_{j=0}^i\sqrt{e_j}\quad(i\ge1),\qquad
 |P E_0|\le C_L\sqrt{\mu e_0}.
\]
The free normal index belongs to a single factor, projected before
contracting. All others are bounded, and metric traces come
with normalized metrics. At order zero a path permits a tangent
contraction using the operator norm of an unprojected copy of $h$.
Also $\tr(PGB_\varepsilon)\le e_0 e$ since $P$ commutes
with $B_\varepsilon$ and $\tr(PG)=e_0$.
Since $\sum_{i=1}^{a-1}\varepsilon^i\sum_{j\le i}e_j
\le C_L\varepsilon(e+F)$, the recurrence for $A_i$ gives
\begin{equation}\label{eq:epositive}
 \tr(P\mathcal D B_\varepsilon)\ge
 F+qe-e^2-C_L\sqrt\mu\, e-C_L\varepsilon(e+F).
\end{equation}
Here $C_L$ is independent of $\varepsilon$.

To bound the spectral derivative, write its numerator before
squaring as $X_{cb}+Y_{cb}$ with
\[
 X_{cb}=\sum_{i=0}^{a-1}\varepsilon^i H_i^c:H_{i+1}^b,\qquad
 Y_{cb}=\sum_{i=0}^{a-1}\varepsilon^i H_i^b:H_{i+1}^c.
\]
The colon contracts all tangent slots except the last derivative.
The operator norm of the splitting of $H_{i+1}$ with the free
derivative and the normal index in the rows gives
$\sum_{c,b}|Y_{cb}|^2\le C_L\mu e$.

We claim that, for fixed $\varepsilon$ as $\mu\to0$,
\begin{equation}\label{eq:tailsym}
 \sum_{c,b}|X_{cb}|^2/\beta_c
 \le \big(\tfrac12+o(1)\big)F+o(1)e .
\end{equation}
Test the left side in square root against tangent vectors
$\xi_{cb}$ with $\sum_{c,b}|\xi_{cb}|^2=1$. Put
\[
 Z_{ib}=\sum_{c\le l}\frac{H_i^c\otimes\xi_{cb}}{\sqrt{\beta_c}}.
\]
Diagonalization gives $\sum_{i,b}\varepsilon^i|Z_{ib}|^2=1$.
Let $\sigma$ swap the last two tangent slots and let
$Q=(1+\sigma)/2$. Then
\[
 \sum_{i,b}\varepsilon^i|QZ_{ib}|^2
 =\tfrac12+\tfrac12\sum_{i,b}\varepsilon^i
                    \langle Z_{ib},\sigma Z_{ib}\rangle
 \le \tfrac12+C_{L,\varepsilon}\mu.
\]
Indeed in each cross product one tangent vector contracts with
each of the two $H_i$ factors. Both operator norms are at most
$C_L\sqrt\mu$, and there are at most $a$ large directions.

On the other side of the pairing,
\[
 \sum_{i,b}\varepsilon^i |(I-Q)H_{i+1}^b|^2
 \le C_{L,\varepsilon}\mu e .
\]
At $i=0$ this is Codazzi. For $i\ge1$ the difference is half
the curvature commutator on $H_{i-1}$. Its tangent action is
bounded by $C_L\sqrt{\mu e_{i-1}}$ in the projected tensor norm. The metric part costs $O(k\sqrt n)$ and the shape part contains
a tangent contraction with $h$. For the normal action, the
curvature terms are products of $P h$, $h$ and $H_{i-1}$.
Contract $P h$ and $h$ on the common tangent slot first, at cost
$\sqrt{\mu e_0}$, and then use the bounded norm of $H_{i-1}$.
These estimates give the displayed bound.
Consequently
\[
 \left|\sum_{c,b}\frac{\langle X_{cb},\xi_{cb}\rangle}
                              {\sqrt{\beta_c}}\right|
 =\left|\sum_{i,b}\varepsilon^i\langle H_{i+1}^b,Z_{ib}\rangle\right|
 \le \sqrt{(1/2+C_{L,\varepsilon}\mu)F}
          +C_{L,\varepsilon}\sqrt{\mu e},
\]
which proves \eqref{eq:tailsym}. Since
$\beta_c-\beta_b=(1+o(1))\beta_c$ uniformly, the last sum in
\eqref{eq:etail} is at most $(1/2+o(1))F+o(1)e$.

\begin{proof}[Proof of Theorem~\ref{thm:allreduction}]
Choose $\varepsilon$ small in terms of $L$ in
\eqref{eq:epositive}, then choose $\delta_L$ small in terms
of $L,\varepsilon$. As $q\ge1/L$ and $e\le C_{L,\varepsilon}\mu$,
we obtain
$\Delta e\ge F/2+e/L$.
Integration gives $e=F=0$. The image of $B_\varepsilon$
is now the rank $l$ span of the values through $H_{a-1}$,
and $H_a$ also takes values there. Differentiating local spanning
sections shows that this subbundle is parallel. The Euclidean
argument of Section~\ref{sec:reductiontwo} gives the claimed
totally geodesic sphere.
\end{proof}

\section{Uniform growth of the higher codimension constants}
\label{sec:normalgrowth}

\begin{theorem}\label{thm:normalgrowth}
In Theorems~\ref{thm:allgap}, \ref{thm:localnormal}
and \ref{thm:codim} one may take
\[
 C_L=\exp\!\big(C L\log(2L)\big)
\]
for an absolute constant $C$. In Theorem~\ref{thm:allreduction}
one may take $\delta_L=\exp(-C L\log(2L))$.
\end{theorem}

We give the details of the growth estimate. In this section write
$\mathcal P(j)$ for any fixed polynomial upper bound in $j+2$
with positive absolute coefficients. It may change from line to
line. Such bounds are independent of the parameters $B,K$ in
the weights below, unless explicitly stated otherwise.

\subsection{Fourth norms with factorial weights}

Put $\eta=\sqrt\chi$, and write
\[
 U_i=c_0^i(i!)^A,\qquad N_i=K^i(i!)^B,
 \qquad B\ge A,\quad K\ge c_0.
\]
For suitable absolute $c_0,A$ we have $\sup|H_i|\le U_i$
in arbitrary codimension. The proof of \eqref{eq:growth-hs}
applies with a change of the initial bound for $H_1$.
Indeed \eqref{eq:normsim} gives $|H_1|^2\le5$, and the commutation
formula has just one additional normal slot. Differentiating the
cubic terms in \eqref{eq:normsim} gives the same multinomial
bound for orders adding to $i$. Multiplication by $c_0^i$
preserves the factorial comparison at every step.

For $j\ge1$ let $P_j^*$ be the maximum $L^2$ norm of a permutation
error of $H_j$ and $R_j^*=\|[\nabla,\nabla]H_{j-1}\|$,
including the two free derivative indices. We shall prove
\begin{equation}\label{eq:normaluniformweights}
 \mathcal G_j\le N_j^2\eta,\qquad
 \max_{a<j}\frac{\|K_{a,j}\|}{N_a}\le C_*N_j\eta,\qquad
 \|E_j\|\le C_*\mathcal P(j)N_j\eta
\end{equation}
with fixed $C_*,B,K$. Both normal conventions are included.

Assume \eqref{eq:normaluniformweights} below $j$. At order zero
use $\mathcal G_0=\eta$ and $\|E_0\|\le C\eta$. As in
Section~\ref{sec:quartic-growth}, the inequality
\[
 \binom{i}{a,b,c}N_aN_bN_c\le N_i
 \qquad(a+b+c=i)
\]
absorbs the multiplicities from every differentiated cubic
term. The number of choices of derivative orders, commutation
steps and slots is polynomial. The proper contractions in the
permutation and commutator estimates all have lower orders.
Thus
\begin{equation}\label{eq:normalpermutationweights}
 P_j^*+R_j^*\le\mathcal P(j)N_{j-1}\eta .
\end{equation}
For $P_j^*$ an adjacent interchange has total order $j-2$ and
there are at most $(j+2)^2$ interchanges. For $R_j^*$ the total
order is $j-1$. The metric terms use $k\sqrt n\le\eta$.

Write $X=\mathcal G_j/(N_j^2\eta)$ and $D=1+\sqrt X$. We first
show, in the inner induction of Lemma~\ref{lem:normalfull},
\begin{equation}\label{eq:normalKweights}
 \|K_{a,j}\|\le C_* N_aN_j\eta D\qquad (a<j).
\end{equation}
A proper contraction of orders $b,c\le j$ costs at most
$N_bN_c\eta$ times one factor $\sqrt X$ for each occurrence of
order $j$. Use the canonical placement of the slots in the proof
of Lemma~\ref{lem:normalfull}. Write $Y$ for the norm of that
contraction divided by $N_a N_j\eta$. The passage to other slots
costs at most
\[
 \frac{U_a P_j^*}{N_aN_j\eta}
 \le\frac{\mathcal P(j)}{Kj^B}.
\]

Divide the two integrations by parts by $(N_a N_j\eta)^2$.
The products estimated by two proper contractions contribute
at most $C D^2$ in total, with $C$ absolute. In fact their
weight ratios are one or
\[
 \frac{N_{a+1}N_{j-1}}{N_aN_j}
     =\left(\frac{a+1}{j}\right)^B\le1.
\]
There are at most two occurrences of order $j$ and the number
of products is absolute. The commutator contribution is at most
$\mathcal P(j)/(K^2j^{2B})$ by
\eqref{eq:normalpermutationweights} and the factor $N_a N_{j-1}\eta$
from the other contraction.

For $a>0$ the terms with a divergence on $H_a$ have bound
\[
 C_*\mathcal P(j)\left(
 \frac{N_{a-1}N_{j-1}}{N_aN_j}\,Y+
 \frac{N_{a-1}N_{j-1}}{N_a N_j}\,D\right).
\]
Indeed the first divergence pairs with $H_{j-1}$ at cost at most
$C_*\mathcal P(j) N_{a-1}N_{j-1}\eta$, using the lower-order
contraction and $\|E_{a-1}\| U_{j-1}$. The second pairs with
$H_j$ at cost $C_*\mathcal P(j)N_{a-1}N_j\eta D$ by the inner
induction and $\|E_{a-1}\| U_j$. The other pair in this term costs
$N_aN_{j-1}\eta$. The leading normal multiplier has the form
$aqI-G$ and introduces only a factor $a+1$. For $a=0$ both
divergences vanish.

Consequently, taking $B$ larger than the degrees of the fixed
polynomials and $K$ large enough depending on $C_*$, we have
$Y^2\le C D^2+Y+D+1$ with an absolute $C$. The permutation cost
is at most one. Thus $C_*$ may first be fixed so large that the
right side of \eqref{eq:normalKweights} can in fact be divided
by two. This closes the inner induction.

The expansion used for \eqref{eq:normpre} now gives
\[
 \|E_j\|\le \tfrac12 C_*\mathcal P(j)N_j\eta D .
\]
The polynomial here can be fixed before the induction. It counts
the commutator choices and order triples, including the trace
estimate \eqref{eq:normalpermutationweights}. Proper contractions
in the expansion have at most one factor of order $j$. The only
full contractions use $K_{0,c}$ with $c\le j$, so this estimate
uses \eqref{eq:normalKweights} but no preceding error estimate
for an $E_i$. For a path in which an end is contracted against
the middle factor, the remaining factor has bound $U_i\le N_i$.

In the final Gram step of \eqref{eq:normalop} the bound on $Y_i$
can be written
\[
 |Y_i|\le C(i+2)|Z_i|+2U_i|E_i|.
\]
The multiplier in $Z_j+D'Z_{j-1}$ can be taken proportional
to $j+2$. Including the permutation error $2U_jP_j^*$ yields
\[
 \mathcal G_j\le \mathcal P(j)\big(
 \mathcal G_{j-1}+U_j\|E_j\|+
 U_{j-1}\|E_{j-1}\|+U_jP_j^*\big).
\]
After division,
\[
 X\le C_*\mathcal P(j)\left(
 (K^2j^{2B})^{-1}+(c_0/K)^j(1+\sqrt X)\right).
\]

Increase $B$ once to dominate all polynomial degrees, then $K$
to force $X\le1$. Now $D\le2$, which proves
\eqref{eq:normaluniformweights} with the stated constants.

The pairings in \eqref{eq:normerror} hence cost at most
$\exp(Cj\log(2j))\chi$ for $\|F\|_{\op}\le1$ and $j\ge1$.
Indeed the sum of all orders in a product is $2j$, and the
same multinomial calculation applies. For the gradient of $A_j$
use $K_{j,j+1}$. Iterating \eqref{eq:spectest} only multiplies
the test function by $z-iq$ at step $i$, a cost at most $i+2$
in $C^1$. The resulting sum of errors through order $j$ is bounded
by $\exp(Cj\log(2j))\chi\|f\|_{C^1}$. On the support of $\psi_m$
each factor of $P_{m-1}$ is at least $1/(4L)$, and the same bound
holds for $(m+1)q-z$. The cutoff derivatives cost $O(L)$.
Thus the reciprocal tests at $m\le\lceil L\rceil$ have $C^1$ norm
at most $\exp(CL\log(2L))$. The counting and rounding arguments
lose only polynomial factors. This proves the asserted growth for
Theorems~\ref{thm:codim} and \ref{thm:allgap}.

\subsection{The local comparison at growing orders}

In Section~\ref{sec:localnormal} normalize each splitting at order
$i$ by $N_i$. Thus $\widetilde Z_i=Z_i/N_i^2$ and
$\widetilde M_j=\max_{i\le j} b_i/N_i^2$ in the notation there.
We may enlarge $B,K$ further. By the same multinomial comparison
for each contraction in \eqref{eq:localE} and
\eqref{eq:localgrad},
\[
 \begin{aligned}
 |E_i|&\le \mathcal P(i)N_i\sqrt{\widetilde M_i},&
 |E_i H_i^\top|_*&\le\mathcal P(i)N_i^2\widetilde M_i,\\
 |\nabla A_i|+|\nabla\tr A_i|
    &\le C N_iN_{i+1}\sqrt{\widetilde M_{i+1}},&
 |H_{i+1}-\pi H_{i+1}|
    &\le\mathcal P(i)N_i\sqrt{\widetilde M_i}.
 \end{aligned}
\]
For the trace norm, a factor is bounded in operator norm by
$N_l\sqrt{\widetilde M_i}$ for a nonempty proper tangent
splitting at order $l\le i$, and otherwise in Hilbert--Schmidt
norm by $N_l$. Use this saving on one member of each of the
two disjoint pairs. Hence in \eqref{eq:opproduct} the error
after normalization is bounded by $\mathcal P(i)\widetilde M_i$.

In the comparison from $v$ to $w$ use
\[
 w=v+\frac{s-v}{j+1},\qquad D'=(s-v)^{-1},\qquad
 \phi(u)=\frac{w-u}{w-v}
\]
and the blocks $\phi\widetilde Z_j+D'\widetilde Z_{j-1}$.
The derivative sum for $\widetilde Z_{j-1}$ is
$K^2j^{2B}\widetilde Z_j$. Thus the coefficient of
$\widetilde Z_j$ in the lower bound for the evolution of each
block is at least $(2K^2j^{2B}-j-1)D'$, before the errors
$\mathcal P(j)(\phi\widetilde M_j+D'\widetilde M_{j-1})I$.
If $B_0$ is the largest block eigenvalue, transposition and
permutation as before give
$\phi\widetilde M_j\le2B_0+\mathcal P(j)\widetilde M_{j-1}$.
Choose $B,K$ so that the positive coefficient absorbs this
multiple of $B_0$ in the entropy comparison. After taking the
limit in $\tau$ we obtain, with a fixed polynomial $P$,
\[
 P_v\widetilde M_j(x)
 \le P(j)(s-v)^{-1}\sup_{v\le u\le w}P_u\widetilde M_{j-1}(x).
\]
Indeed the integrated error costs at most a fixed polynomial
times $(D')^2(w-v)$ and the terminal bound costs $D'$.
Here $P$ may depend on the fixed $B,K$. Since
$((s-v)/(s-w))^{j-1}\le e$, iterating this inequality and
restoring the factors $N_i^2$ costs at most
$\exp(Cj\log(2j))$ in \eqref{eq:localop}.

Finally, the sum of absolute scalar coefficients in the expansion
of $T_r$ into traces of words is at most $C^r r!$.
Indeed the power series majorant of
$\exp(\tr\log(I+X))$ with each nonconstant trace monomial
replaced by one and each scalar coefficient taken in absolute
value is coefficientwise bounded by
\[
 \exp\left(\sum_{l\ge1}\frac{(e^z-1)^l}{l}\right)
 =\frac1{2-e^z}.
\]
Use any fixed positive radius below $\log 2$. Each product
has total weight $r$, and the chain rule picks at most two
positions. The preceding bounds and $\prod_l (i_l!)\le r!$
for $\sum_l i_l\le r$ show that the constant in
\eqref{eq:detheat} is at most $\exp(Cr\log(2r))$.
For $a=\lfloor\alpha\rfloor$ the test $\psi$ there may be taken
proportional to $[v(1/2-v)]^{a+1}$ on $[0,1/2]$ and zero
outside. This $C^a$ test suffices for the integrations by parts.
Its normalizing constant is at most exponential in $a$, by
restriction to $[1/8,3/8]$, and all derivatives through order
$a$ cost at most $\exp(Ca\log(2a))$. Expanding the successive
scalar operators and dividing by the lower bound for the product
of the factors $1-iq$ costs at most a further
$\exp(Ca\log(2a))$. This gives the claimed growth in
Theorem~\ref{thm:localnormal}.

\subsection{The threshold for reduction of codimension}

In this subsection call a positive upper bound admissible if it
is at most $\exp(C L\log(2L))$ with an absolute $C$. A product
of a fixed number of admissible bounds stays in this class.
We use $\mathcal A_L$ for such bounds, with the constant allowed
to change at each occurrence.

In Section~\ref{sec:allreduction} we have $a\le L+1$ and
$|q-1/a|\le\mathcal A_L\mu$. Apply the preceding test function
calculation through $r=2a$, using exponent $2a+1$ in the test.
It gives an admissible constant for the error in each tested
coefficient. For $r>a$ the product vanishes at $q=1/a$ and its
first derivative has an admissible bound. Thus the tested
coefficient is at most $\mathcal A_L\mu$. The lower differential
bound $y_r'\ge-2y_r-\mathcal A_L\mu$ follows from
\eqref{eq:detheat}, since $rq\ge0$. Comparison with the initial
value now gives $T_r\le\mathcal A_L\mu$.
In particular $|y_a'|\le\mathcal A_L\mu$ by the bounds on $T_a$
and $T_{a+1}$. The product at $r=a$, $q=1/a$ is
$(a-1)!/a^{a-1}$. Consequently the constants in
\eqref{eq:detcoefflimit}, including $1/c_L$, are admissible
if $\mu$ is sufficiently small with admissible reciprocal threshold.

Set $\varepsilon=(2L)^{-D}$ for a large absolute $D$. The bounds
$|H_i|\le U_i$ give $\tr B_\varepsilon\le2$. Each set $I$ of
size $l$ and total weight $a$ contributes to
$e_l(B_\varepsilon)$ with multiplier
$\varepsilon^{a-l}\prod_{j\in I}d_j!\ge\varepsilon^a$.
The factors $a!$, $2^{l-1}$, $\varepsilon^{-a}$ and the number
of possible sizes all have admissible bounds. In the estimate
after adjoining one vector the additional multiplier is at most
$a!$. Thus the constants in \eqref{eq:Bsplit}, including the
reciprocal of the gap, are admissible.

One absorption requires a polynomial bound before $D$ is fixed.
Projecting the free normal index in the expansion of $E_i$ onto
the small spectral subspace, we obtain for $1\le i<a$
\[
 |P E_i|\le\mathcal P(i)\sum_{j=0}^i
                  \frac{N_i}{N_j}\sqrt{e_j}.
\]
Indeed the projected factor of order $j$ costs $\sqrt{e_j}$.
The two remaining factors of orders $b,c$ cost at most $N_bN_c$,
and the multinomial coefficient times $N_bN_c$ is at most
$N_i/N_j$. In a metric term one can take $j=i$ since
$k n=q\le1$ absorbs the cost of the two metric tensors.
Let $x_j=\varepsilon^{j/2}\sqrt{e_j}$ and
$z=\sqrt\varepsilon K(L+1)^B\le1/2$. Then
\[
 \sum_{i=1}^{a-1}\varepsilon^i
        |\langle P H_i,P E_i\rangle|
 \le \mathcal P(L)
        \sum_{i=1}^{a-1}x_i\sum_{j=0}^i z^{i-j}x_j
 \le \mathcal P_1(L)\varepsilon(e+F).
\]
The terms with $j\ge1$ cost at most
$2\sum_{i\ge1}x_i^2\le2\varepsilon F$ before the polynomial
factor. Those with $j=0$ cost at most $2z\sqrt{e\varepsilon F}$.
Here $\mathcal P_1$ depends only on the fixed $K,B$ and the
absolute polynomial above. Choose $D$ large enough that the
last bound is at most $(F+e/L)/16$.

All remaining errors in \eqref{eq:etail} have admissible constants.
Indeed in \eqref{eq:tailsym} the cross products cost at most
$\mathcal A_L\mu$ using the gap, $M_i\le\mathcal A_L\mu$,
and at most $a$ large directions. In the commutator estimate
there are $O(a)$ slots, and $e_i\le\varepsilon^{-i}e$ for $i<a$.
Thus the square root of the spectral derivative term is bounded by
\[
 (1+\mathcal A_L\mu)
 \left(\sqrt{(1/2+\mathcal A_L\mu)F}
             +\mathcal A_L\sqrt{\mu e}\right).
\]
Using $2xy\le x^2/8+8y^2$ and $q\ge1/L$, the same absorption
as before gives $\Delta e\ge F/2+e/L$ with
$\delta_L=\exp(-C L\log(2L))$ for a sufficiently large
absolute $C$. This completes the proof of
Theorem~\ref{thm:normalgrowth}.

\section{The upper bound at the second integer}\label{sec:upper-two}

We retain the hypotheses of Theorem~\ref{thm:reductiontwo} and
decrease its absolute constant if necessary. All derivatives below
use the metric $Sg$, and integrals use normalized volume. In the
totally geodesic sphere supplied by that theorem the normal bundle
has rank two. Its bundle of traceless symmetric endomorphisms also
has rank two. The second rank will be decisive.

\begin{theorem}\label{thm:upper-two}
Under these assumptions $S\le 2n$. Equality holds precisely for the
standard minimal products of three spheres, up to a covering and a
totally geodesic inclusion.

More precisely, let $\mu=\sup_M\|\Theta\|_{\op}$ tend to zero
along a sequence in this class, and put
\[
 v=\int|\nabla h|^2,\qquad W=G-\tfrac12 I,\qquad
 J=\sum_{\nu,\beta}|[h^\nu,h^\beta]|^2 .
\]
Along the members with $v>0$ one has
\begin{equation}\label{eq:upper-two-asym}
 \int|W|^2=o(v),\qquad
 \int J=(4/3+o(1))v,\qquad
 q-\tfrac12=(1/3+o(1))v .
\end{equation}
\end{theorem}

At first sight the trace identity
$|\nabla h|^2=|W|^2+1/2-q+J$ permits either sign for $q-1/2$.
We will show that the first term is negligible even in comparison
with the energy of an arbitrarily small nonzero derivative. The
argument uses a second moment estimate on the rank two bundle.

\subsection{Relative bounds and the first derivative}

Write $D=H_1$, $Q=H_2$, $f=|D|^2$ and use the tensor
$L_{abk}=\langle h^a,D^b_k\rangle$ of Section~\ref{sec:codimgap}.
Here $a,b$ range from one to two. We view
$C=[h^1,h^2]$ as a two-form with values in the orientation line of
the normal bundle. In particular $J=2|C|^2$ for the matrix norm
$|C|^2=\sum_{ij}C_{ij}^2$. The form norm squared is $|C|^2/2$.
This line bundle has flat metric connection. Codazzi, or the
normal Bianchi identity, gives $dC=0$, and the divergence formula
in Section~\ref{sec:codimgap} gives
$(d^*C)_k=L_{21k}-L_{12k}$. Hence
\begin{equation}\label{eq:upper-two-L}
 |L|^2=\tfrac14|\nabla W|^2+\tfrac12|d^*C|^2,\qquad
 |\nabla C|\le C_0\sqrt\mu\, |D| .
\end{equation}
The second bound follows by differentiating the commutator.
Here and below $C_0$ denotes an absolute constant which may change.

By Theorem~\ref{thm:reductiontwo},
$|q-1/2|=O(\mu)$, $|W|+|D|=O(\sqrt\mu)$ and $k\le\mu$.
The scaled Ricci tensor is $qI+O(\mu)$ in operator norm. The
curvature operator on two-forms has norm $O(\mu)$ by the Gauss
equation, since both shape operators have norm at most $\sqrt\mu$.
The integrated Weitzenb\"ock identity for the closed form $C$
therefore gives
\begin{equation}\label{eq:upper-two-C}
 \int |d^*C|^2
 =\tfrac12\int|\nabla C|^2+q\int|C|^2+O\left(\mu\int|C|^2\right).
\end{equation}
Indeed the curvature term acts by Ricci on each slot and by
minus twice the curvature operator on the form.
In particular $\int |C|^2=O(v)$ by \eqref{eq:upper-two-L}.

Use $A_1^\circ=A_1-\frac12 fI$. In normal rank two the Gram
equation simplifies to
\begin{equation}\label{eq:upper-two-W}
 \Delta W=-2(1-q)W+2A_1^\circ.
\end{equation}
In fact $W^2$ is scalar. The matrix $E_0h^\top$ is also scalar,
with both diagonal entries $-|C|^2$ and vanishing off-diagonal
entries by the commutator formula \eqref{eq:normsim}. Taking the
traceless part proves the equation. Testing against $W$ and using
$|\nabla W|\le 2|D|$ proves $\int|W|^2=O(v)$.
The identity for $f$ then gives $|q-1/2|=O(v)$.

If $v=0$, both $C$ and $W$ vanish, and $q=1/2$.
The normal bundle is flat by the Ricci equation. The classification
in \cite[Theorem A]{LX} gives the stated product, since the first
normal space has dimension two. Conversely these products have
parallel second fundamental form and $S=2n$. We assume $v>0$
in the remainder of the proof.

For every fixed $p\ge2$ we will use
\begin{equation}\label{eq:upper-two-mom}
 \|D\|_p+\|Q\|_p+\|W\|_p+\|C\|_p\le C_p\sqrt v .
\end{equation}
We give the details to keep these bounds uniform when $v$ tends
to zero very rapidly. The commutation formulas of
Section~\ref{sec:codim} give $|\Delta D|\le C_0|D|$ and
$|\Delta Q|\le C_0(|Q|+|D|^2)$, since the total orders are one
and two. Integration by parts gives $\int|Q|^2=O(v)$.
The commutator equation for $\Delta C$ in
Section~\ref{sec:codimgap} yields $|\Delta C|\le C_0(|C|+f)$,
using $|E_0|\le C_0\sqrt\mu\,|C|$. Thus
\[
 u=(|D|^2+|Q|^2+|W|^2+|C|^2+\epsilon^2)^{1/2}
 \quad\text{satisfies}\quad
 \Delta u\ge-C_0 u
\]
by Cauchy--Schwarz and \eqref{eq:upper-two-W}.

For completeness, take a fixed lower Ricci bound $\kappa>0$.
For positive smooth $w$ we have
\[
 \operatorname{Ent}(w):=\int w\log w-
       \left(\int w\right)\log\left(\int w\right)
 \le \frac{1}{2\kappa}\int w|\nabla\log w|^2 .
\]
Indeed along $w_s=P_sw$ the derivative of the entropy equals
$-I_s=-\int w_s|\nabla\log w_s|^2$. Differentiating and using
the scalar Bochner identity gives
\[
 I_s'=-2\int w_s\big(
 |\nabla^2\log w_s|^2+
 \operatorname{Ric}(\nabla\log w_s,\nabla\log w_s)\big)
 \le-2\kappa I_s .
\]
Integrate to infinity using compactness and connectedness.
Testing $\Delta u\ge-C_0u$ against $u^{p-1}$ now gives
\[
 \frac{d}{dp}\log\|u\|_p
 =\frac{\operatorname{Ent}(u^p)}{p^2\int u^p}
 \le \frac{C_0}{2\kappa(p-1)} .
\]
Integration from two and then $\epsilon\downarrow0$ prove
\eqref{eq:upper-two-mom}. In particular
$\|L\|_p+\|\nabla L\|_p=O_p(\sqrt v)$ by the product rule.

For a matrix of one-forms $Z$ define
\[
 (\mathcal B Z)^b_{ijk}=\sum_a
 \big(h^a_{ij}Z_{abk}+h^a_{ik}Z_{abj}+h^a_{jk}Z_{abi}\big).
\]
The calculation of \eqref{eq:codimD} before pairing with $D$
gives
\begin{equation}\label{eq:upper-two-D}
 \Delta D=(2qI-G)D-2\mathcal B L+O(\sqrt\mu\,|D|).
\end{equation}
Indeed $-(\nabla G)h$ and the divergence of normal curvature
together give $-2\sum_a h^a_{ij}L_{abk}$ in component $b$.
The two tangent curvature actions give the other two placements.
Each remaining path admits a contraction with one shape operator
on a single tangent slot, of norm at most $\sqrt\mu$, and the
metric terms cost $O(k|D|)$.

Contracting \eqref{eq:upper-two-D} with $h$ gives
\begin{equation}\label{eq:upper-two-Llap}
 \|\Delta L+\tfrac12L\|_p=o(\sqrt v).
\end{equation}
In detail, $(2qI-G)D$ contributes $\frac12 L+O(\sqrt\mu\,|D|)$.
The first placement in $-2\mathcal B L$ gives $-2GL$ and the
others cost $O(\mu |L|)$ by the operator norms. The product rule
adds terms bounded by $|\Delta h||D|+2|D||Q|$, with
$|\Delta h|=O(\sqrt\mu)$ by \eqref{eq:normsim}.
Use \eqref{eq:upper-two-mom} for the product.
Similarly
$\Delta(\mathcal B L)=\mathcal B(\Delta L)+o(\sqrt v)$ in
each fixed $L^p$, since the additional terms are bounded by
$C_0(|\Delta h||L|+|D||\nabla L|)$.
Consequently
\[
 (\Delta-\tfrac12)(D-2\mathcal B L)=o(\sqrt v)
 \quad\text{in }L^2 .
\]
Testing against $D-2\mathcal B L$ gives
$\|D-2\mathcal B L\|_2=o(\sqrt v)$. Interpolation with
\eqref{eq:upper-two-mom} gives the same estimate in $L^4$.
The three diagonal products in $|\mathcal B L|^2$ sum to
$\frac32|L|^2+O(\sqrt\mu\,|L|^2)$, and the cross products
cost $O(\mu |L|^2)$. We obtain
\begin{equation}\label{eq:upper-two-f}
 \|f-6|L|^2\|_2=o(v).
\end{equation}

\subsection{The second derivative of the contraction}

We next prove
\begin{equation}\label{eq:upper-two-L2}
 \|\nabla^2 L\|_2=o(\sqrt v).
\end{equation}
This requires some care. A curvature acting on a tangent slot
can trace two indices against a shape operator of Hilbert--Schmidt
norm close to $1/\sqrt2$.

Commuting the Laplacian once gives
\[
 \|\nabla^2 L\|_2^2=\|\Delta L\|_2^2
       -\int\langle\nabla L,[\Delta,\nabla]L\rangle .
\]
The Ricci term is $q\|\nabla L\|_2^2+O(\mu v)$ in the integral.
The two normal curvature actions cost $O(\sqrt\mu\,v)$ since
$|C|\le C_0\sqrt\mu$. Their divergences are bounded by $C_0|L|$
by the formula for $d^*C$. The divergence of tangent curvature
is bounded by $C_0|\nabla\Theta|\le C_0\sqrt\mu\,|D|$ by contracted
Bianchi. The resulting integrals with $L$ and $\nabla L$ are
$o(v)$ by \eqref{eq:upper-two-mom}.

For the remaining tangent slot in \eqref{eq:comm-general} write
$B_{ij}=\nabla_j L_{abi}$ at fixed $a,b$ in a parallel frame
at the point. The term $2R_{l i j r}B_{lr}$ consists of
$2k(B^\top-(\tr B)I)$ and
\[
 2\sum_c\big(h^c B^\top h^c-\langle h^c,B\rangle h^c\big).
\]
The terms containing $B^\top$ cost $O(\mu v)$ after pairing.
The divergence of $L$ is $A_1$ plus the contraction of $h$
with $\Delta h$. Its $L^2$ norm is $O(\sqrt v)$ by
\eqref{eq:normsim}, $|q-1/2|=O(v)$ and \eqref{eq:upper-two-mom}.
Thus the metric trace term also costs $O(\mu v)$.

Put $Z_{cab}=\sum_{ij}h^c_{ij}\nabla_j L_{abi}$.
The preceding identity first gives
$\|\nabla^2L\|_2=O(\sqrt v)$ since $|Z|\le|\nabla L|$.
Differentiation then gives
$\|\nabla Z\|_2=O(\sqrt v)$ using \eqref{eq:upper-two-mom}.
By Codazzi and minimality,
$Z_{cab}=\sum_{ij}\nabla_j(h^c_{ij}L_{abi})$.
The tensor inside the divergence has norm at most
$\sqrt\mu\,|L|$ by the definition of $\Theta$. Hence integration
by parts gives $\|Z\|_2^2=O(\sqrt\mu\,v)$.
This controls the outstanding trace term and yields
\[
 \|\nabla^2 L\|_2^2
 =\|\Delta L\|_2^2-q\|\nabla L\|_2^2+o(v)=o(v)
\]
by \eqref{eq:upper-two-Llap} and integration by parts.

\subsection{A rank two estimate with scalar tests}\label{sec:rank-two-test}

The following observation will be used at two different scales.
Let $\mathcal V$ denote the metric bundle of traceless symmetric
endomorphisms of the rank two normal bundle. We may equivalently
represent a section by a complex number $a+ib$ in a local oriented
normal frame, corresponding to the matrix
$\frac1{\sqrt2}\left(\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right)$.
In this description the normal connection acts with weight two.
A subscript $0$ on a scalar denotes subtraction of its normalized
integral.

\begin{lemma}\label{lem:weak-two}
Consider the sequence of Theorem~\ref{thm:upper-two} with
$\mu\to0$. Suppose that smooth sections $X$ of $\mathcal V$ satisfy
\[
 \|X\|_2=O(1),\qquad \|(\Delta+1)X\|_2=o(1).
\]
Suppose also that
\begin{equation}\label{eq:weak-two-test}
 \sup_{\|\phi\|_\infty+\|\nabla\phi\|_\infty+\|\Delta\phi\|_\infty\le1}
 \left|\int\phi\,(\Delta+1)(|X|^2)_0\right|=o(1)
\end{equation}
over smooth real scalar tests. Then
$\|X\|_2+\|\nabla X\|_2=o(1)$. The same conclusion holds for
any real rank two metric bundle whose curvature $\Omega$ and
its divergence satisfy
\[
 \|\Omega\|_\infty+\|\operatorname{div}\Omega\|_\infty=O(\sqrt\mu),\qquad
 \|\nabla\Omega\|_\infty+
 \|\nabla\operatorname{div}\Omega\|_\infty=O(1).
\]
\end{lemma}

\begin{proof}
We first obtain uniform moments by a fixed heat evolution.
The connection Laplacian is nonpositive. For a section $F$ of
$\mathcal V$ we have
\begin{equation}\label{eq:weak-two-comm}
 \begin{aligned}
 |[\Delta,\nabla]F-q\nabla F|
   &\le C_0\sqrt\mu\,(|F|+|\nabla F|),\\
 |[\Delta,\nabla^2]F|
   &\le C_0(|F|+|\nabla F|+|\nabla^2F|).
 \end{aligned}
\end{equation}
For the first line, the Ricci term acts by $qI+O(\mu)$, and
the bundle curvature and its divergence are bounded by
$C_0(|C|+|L|)=O(\sqrt\mu)$.
For the second line use $[\Delta,\nabla]$ on $\nabla F$
and differentiate the formula on $F$. The tangent curvature has
bounded Hilbert--Schmidt norm and its divergence is bounded by
contracted Bianchi. The derivatives of Ricci, of the bundle
curvature and of its divergence are bounded by the formulas for
$\Theta,C,L$ and \eqref{eq:normaluniform}. In particular all
constants are independent of dimension.
Integration by parts in the first line gives
\[
 \|\nabla^2 F\|_2^2
 \le \|\Delta F\|_2^2+C_0(\|F\|_2^2+\|\nabla F\|_2^2).
\]
Thus $\|X\|_2+\|\nabla X\|_2+\|\nabla^2X\|_2=O(1)$.

Let $F_s=\exp(s(\Delta+1))X$ for $s\ge0$ on the bundle and
$w_s=(\epsilon^2+\sum_{j=0}^2|\nabla^j F_s|^2)^{1/2}$.
By \eqref{eq:weak-two-comm} and Cauchy--Schwarz,
$(\partial_s-\Delta)w_s\le C_0 w_s$.
Hence $w_s\le e^{C_0s}P_s w_0$ by scalar comparison.
The entropy inequality used in \eqref{eq:upper-two-mom}
gives $\|P_s w_0\|_{1+\exp(2\kappa s)}\le\|w_0\|_2$.
Indeed, writing $w=P_s w_0$ and $p=1+\exp(2\kappa s)$, the
derivative of $\log\|w\|_p$ is
\[
 \frac{p'\operatorname{Ent}(w^p)}{p^2\int w^p}
 -(p-1)\frac{\int w^{p-2}|\nabla w|^2}{\int w^p}\le0 .
\]
Fix $s$ with $1+\exp(2\kappa s)\ge8$ and let $\epsilon\downarrow0$.
Put $H=F_s$, $P=\nabla H$ and $B=\nabla P$. Then
\begin{equation}\label{eq:weak-two-smooth}
 \|H\|_8+\|P\|_8+\|B\|_8=O(1),\qquad
 \|(\Delta+1)H\|_2+\|\nabla(\Delta+1)H\|_2=o(1).
\end{equation}
The last assertion follows by applying the spectral theorem
to $(\Delta+1)X$, since $(1+\sqrt\lambda)e^{s(1-\lambda)}$
is bounded for $\lambda\ge0$. We also have
$\|H-X\|_2+\|\Delta(H-X)\|_2=o(1)$, since
$(1+\lambda)|e^{s(1-\lambda)}-1|\le C_s|1-\lambda|$.
It follows that $\|\nabla(H-X)\|_2=o(1)$ and, by the product rule,
\[
 \|(\Delta+1)((|H|^2)_0-(|X|^2)_0)\|_1=o(1).
\]
Thus $H$ satisfies the same scalar test condition.

By \eqref{eq:weak-two-comm},
$\Delta P=-P/2+o(1)$ in $L^2$. We claim that
$\|\nabla B\|_2=o(1)$. Indeed, apply the commutation calculation
for \eqref{eq:upper-two-L2} to the bundle-valued one-form $P$.
For clarity, $\operatorname{div}P=\Delta H$ has bounded $L^2$
norm. The curvature trace
$Z_c=\sum_{ij}h^c_{ij}\nabla_j P_i$ is bounded in $L^2$.
Hence the first integration by parts gives
$\|\nabla B\|_2=O(1)$, using the bounded curvature actions and
their divergences. Now $\|\nabla Z\|_2=O(1)$, whereas
$Z_c=\sum_{ij}\nabla_j(h^c_{ij}P_i)$ and the tensor inside the
divergence is $O(\sqrt\mu)$ in $L^2$. Thus $\|Z\|_2=o(1)$.
As in \eqref{eq:upper-two-L2} we conclude
\[
 \|\nabla B\|_2^2
 =\|\Delta P\|_2^2-q\|\nabla P\|_2^2+o(1)=o(1).
\]

With $\mathcal V$ indexing rows, put
\[
 V=HH^\top,\qquad U=PP^\top,\qquad K=BB^\top,\qquad Z=\tr V .
\]
These endomorphisms are bounded in $L^4$. By the product rule,
with $\mathcal D=\Delta/2$,
\begin{equation}\label{eq:upper-two-pair}
 \mathcal D V=-V+U+o(1),\qquad
 \mathcal D U=-U/2+K+o(1)
 \quad\text{in }L^{8/5}.
\end{equation}
Thus $R=2(\tr U)_0-Z_0$ differs from $(\Delta+1)Z_0$ by
$o(1)$ in $L^{8/5}$. We have
$\|R\|_4+\|\nabla R\|_4=O(1)$ and $R$ tends to zero against the
tests of \eqref{eq:weak-two-test}.

To deduce $\|R\|_2=o(1)$, truncate $R$ at heights $\pm N$,
obtaining $R_N$, and for $a>0$ put
$\phi=a^{-1}\int_a^{2a}P_tR_N\,dt$. This test satisfies
\[
 \|\phi\|_\infty\le N,\qquad
 \|\nabla\phi\|_\infty\le N/\sqrt{2a},\qquad
 \|\Delta\phi\|_\infty\le2N/a .
\]
For the gradient use
$2t|\nabla P_t F|^2\le P_t(F^2)-(P_tF)^2$,
obtained by differentiating $P_r((P_{t-r}F)^2)$ and using
the Bochner inequality for nonnegative Ricci curvature.
For the Laplacian use the difference of the endpoint values.
Moreover
\[
 \|\phi-R\|_2\le \|R-R_N\|_2+
              \sqrt{2a}\|\nabla R_N\|_2
 \le C_0(N^{-1}+\sqrt a)
\]
by the scalar spectral theorem. Test first at fixed $N,a$,
and then send $N$ to infinity and $a$ to zero. This proves
the claim. Consequently $(\Delta+1)Z_0=o(1)$ in $L^{8/5}$ and
\begin{equation}\label{eq:upper-two-var}
 \int H^\top U H
 =\tfrac14\int|\nabla Z|^2
 =\tfrac14\int Z_0^2+o(1)
 =\int(\tr U)_0^2+o(1).
\end{equation}

On the other hand $\|\nabla K\|_{4/3}=o(1)$ by
$\|\nabla B\|_2=o(1)$, while $\nabla U,\nabla V$ are
bounded in $L^4$. Testing both equations of
\eqref{eq:upper-two-pair} against $K$ gives
\[
 \int\langle V,K\rangle
 =\int\langle U,K\rangle+o(1)=2\int|K|^2+o(1).
\]
Pair the first equation with $U$ and the second with $V$.
The left sides have equal integrals. It follows that
\[
 \begin{aligned}
 \int H^\top U H
 &=2\int|U|^2-4\int|K|^2+o(1)\\
 &=2\int|U-2K|^2+4\int|K|^2+o(1).
 \end{aligned}
\]
The uniform scalar Poincar\'e inequality applied to $|B|$,
followed by interpolation with the $L^8$ bound, gives
$(\tr K)_0=o(1)$ in $L^2$. Hence the right side of
\eqref{eq:upper-two-var} is at most
\[
 \int\big(\tr(U-2K)\big)^2+o(1)
 \le 2\int|U-2K|^2+o(1).
\]
The last coefficient is precisely the rank of $\mathcal V$.
Comparison forces $\int |K|^2=o(1)$. Integrating the traces in
\eqref{eq:upper-two-pair} gives
$\int|H|^2=\int|P|^2+o(1)=2\int\tr K+o(1)=o(1)$.
The approximation of $X$ by $H$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper-two}]
Set $X=W/\sqrt v$ and $Y=L/\sqrt v$. By
\eqref{eq:upper-two-W} and \eqref{eq:upper-two-mom},
$\|X\|_2=O(1)$ and $\|(\Delta+1)X\|_2=o(1)$.
The tensors $C/\sqrt v$ and $\nabla Y$ are bounded in $L^8$
and their gradients tend to zero in $L^2$ by
\eqref{eq:upper-two-L} and \eqref{eq:upper-two-L2}.
As above, their squared norms differ from their means by $o(1)$
in $L^2$. The identity for $f$ and \eqref{eq:upper-two-f}
therefore give
\[
 (|X|^2)_0=6(|Y|^2)_0+o(1),\qquad
 (\Delta+1)(|Y|^2)_0=o(1)
 \quad\text{in }L^2 .
\]
For the second assertion use \eqref{eq:upper-two-Llap} and
the product rule. Testing the first relation against
$(\Delta+1)\phi$ now proves \eqref{eq:weak-two-test}.
Lemma~\ref{lem:weak-two} gives
$\int|W|^2+\int|\nabla W|^2=o(v)$.
Equations \eqref{eq:upper-two-f}, \eqref{eq:upper-two-L}
and \eqref{eq:upper-two-C} give
\[
 v=6\int|L|^2+o(v)
   =3\int|d^*C|^2+o(v)
   =\tfrac34\int J+o(v).
\]
Integrating $f=|W|^2+1/2-q+J$ gives
\eqref{eq:upper-two-asym}. Thus for sufficiently small $\mu$
every member with $v>0$ has $q>1/2$. The case $v=0$ was
settled above.
\end{proof}

\section{Rigidity at the second integer}\label{sec:normalsharp}

In codimension two the commutator of the two shapes is a curvature
form. Its divergence determines the part of $\nabla h$ present on
the two-frame examples of Section~\ref{sec:codimsharp}. Subtracting
this part will allow us to keep the additive constant in $2n-2$.
We keep the scaled metric and use normalized volume throughout. We introduce new notation, in particular for $v$ and $W$, which were used for different quantities in Section~\ref{sec:upper-two}.

\begin{proposition}\label{prop:normalsharp}
Under the assumptions of Theorem~\ref{thm:reductiontwo}, suppose
that $\mu=\sup_M\|\Theta\|_{\op}\to0$ along a sequence with
$\int|\nabla h|^2>0$ on each member.
Then eventually $S=2n-2$. More precisely, write $k=1/S$,
$A=h^1$, $B=h^2$ and $H=A+iB$ in an oriented orthonormal normal
frame. Put $C=[A,B]$ and $U_j=\sum_i\nabla_i C_{ij}$. Eventually,
at every point,
\begin{equation}\label{eq:normalmodel}
\begin{gathered}
 G=I/2,\qquad |U|^2=k,\qquad 2\nabla_i U_j=-C_{ij},\qquad HU=0,\\
 A^2=B^2=kI-UU^\top,\qquad AB+BA=0,\\
 \nabla_l H_{ij}
 =i\big(H_{ij}U_l+H_{il}U_j+H_{jl}U_i\big).
\end{gathered}
\end{equation}
\end{proposition}

We prove the proposition in several steps. We may pass to a connected
orientation cover of the normal bundle. All formulas are invariant
under a change of oriented normal frame, with $H$ and its powers
regarded as sections of the corresponding complex line bundles.
The normal contribution to $[\nabla_i,\nabla_j]H$ is $-iC_{ij}H$.
Matrix products and transposes are complex bilinear, and norms use
the Hermitian inner product. In particular $|C|^2=\sum_{ij}C_{ij}^2$
counts each unordered pair twice. The notation $o(1)$ refers to the
sequence in the proposition.

\subsection{The normal curvature and the first derivative}

Write
\[
 E=\Theta=A^2+B^2,\quad P=H^2,\quad z=\tr P,\quad
 e=|G-I/2|^2=|z|^2/2,\quad \tau=q-1/2.
\]
Set $D=\nabla H$, $f=|D|^2$, $c=|C|^2$ and $u=|U|^2$.
The complex form of \eqref{eq:normsim} and its scalar contraction
are
\begin{equation}\label{eq:shtwo}
 \Delta H=\tau H-\tfrac12 z\overline H+i[C,H],\qquad
 f+\tau=e+2c.
\end{equation}
Expanding the traces gives $c=|E|^2-|P|^2\le\mu$. In particular
$f=o(1)$ uniformly, and $1/n\le\mu$. Codazzi gives
\[
 U_l=\tr(A\nabla_l B)-\tr(B\nabla_l A),\qquad u\le f.
\]
Introduce the symmetric tensors
\[
 K_{ijl}=H_{ij}U_l+H_{il}U_j+H_{jl}U_i,\qquad
 R=D-iK,\qquad v=|HU|^2=E(U,U).
\]
By full symmetry, $\operatorname{Re}\langle D,iK\rangle=3u$.
Since $|K|^2=3u+6v$, we have
\begin{equation}\label{eq:shf}
 f=3u-6v+|R|^2,\qquad |R|^2\le f
\end{equation}
for small $\mu$. We use two further tensors
\[
 Z=E+2UU^\top-2kI,\qquad T=2\nabla U+C.
\]
Substituting $|Z|^2$ into $c=|E|^2-|P|^2$ and using $nk=q$
gives the pointwise identity
\begin{equation}\label{eq:shc}
 c=2k-4k(\tau-k)-4v-4(u-k)^2+|Z|^2-|P|^2 .
\end{equation}

Let $W=dU+C$, where $(dU)_{ij}=\nabla_iU_j-\nabla_jU_i$.
We claim the exact integral relation
\begin{equation}\label{eq:shboch}
 \int |T|^2
 =\int\big[(2-4(\tau-k))u-c+4v+2|W|^2\big].
\end{equation}
Indeed $U$ is co-closed since it is the divergence of a two-form.
Integration by parts gives $\int\langle\nabla U,C\rangle=-\int u$
and hence $\int |dU|^2=\int(4u-c+|W|^2)$.
Commuting derivatives in the cross term of $|dU|^2$ gives
\[
 \int |dU|^2=2\int\big(|\nabla U|^2+(q-k)u-v\big)
\]
by the Ricci formula. Expanding $|T|^2$ proves \eqref{eq:shboch}.

We will need an estimate of $W$ that vanishes on the model.
Differentiating the formula for $U$ yields
\begin{equation}\label{eq:shdU}
\begin{aligned}
 W&=4(kC+ACA+BCB)+2\omega,\\
 \omega_{ij}&=\tr\big((\nabla_i A)(\nabla_j B)
                         -(\nabla_j A)(\nabla_i B)\big).
\end{aligned}
\end{equation}
To check signs, put $J_{ij}=e_i e_j^\top-e_j e_i^\top$ for an
orthonormal tangent basis. The tangent curvature action on each
shape is the commutator with $kJ_{ij}+A J_{ij}A+B J_{ij}B$.
Pairing its action on $B$ with $A$ and subtracting the reverse
pairing gives twice the inner product of this matrix with $C$.
The normal action contributes $-C_{ij}(|A|^2+|B|^2)=-C_{ij}$.

Replacing $D$ by $iK$ in $\omega$ costs $O(\sqrt f\,|R|)$.
The new expression is $2uC$ up to
$O(\sqrt{\mu u}\sqrt v+v)$. In fact the terms pairing
$-(Be_i)U^\top-U(Be_i)^\top$ with
$(Ae_j)U^\top+U(Ae_j)^\top$ give $-2u(BA)_{ij}$
and a product of entries of $AU,BU$ before antisymmetrizing.
The remaining mixed terms contain $U_i(ABU)_j$ or
$U_j(BAU)_i$ and their transposes.
With $\{X,Y\}=XY+YX$ one has
\[
 \{A,C\}=[A^2-B^2,B],\qquad
 \{B,C\}=-[A,A^2-B^2].
\]
Thus $ACA+BCB=-EC+O(\mu|P|)$. Since $|CU|\le 2\sqrt{\mu v}$,
substitution of $E=2kI-2UU^\top+Z$ gives
\begin{equation}\label{eq:shW}
 |W|\le C_0\left[
 \sqrt\mu\big(|u-k|+|Z|\big)+\mu |P|
    +\sqrt f\,|R|+\sqrt{\mu u}\sqrt v+v\right]
\end{equation}
for an absolute $C_0$.

\subsection{Estimates relative to the deviation from equality}

In the proof of this proposition $\delta$ denotes an error, distinct from the threshold in Theorem~\ref{thm:stiefel}. Define
\[
 \delta^2=\int\big(|Z|^2+|P|^2+|R|^2+e+v+|T|^2+(u-k)^2\big),
 \qquad \eta^2=\int c .
\]
In particular $\int|W|^2=o(\delta^2)$ by \eqref{eq:shW}.
We first show
\begin{equation}\label{eq:shP}
 \int(|\nabla P|^2+v)=o(\delta^2),\qquad
 \int e\le\tfrac23\int |R|^2+o(\delta^2).
\end{equation}
For the first assertion the product rule gives
\[
 \Delta P=2\tau P-zE+i[C,P]+2\sum_l D_l^2.
\]
Direct multiplication, with $K_l=(K_{ijl})_{ij}$, gives
\[
 \sum_l K_l^2=2uP+2(PUU^\top+UU^\top P)
           +2(HU)(HU)^\top+zUU^\top.
\]
Replacing $\sum_l D_l^2$ by $-\sum_l K_l^2$ costs
$O(\sqrt f\,|R|)$, also after taking the trace by
Cauchy--Schwarz on the factors. Since $|E|\le\sqrt\mu$,
$\|C\|_{\op}\le 2\mu$ and $\sup(f+v)=o(1)$, we get
$\|\Delta P\|_{L^2}=o(\delta)$. Integration by parts bounds
$\int|\nabla P|^2$ by $o(\delta^2)$.

In the formula for $\nabla_l P$, substitution of $D=iK+R$ gives
\[
 \nabla_l P=i\big((He_l)(HU)^\top+(HU)(He_l)^\top\big)
                +\mathcal R_l,\qquad
 |\mathcal R|\le C_0\big(\sqrt u\,|P|+\sqrt\mu\,|R|\big).
\]
Here the omitted terms from $K$ are
$i(2U_lP+(Pe_l)U^\top+U(Pe_l)^\top)$.
The leading tensor has squared norm at least $2v$ after summing
over $l$, since $|H|=1$. This proves the estimate for $v$.

Tracing $\Delta P$ gives
\[
 \Delta z=(2\tau-1)z+2\sum_l\tr D_l^2,\qquad
 \left|\sum_l\tr D_l^2\right|
 \le C_0\big(u|z|+u|P|+\sqrt f\,|R|\big),
\]
using $\sum_l\tr K_l^2=3uz+6U^\top P U$.
Consequently $\int|z|^2=\int|\nabla z|^2+o(\delta^2)$.
On the other hand
\[
 \nabla_l z=2i(zU_l+2(PU)_l)+2\tr(HR_l).
\]
Full symmetry of $R$ gives
$\sum_l|\tr(HR_l)|^2\le(1/3+O(\mu))|R|^2$.
Indeed test against a unit complex vector and symmetrize the
product of the vector and $\overline H$. In the squared norm
of that average of three tensors the diagonal terms give $1/3$,
and each cross term costs at most $\|H\|_{\op}^2\le 2\mu$.
The other terms in $\nabla z$ have $L^2$ norm $o(\delta)$.
As $e=|z|^2/2$, this proves \eqref{eq:shP}.

Combining \eqref{eq:shtwo}, \eqref{eq:shf} and \eqref{eq:shboch},
then substituting \eqref{eq:shc}, yields the exact identity
\begin{align}
 &(1+2k+6\textstyle\int u)(\tau-k)
   +\int\left(\tfrac12|P|^2+|R|^2
                +\tfrac32|T|^2+2(u-k)^2\right)\notag\\
 &\hspace{30mm}=\int\left(\tfrac12|Z|^2+e+10v+3|W|^2\right).
 \label{eq:shbalance}
\end{align}
Consequently
\begin{equation}\label{eq:shZlarge}
 |\tau-k|\le C_0\delta^2.
\end{equation}

\subsection{Two scales of almost parallel tensors}

We need the estimates on a second scale, since the commutator
itself may be small compared with the error. By
\eqref{eq:upper-two-asym}, $\eta>0$ eventually and
\begin{equation}\label{eq:sheta}
 \int f=(3/2+o(1))\eta^2,\quad \tau=(1/2+o(1))\eta^2,\quad
 \int e=o(\eta^2),\quad \int|T|^2=O(\eta^2).
\end{equation}
The last estimate follows from \eqref{eq:shboch} and the direct
bound $|W|\le C_0((k+\mu)|C|+f)$ in \eqref{eq:shdU}.
In particular $\delta,\eta\to0$.

Suppose, along a subsequence, that $\delta>0$. Put
$s=\min(\delta,\eta)$ and $b=\delta+\eta$. We claim
\begin{equation}\label{eq:shsmall}
 \int\left(|\nabla P|^2+|\nabla Z|^2+v\right)=o(s^2),
 \qquad \int|\nabla C|^2=o(\eta^2).
\end{equation}
The gradients of $P,E,C$ are bounded by $C_0\sqrt{\mu f}$
and $v\le\mu f$. For $Z$, differentiating $E$ with $D=iK+R$
gives
\[
 \nabla_l Z_{ij}=T_{lj}U_i+T_{li}U_j+\mathcal S_{ijl},
 \qquad |\mathcal S|\le C_0(\sqrt v+\sqrt\mu\,|R|).
\]
Indeed the terms containing $U_l$ cancel and the two terms
with $U_i,U_j$ in $\nabla_l E_{ij}$ are $C_{lj}U_i+C_{li}U_j$.
All other terms from $K$ contain $AU$ or $BU$.
Together with \eqref{eq:shP} and \eqref{eq:sheta} this gives
\eqref{eq:shsmall}.

For either $Y=P$ or $Y=Z$, let $Y_0$ be its pointwise component
orthogonal to the complex span of $I,A,B$. We claim
\begin{equation}\label{eq:shproject}
 \|Z_0\|_{L^2}=o(s),\qquad
 \int|P_0|^2\le\int e+o(s^2),\qquad
 \|\tr Y/\sqrt n\|_{L^2}=o(s).
\end{equation}
To see the first estimate, the derivative of the projection
has norm $O(\sqrt f)$, by differentiating the formula using
$G^{-1}$, which is uniformly bounded. Therefore
$\int|\nabla Y_0|^2=o(s^2)$, since
$\int f|Y|^2\le\min\{\sup f\int|Y|^2,\sup |Y|^2\int f\}$.
For a symmetric tensor $V=Y_0$ the integrated commutation identity
is
\[
\begin{aligned}
 \int\sum_{i,j,l}\operatorname{Re}
       \langle\nabla_j V_{il},\nabla_i V_{jl}\rangle
 &=\int|\operatorname{div} V|^2\\
 &\quad-\int\sum_{i,j,l}\operatorname{Re}
       \langle V_{il},[\nabla_j,\nabla_i]V_{jl}\rangle .
\end{aligned}
\]
The last integrand, summed over the indices, is
$(q+O(\mu))|V|^2$. Indeed the two tangent slots give
$qV-EV+\sum_{\nu=1}^2h^\nu V h^\nu$ after dropping the terms
with $\tr V$ or $\tr(h^\nu V)$. The line bundle of $P$ contributes
a contraction with $-2iC_{ji}$, bounded using $\|C\|_{\op}\le2\mu$.
Consequently
\[
 (q-O(\mu))\int|V|^2\le\int|\operatorname{div}V|^2+
                                      \int|\nabla V|^2 .
\]
The divergence of the projection onto $A,B$ is $o(s)$ in $L^2$.
Indeed the derivatives of its two coefficients have this bound
by the same projection formula and Codazzi gives zero divergence
on the shapes. Removing the scalar projection subtracts
$\nabla(\tr Y)/n$ from the divergence. By Codazzi and minimality,
\[
 \operatorname{div} P=\nabla z/2,\qquad
 \operatorname{div} E=0,\qquad
 \operatorname{div} Z=2\nabla_U U.
\]
The last expression is $o(s)$ in $L^2$ by $2\nabla U=T-C$,
$|CU|\le 2\sqrt{\mu v}$ and the two bounds on $\int|T|^2$.
Likewise $\nabla u=(T-C)U$ has this bound.
The equation for $z$ and $\|\sum_l\tr D_l^2\|_{L^2}
\le\|f\|_{L^2}=o(\eta)$ give
$\int|\nabla z|^2=2\int e+o(s^2)$, using the earlier
$o(\delta^2)$ estimate as well. Thus
$\int|\operatorname{div} P_0|^2=\tfrac12\int e+o(s^2)$.
For the scalar projections, $\tr P=z$ is $O(s)$ in $L^2$.
Also $\tr Z=2(u-\tau)$ is $O(\delta)$ in $L^2$ by
\eqref{eq:shZlarge} and $o(\eta)$ by $u\le f$ and
\eqref{eq:sheta}. This proves \eqref{eq:shproject}.

\subsection{Products of the two shape operators}

We claim
\begin{equation}\label{eq:shprojectfinal}
 \int\big(|Z|^2+|P-P_0|^2\big)=o(\delta^2).
\end{equation}
Otherwise pass to a subsequence on which the integral is at least
a fixed positive multiple of $\delta^2$. Take a further subsequence
on which either $\delta=o(\eta)$ or $\delta/\eta$ stays bounded
below. We may choose one point on each immersion with
\begin{equation}\label{eq:shchoose}
\begin{gathered}
 |C|=(1+o(1))\eta,\quad |Z|+|P-P_0|\ge c_1\delta,\quad
 |P|+|Z|=O(\delta),\\
 |U|=O(\eta),\quad |HU|=o(s),\quad |G-I/2|=O(s),\\
 |Z_0|+\frac{|\tr P|+|\tr Z|}{\sqrt n}=o(s),\qquad |P_0|=o(\eta).
\end{gathered}
\end{equation}
Indeed $\operatorname{Ric}\ge g/3$ eventually, so the scalar
Poincar\'e constant is uniformly bounded by the integrated Bochner
formula. By \eqref{eq:shsmall} and the gradient estimate for $P_0$
in the proof of \eqref{eq:shproject}, the variances of
$|C|$ and $|Z|+|P-P_0|$ are $o(\eta^2)$ and $o(\delta^2)$.
Thus the first two conditions hold on sets of measure tending to
one. For the remaining conditions apply Chebyshev's inequality to
\eqref{eq:shsmall}, \eqref{eq:shproject} and \eqref{eq:sheta},
using also $\int e=O(s^2)$ and $\int e=o(\eta^2)$.

Put $F=\operatorname{Re}P_0$ and $J=\operatorname{Im}P_0$ at
this point. Writing $P=A^2-B^2+i\{A,B\}$, we have
\begin{equation}\label{eq:shjordan}
\begin{aligned}
 A^2&=kI-UU^\top+xA+yB+F/2+o(s),\\
 B^2&=kI-UU^\top+wA+z_0B-F/2+o(s),\\
 \{A,B\}&=2yA+2wB+J+o(s),
\end{aligned}
\end{equation}
where all errors are in Hilbert--Schmidt norm and the four real
coefficients are $O(\delta)$. The first two identities follow by
projecting $Z$ and $\operatorname{Re}P$ as above. The coefficients
in the last identity follow from
$\tr(A\{A,B\})=2\tr(A^2B)$ and its counterpart for $B$.
Here $|G-I/2|=O(s)$ and $|U^\top B U|+|U^\top A U|=o(s)$.

To use these identities we need operator bounds on scale $b$.
We have no such hypothesis on the largest principal curvatures.
Let $Q$ be the spectral projection of $E$ above $K_0 b^2$, for a
sufficiently large absolute $K_0$, and put $\Pi=I-Q$.
Then
\begin{equation}\label{eq:shhigh}
 |QE|=o(s),\qquad \tr(QE)=o(s^2/b^2).
\end{equation}
Indeed for a unit eigenvector of eigenvalue $a>K_0 b^2$ the sum
of the first two equations in \eqref{eq:shjordan} has diagonal
entry at most $2k+O(\delta)\sqrt a$ before including the errors,
since $-2UU^\top$ is nonpositive. As $k=O(b^2)$ by \eqref{eq:shZlarge} and \eqref{eq:sheta}, the error
must have diagonal entry at least $a/2$. Sum its square in an
orthonormal eigenbasis to prove \eqref{eq:shhigh}.

For $X,Y\in\{A,B\}$, positivity and $X^2,Y^2\le E$ give
\[
\begin{aligned}
 |QXY|^2
 &\le\tr(XQXE)\le K_0 b^2\tr(QE)+|QE|^2=o(s^2),\\
 |XQY|^2
 &=\tr((QX^2Q)(QY^2Q))\le |QE|^2=o(s^2).
\end{aligned}
\]
In the first line use $XQX\le E$ against the high part $QE$.
The transposed bound applies to $XYQ$. Thus compression of the
two matrices to $\Pi$ changes every quadratic product by $o(s)$
when the compressed product is extended by zero. Write
$A',B'$ for the compressions, $C'=[A',B']$ and $U'=\Pi U$.
The three equations \eqref{eq:shjordan} hold on this subspace with
primes and the same coefficients. Moreover
\[
 \|A'\|_{\op}+\|B'\|_{\op}=O(b),\qquad
 |C'|=(1+o(1))\eta,\qquad |A'U'|+|B'U'|=o(s).
\]
For the last bound use $|XQ|\le\sqrt{\tr(QE)}=o(s/b)$
and $|U|=O(\eta)$.

We record the error estimate
\begin{equation}\label{eq:shpair}
 |\langle [X',C'],Y'\rangle|=o(\delta\eta^2)
 \qquad (X=A,B,\quad Y=F,J)
\end{equation}
where $Y'$ is the compression of $Y$. If $\delta/\eta$ stays
bounded below, then $|Y|=o(\eta)$ suffices since
$|[X',C']|=O(b\eta)$. If $\delta=o(\eta)$, use
\[
 [A',C']=2\{(A')^2,B'\}-\{A',\{A',B'\}\}
         =4kB'+o(\eta^2).
\]
Indeed $|(A')^2-kI|=O(\delta+\eta^2)$ and
$|\{A',B'\}|=O(\delta)$ in \eqref{eq:shjordan}.
The analogous identity holds with $A'$ and $B'$ interchanged
and opposite sign. Now $|Y|=O(\delta)$ and
$\langle B',Y'\rangle=o(\delta)$ since $\langle B,Y\rangle=0$
and $|B-B'|\le2|BQ|=o(1)$ after extension by zero. This proves
\eqref{eq:shpair}.

The identity $\langle[A',C'],(A')^2\rangle=0$ is exact by
cyclicity. Substitute the first compressed equation. The identity
and $A'$ terms give zero, and
$\langle[A',C'],B'\rangle=|C'|^2$. Hence
\[
 |y|\,|C'|^2\le
 2|A'U'||C'U'|+o(s)|[A',C']|+o(\delta\eta^2)=o(\delta\eta^2),
\]
since $|C'U'|=O(\eta^2)$, $|[A',C']|=O(b\eta)$ and
$sb\le2\delta\eta$. This gives $y=o(\delta)$, and by interchange
$w=o(\delta)$. Next use
$[(A')^2,B']=[A',\{A',B'\}]$ and pair with $C'$.
Moving the commutators onto $C'$ in the terms containing $F',J'$
permits another application of \eqref{eq:shpair}. We get
\[
 |x-2w|\,|C'|^2
 \le 2|U'||B'U'||C'|+o(s)O(b\eta)+o(\delta\eta^2)
 =o(\delta\eta^2).
\]
Thus $x=o(\delta)$, and likewise $z_0=o(\delta)$.
Returning to the uncompressed equations \eqref{eq:shjordan} gives
$|Z|+|P-P_0|=o(\delta)$, contradicting \eqref{eq:shchoose}.
This proves \eqref{eq:shprojectfinal}. Consequently
\begin{equation}\label{eq:shPfinal}
 \int |P|^2\le\int e+o(\delta^2)
\end{equation}
by \eqref{eq:shproject}.

\subsection{The symmetric derivative of the curvature divergence}
\label{sec:symmetricU}

We prove
\begin{equation}\label{eq:tnormal}
 \int |T|^2=o(\delta^2),\qquad \int(u-k)^2=o(\delta^2).
\end{equation}
The argument uses $|\tau-k|=O(\delta^2)$, $\int v=o(\delta^2)$
and $\int|W|^2=o(\delta^2)$. It applies on either side of
$2n-2$. In the next estimate we keep the curvature factor since
$\|C\|_{L^2}$ itself may be much larger than $\delta$.

Write $\bar u=\int u$. By \eqref{eq:shc}, $\int c=2k+O(\delta^2)$.
Integration by parts gives
\[
 \int\langle C,W\rangle=\int c-2\bar u .
\]
We estimate the left side using \eqref{eq:shdU}. For the shape
terms the exact identity
\[
 \langle C,ACA+BCB\rangle
 =-\langle E,CC^\top\rangle+
       \tfrac12\big(|\{A,C\}|^2+|\{B,C\}|^2\big)
\]
follows by expanding the squares. The last two squares cost
$O(\mu|P|^2)$ by the commutator expressions following
\eqref{eq:shdU}.
The identities
$\overline H H=E+iC$ and $H\overline H=E-iC$ yield
\[
 CC^\top=E^2-\operatorname{Re}(\overline H P\overline H),
 \qquad CH=i(EH-\overline H P).
\]
Consequently
\[
 \|CC^\top-2kE\|_{L^2}+\|CH-2ikH\|_{L^2}=o(\delta).
\]
Indeed $E-2kI=Z-2UU^\top$, $\|H\|_{\op}\le\sqrt{2\mu}$,
$|EU|\le\sqrt{\mu v}$ and $\sup u=o(1)$.
Now $|CU|\le2\sqrt{\mu v}$, $\tr Z=2(u-\tau)$ and
$\langle Z,E\rangle=|Z|^2-2U^\top ZU+2k\tr Z$.
The identity $U^\top ZU=v+2u(u-k)$ gives
$|\int U^\top ZU|\le O(\delta^2)+2k|\bar u-k|$.
Using $E=2kI-2UU^\top+Z$ and pairing the $Z$ term with
$2kE$ up to integrated error $o(\delta^2)$ gives
\begin{equation}\label{eq:ccapprox}
 \int\langle E,CC^\top\rangle
 =2k\int c+O(k^2|\bar u-k|)+o(\delta^2).
\end{equation}

For the last term in \eqref{eq:shdU}, write
$\omega_{ij}=\operatorname{Im}\tr(\overline D_i D_j)$
and substitute $D=iK+R$. The term quadratic in $R$ paired
with $C$ is $O(\mu|R|^2)$. For the term quadratic in $K$,
expansion gives
\[
 \operatorname{Im}\tr(\overline K_i K_j)
 =2u C_{ij}+2\big(U_j(CU)_i-U_i(CU)_j\big)
        +2\operatorname{Im}(\overline{(HU)_i}(HU)_j).
\]
Thus its contraction is $2uc+O(|CU|^2+\mu v)$.
For the two mixed terms note that
\[
 \sum_i C_{ij}K_i=-H(CU)_j
        +(HC e_j)U^\top+U(HC e_j)^\top
 =-2ik(K_j-HU_j)+o_{L^2}(\delta),
\]
with the norm taken over all slots, where $HU_j$ denotes
the matrix $H$ times the scalar $U_j$. Here we used the transpose
of the estimate for $CH$. The mixed contribution to
$\langle C,\omega\rangle$ is
$2\operatorname{Im}\sum_{ij} C_{ij}\tr(\overline{iK_i}R_j)$.
By symmetry $\sum_j\tr(\overline{K_j-HU_j}R_j)$ equals
two thirds of $\sum_j\tr(\overline K_j R_j)$, whose imaginary
part is $-6v$ by \eqref{eq:shf} and its proof. Hence
\[
 \int\langle C,\omega\rangle=2\int u c+o(\delta^2).
\]

From \eqref{eq:shc}, $\int|c-2k|=O(\delta^2)$, so
$\int(u-k)c=2k(\bar u-k)+o(\delta^2)$ as $\sup u=o(1)$.
Putting the three contributions into \eqref{eq:shdU} gives
\[
 \int c-2\bar u=4\int(u-k)c+
        O(k^2|\bar u-k|)+o(\delta^2).
\]
Since $\int c=2k+O(\delta^2)$, we obtain first
$|\bar u-k|=O(\delta^2)$, then $\int c-2\bar u=o(\delta^2)$.
Equation \eqref{eq:shboch} proves the assertion for $T$.
Finally $\nabla u=(T-C)U$ has $L^2$ norm $o(\delta)$, by
$|CU|\le 2\sqrt{\mu v}$ and $\sup u=o(1)$. The uniform
Poincar\'e inequality and the estimate on $\bar u$ prove
\eqref{eq:tnormal}.

\subsection{The remaining mode of the first derivative}
\label{sec:remaining}

Here and below all errors in tensor identities are measured in
$L^2$ unless otherwise indicated. Write $g=\nabla z$ in this
subsection. We claim
\begin{equation}\label{eq:relativeR}
 \nabla g=-P+o(\delta),\qquad
 R_{ijl}=\tfrac12(\bar H_{ij}g_l+\bar H_{il}g_j+
                       \bar H_{jl}g_i)+o(\delta).
\end{equation}
In particular
\begin{equation}\label{eq:resonance}
 \int |P|^2=\int e+o(\delta^2),\qquad
 \int |R|^2=\tfrac32\int e+o(\delta^2).
\end{equation}

Indeed the trace equation in the proof of \eqref{eq:shP}
gives $\Delta z=-z+o(\delta)$. Consequently
$\int|g|^2=2\int e+o(\delta^2)$. For the Hessian,
commuting the Laplacian through one derivative gives
\[
 \int|\nabla g|^2=\int|\Delta z|^2-q\int|g|^2+o(\delta^2)
                 =\int e+o(\delta^2).
\]
The error from Ricci is $O(\mu)\int|g|^2$.
The curvature of the complex line of $z$ and its divergence
have norms $2|C|$ and $2|U|$, both uniformly $o(1)$.
These contribute at most $o(1)\int(|g|^2+|z|^2)$.
As $\operatorname{div} P=g/2$ by Codazzi,
$\int\operatorname{Re}\langle P,\nabla g\rangle=-\int|g|^2/2$.
Therefore
\[
 0\le\int|P+\nabla g|^2=\int|P|^2-\int e+o(\delta^2)
 \le o(\delta^2)
\]
by \eqref{eq:shPfinal}. This gives both assertions involving $P$.

For use in the integrated commutation formula define
$(dR)_{ij}=\nabla_i R_j-\nabla_j R_i$, with $R_j$
the symmetric matrix in the other two slots. We have
\begin{equation}\label{eq:relativecurl}
 \operatorname{div}R=-\tfrac12 z\bar H+o(\delta),\qquad
 (dR)_{ij}=\tfrac12(\bar H J_{ij}P-PJ_{ij}\bar H)
                      +o(\delta).
\end{equation}
For the first identity, the product rule gives
\[
 \operatorname{div} K=\sum_l D_l U_l+
       H\nabla U+(\nabla U)^\top H
   =iuH+\tfrac12[C,H]+o(\delta).
\]
Here $\operatorname{div}U=0$ and the error is controlled by
$\sqrt u\,|R|+\sqrt{uv}+|T|$. Inserting \eqref{eq:shtwo}
and $[C,H]=4ikH+o(\delta)$ from Section~\ref{sec:symmetricU}
leaves a further term $(\tau+u-2k)H=o(\delta)$.

To verify the second identity, abbreviate $J_{ij}$ to $J_0$.
The commutator and product formulas give
\[
\begin{aligned}
 (dD)_{ij}={}&k[J_0,H]+\tfrac12(HJ_0 E-EJ_0 H)
          +\tfrac i2(HJ_0 C+CJ_0 H)\\
       &+\tfrac12(\bar H J_0 P-PJ_0\bar H)-iC_{ij}H,\\
 i(dK)_{ij}={}&-HJ_0 UU^\top+UU^\top J_0 H
    +\tfrac i2(HJ_0 C+CJ_0 H)-iC_{ij}H+o(\delta).
\end{aligned}
\]
For the first formula expand $A J_0 A+B J_0 B=
(HJ_0\bar H+\bar H J_0H)/2$. For the second,
the terms with derivatives of $H$ reduce to
$i(D_i U_j-D_j U_i)$ by Codazzi. Replace $D$ by $iK$ here
and $\nabla U$ by $-C/2$ elsewhere, at total cost
$O(\sqrt u\,|R|+|T|)$. The formula follows by subtracting,
since $E=2kI-2UU^\top+Z$ and $\|Z\|_{L^2}=o(\delta)$.
All errors include the sum over $i,j$. Expanding the four products
in the second identity of \eqref{eq:relativecurl} gives
\[
 \int|dR|^2=\int|P|^2+o(\delta^2).
\]
Each diagonal product before the factor $1/4$ contributes $|P|^2$.
Cross terms with one common slot cost $O(\mu|P|^2)$.
The others are bounded by the squared contractions of $P$ against
$A,B$, whose integrals are $o(\delta^2)$ by the projection estimate.

The integrated identity for the three-tensor $R$ is
\[
 \int\big(|\nabla R|^2+q|R|^2-2|A:R|^2-2|B:R|^2\big)
 =\int\left(|\operatorname{div}R|^2+\tfrac12|dR|^2\right)
      +o(\delta^2).
\]
Indeed expand the square of the skew difference and integrate
its cross term by parts twice. In the resulting commutator
the first slot contributes Ricci. Each remaining tangent slot
gives $-|A:R|^2-|B:R|^2$ up to
$O(\mu |R|^2+k|\tr R|^2)$. Here $\tr R=-2iHU$.
The normal action costs $O(\mu |R|^2)$ as well.

With bilinear contractions we have
\[
 H:R=g/2-i(zU+2PU),\qquad
 \bar H:R=-2iH\bar H U.
\]
Thus the sum $2|A:R|^2+2|B:R|^2$ integrates to
$\frac14\int |g|^2+o(\delta^2)$. Equations \eqref{eq:relativecurl}
and the integrated identity now give
\[
 \int|\nabla R|^2+\tfrac12\int|R|^2
       =\tfrac32\int e+o(\delta^2).
\]
Also $H:\nabla R=\nabla g/2+o(\delta)$. Indeed the error after
differentiating $H:R$ costs at most a constant times
\[
 \sqrt f\,|R|+\sqrt u\,(|g|+|\nabla P|)
           +(|C|+|T|)(|z|+|P|),
\]
using $\nabla U=(T-C)/2$.
For any symmetric three-tensor $V$, the estimate
$|H:V|^2\le(1/3+O(\mu))|V|^2$ was proved in
\eqref{eq:shP}. Apply it to $R$ and to every derivative of $R$,
respectively, obtaining
\[
 \int|R|^2\ge\tfrac32\int e+o(\delta^2),\qquad
 \int|\nabla R|^2\ge\tfrac34\int e+o(\delta^2).
\]
Both bounds must be equalities to the indicated order.
Expanding the squared norm of the difference in the second
formula of \eqref{eq:relativeR} proves that formula. The
contraction terms there integrate to $\tfrac32\int|g|^2$
with a minus sign, and the squared comparison tensor integrates
to $\tfrac34\int|g|^2$, both up to $o(\delta^2)$.

\subsection{The scalar equation for the curvature divergence}
\label{sec:squareU}

Write $X\simeq Y$ if $\|X-Y\|_{L^1}=o(\delta^2)$. We use
\[
 \int(|Z|^2+|T|^2+v+(u-k)^2)=o(\delta^2),\qquad
 |\tau-k|=O(\delta^2).
\]
Thus \eqref{eq:shc} gives $c\simeq 2k-|P|^2$ where
$P=H^2$. It follows from \eqref{eq:shf} and \eqref{eq:shtwo}
that
\begin{equation}\label{eq:uerror}
 3(u-k)\simeq e-|R|^2-2|P|^2-(\tau-k).
\end{equation}
In particular $\|u-k\|_{L^1}=O(\delta^2)$.

Since $\operatorname{div} W=\Delta U-(q-k)U+EU+U$,
the product rule and $2\nabla U=T-C$ give
\begin{equation}\label{eq:Du2}
 (\Delta+1)u=c/2+2(\tau-k)u-2v+|T|^2/2-|W|^2
                  +2\operatorname{div}(WU).
\end{equation}
Here $WU$ has components $W_{ij}U_j$, with repeated indices
summed. We will show that the last divergence has integral
$o(\delta^2)$ against any smooth scalar function with uniformly
bounded value and gradient.

First $\langle C,W\rangle\simeq0$. Indeed all contractions
in the proof of \eqref{eq:tnormal} have the same estimates
in $L^1$ before integration. We now have
$\|u-k\|_{L^1}=O(\delta^2)$ and
$U^\top ZU=v+2(u-k)^2+2k(u-k)\simeq0$.
In particular $\langle E,CC^\top\rangle\simeq2kc$ and
$\langle C,\omega\rangle\simeq2uc$, giving the assertion by
\eqref{eq:shdU}. Thus
\begin{equation}\label{eq:divcur}
 \operatorname{div}(CU)=u-c/2+\tfrac12\langle C,W\rangle,
 \qquad \|\operatorname{div}(CU)\|_{L^1}=O(\delta^2).
\end{equation}

Put $Y=HU$, $D_U=\sum_l U_l D_l$ and
$V=\operatorname{Re}(\overline H D_U U)$. We have
\[
 WU\simeq -8kCU-4V .
\]
Indeed $HC=-2ikH+o_{L^2}(\delta)$ gives
$(ACA+BCB)U\simeq 2k(BA-AB)U=-2kCU$.
For the last term in \eqref{eq:shdU} write
\[
 (\omega U)_i
 =-\operatorname{Re}\tr(\overline K_i D_U)
    +\operatorname{Im}\tr(\overline R_i D_U).
\]
The first term is $-2V_i$ since
$\operatorname{Re}\tr(\overline H D_U)=0$.
In the second use $D_U=iuH+o_{L^2}(\delta)$ by
$K_U=uH+YU^\top+UY^\top$. As
$\operatorname{Re}\tr(\overline R_i H)=-2(CU)_i$
by $R=D-iK$ and $\overline H H=E+iC$, the result is
$-2u(CU)_i$ up to $o(\delta^2)$ in $L^1$.
We may replace $u$ here by $k$ by \eqref{eq:uerror}
and $\sup|CU|=o(1)$.

We next show $\operatorname{div}V\simeq0$.
Using Codazzi and the trace-free identity,
\[
 \operatorname{div}V=
 \operatorname{Re}\big(
  \overline H_{ij}\nabla_i D_{jkl} U_k U_l
  +\overline H_{ij}(D_U)_{jk}(T_{ik}-C_{ik})\big).
\]
Move the derivative in the first term past $\nabla_k$,
writing $D_{jkl}=\nabla_k H_{jl}$. Differentiating $|H|^2=1$
twice gives
\[
 \operatorname{Re}(\overline H_{ij}\nabla_k D_{ijl})U_kU_l
     =-|D_U|^2.
\]
This is equivalent to $-u^2$ in our notation. Indeed
$D_U=i u H+i(YU^\top+UY^\top)+R_U$,
the last two summands have squared integral $o(\delta^2)$,
and their real pairings with $iH$ are $2v$ and $-2v$
respectively, using
$\operatorname{Im}\tr(\overline H D_U)=u$.

The metric part of
$\operatorname{Re}(\overline H_{ij}[\nabla_i,\nabla_k]H_{jl})U_kU_l$
is $-ku$. The two terms with $v$ cancel and one trace vanishes.
The normal action has size at most $|CU|\,|\overline H Y|$.
For the extrinsic tangent action insert, for $X=A,B$,
\[
 (X_{ij}X_{km}-X_{kj}X_{im})H_{ml}
 +(X_{il}X_{km}-X_{kl}X_{im})H_{jm}.
\]
The first three products after contraction are $O(v)$.
The last is bounded by
$|U^\top XU|\,|\tr(XE)|\le\sqrt{uv}\,|P|$
since $\tr(HE)=\tr(P\overline H)$. All these errors
are $o(\delta^2)$ in $L^1$.

Finally set $D_U=iuH+J_0$.
In the term with $T-C$, the first summand gives
$uc-u\langle C,T\rangle\simeq uc$ because
$\langle C,T\rangle=\langle C,W\rangle$.
The product of $J_0$ with $T$ is negligible by
Cauchy--Schwarz. Against $C$, use
$\overline H C=2ik\overline H+o_{L^2}(\delta)$
and $\operatorname{Im}\tr(\overline H J_0)=0$.
Consequently
\[
 \operatorname{div}V\simeq -u^2-ku+uc\simeq0
\]
by $\|u-k\|_{L^1}+\|c-2k\|_{L^1}=O(\delta^2)$ and
$\sup u=o(1)$. In conjunction with \eqref{eq:divcur}
this proves the asserted weak estimate for $\operatorname{div}(WU)$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:normalsharp}]
For a scalar $a$ write $a_0=a-\int a$. We use smooth real tests
$\phi$ with
\[
 \|\phi\|_\infty+\|\nabla\phi\|_\infty+\|\Delta\phi\|_\infty\le1.
\]
All the estimates against these tests are uniform. By
\eqref{eq:shP}, the scalar Poincar\'e inequality applied to
$|P|$ gives $\|\,|P|-\int|P|\,\|_{L^2}=o(\delta)$.
Cauchy--Schwarz gives $(|P|^2)_0\simeq0$, hence also $c_0\simeq0$
by \eqref{eq:shc}. Applying \eqref{eq:Du2} and the preceding
divergence estimate therefore gives
\[
 \int u_0(\Delta+1)\phi=o(\delta^2).
\]

Put $g=\nabla z$ and $r=(\Delta+1)z$. We have
$\|r\|_{L^2}=o(\delta)$ by the trace equation in the proof of
\eqref{eq:shP}. Commuting one derivative as in
Section~\ref{sec:remaining} gives
\[
 \Delta g=-g/2+\nabla r+o_{L^2}(\delta).
\]
The derivative of the error can be transferred to the other
factors, giving
\[
 \left|\int\phi\,\langle g,\nabla r\rangle\right|
 \le\|r\|_{L^2}\big(\|\Delta z\|_{L^2}+\|g\|_{L^2}\big)
 =o(\delta^2).
\]
By \eqref{eq:relativeR}, $|\nabla g|^2\simeq |P|^2$.
Applying the product rule to $|g|^2$ and subtracting its mean gives
\[
 \int (|g|^2)_0(\Delta+1)\phi=o(\delta^2).
\]
The other formula of \eqref{eq:relativeR} gives
$|R|^2\simeq3|g|^2/4$ by expansion, since the cross terms
cost $O(\mu |g|^2)$. Thus \eqref{eq:uerror} yields
\[
 \int e_0(\Delta+1)\phi=o(\delta^2).
\]

Apply Lemma~\ref{lem:weak-two} to $X=z/\delta$ in the complex
representation of the real rank two bundle of traceless
symmetric normal endomorphisms. Indeed $\|X\|_{L^2}=O(1)$,
$\|(\Delta+1)X\|_{L^2}=o(1)$ and $|X|^2=2e/\delta^2$.
It follows that $\int e=o(\delta^2)$. Equations
\eqref{eq:resonance}, \eqref{eq:shprojectfinal},
\eqref{eq:tnormal} and \eqref{eq:shP} now show that every
term defining $\delta^2$ is $o(\delta^2)$, a contradiction.
Hence $\delta=0$ eventually. Equation \eqref{eq:shZlarge}
gives $\tau=k$, equivalently $S=2n-2$, and the vanishing
tensors in the definition of $\delta$ give
\eqref{eq:normalmodel}.
\end{proof}

\subsection{The ambient Clifford system at equality}
\label{sec:fkmrigidity}

We identify the immersion from the equality identities. Return to
the unit sphere in $\R^{n+3}$ obtained by codimension reduction,
and write $x$ for the position vector. Use a local orthonormal
normal frame $\nu_1,\nu_2$ and the connection form
$\omega(X)=\langle\nabla^\perp_X\nu_1,\nu_2\rangle$.
In orthonormal frames for the original metric let
\[
 A_1=A/\sqrt k,\qquad A_2=B/\sqrt k,\qquad
 E=U^\sharp/\sqrt k,\qquad \eta=E^\flat ,
\]
where the components on the right refer to the scaled orthonormal
frames. Thus $E$ is unit, $A_i E=0$,
$A_i^2=I-E\otimes E$ and $A_1 A_2=-A_2 A_1$.
The identity $2\nabla_i U_j=-C_{ij}$ becomes
$\nabla_X E=A_1A_2X$ since $C$ is skew. The first derivative
identity for $H$ gives the following ordinary tangent derivatives
of the endomorphisms. With $\theta=\omega-\eta$ they take the form
\[
 \begin{aligned}
 \nabla_X A_1&=\theta(X)A_2-(A_2 X)\otimes E-E\otimes(A_2 X),\\
 \nabla_X A_2&=-\theta(X)A_1+(A_1 X)\otimes E+E\otimes(A_1 X).
 \end{aligned}
\]
Here $v\otimes w$ acts by $Y\mapsto\langle w,Y\rangle v$.
In particular the term $\omega(X)A_2$ in the first line
comes from differentiating the chosen normal frame.

Define two symmetric endomorphisms of $\R^{n+3}$ by the table
\[
\begin{array}{c|cccc}
 &x&\nu_1&\nu_2&Y\in T_xM\\ \hline
 P_1&\nu_1&x&E&-A_1Y+\eta(Y)\nu_2\\
 P_2&\nu_2&-E&x&-A_2Y-\eta(Y)\nu_1 .
\end{array}
\]
On $\operatorname{span}\{x,\nu_1,\nu_2,E\}$ the table gives
$P_i^2=I$ and $P_1 P_2=-P_2P_1$. On its orthogonal complement
the same relations follow from the shape operators.
For the flat ambient derivative $\bar\nabla$ we claim
\[
 \bar\nabla_X P_1=\theta(X)P_2,\qquad
 \bar\nabla_X P_2=-\theta(X)P_1.
\]
Indeed $\bar\nabla_X\nu_1=-A_1 X+\omega(X)\nu_2$,
$\bar\nabla_X\nu_2=-A_2 X-\omega(X)\nu_1$ and
$\bar\nabla_X E=A_1 A_2 X-\eta(X)x$. Substitution on
$x,\nu_1,\nu_2$ gives respectively
$\theta(X)\nu_2,-\theta(X)E,\theta(X)x$ for the first derivative.
Its tangent block on $Y$ is
\[
 -(\nabla_X A_1)Y-\eta(Y)A_2 X-\langle A_2 X,Y\rangle E
 =-\theta(X)A_2Y .
\]
Symmetry supplies the remaining entries. Replacing the frame
by $(\nu_2,-\nu_1)$ gives the second identity.

Thus the plane of the two endomorphisms is constant. This plane
is unchanged by a change of normal frame. Under rotations the
pair transforms as the frame, and reversing one normal reverses
$E$ since $C$ changes sign. Connectedness therefore gives a single
fixed plane on all of $M$. Freeze the generators at one point.
Every position vector satisfies
$\langle P_1 x,x\rangle=\langle P_2 x,x\rangle=0$.
The involution $P_2$ interchanges the two eigenspaces of $P_1$
isometrically. Identifying these eigenspaces via $P_2$ gives
$n+3=2d$ and
\[
 P_1(u,v)=(u,-v),\qquad P_2(u,v)=(v,u).
\]
The image lies in
$\{(u,v):|u|=|v|=1/\sqrt2,\ \langle u,v\rangle=0\}$.
This manifold has dimension $2d-3=n$, so the immersion is a local
isometry onto it. We may take the smallness threshold to ensure
$d\ge4$ since $\mu\ge1/n$. Projection to the first vector gives
a sphere bundle with base $\mathbb S^{d-1}$ and fiber
$\mathbb S^{d-2}$ up to scale. In particular the manifold is
connected and simply connected. Compactness now makes the local
isometry a one-sheeted covering. Conversely, the two-frame example
in Section~\ref{sec:codimsharp} has $S=2n-2$ and satisfies the
smallness requirement for all sufficiently large odd $n$.

\begin{proof}[Proof of Theorem~\ref{thm:stiefel}]
By Theorem~\ref{thm:reductiontwo}, for sufficiently small $\delta$
the first normal space has rank two and the immersion lies in a
totally geodesic $\mathbb S^{n+2}$. The manifold is compact.
When $\nabla h$ vanishes identically,
Theorem~\ref{thm:upper-two} gives the three-sphere product.
Its smallest dimension is at least $n/(1+2n\delta)$ by the Ricci
calculation in the proof of Corollary~\ref{cor:flat}.
As $1/n\le\mu\le\delta$, this bound exceeds one for small
$\delta$. Thus the product is simply connected and the covering
is trivial. Conversely, the stated dimension condition gives
the required bound on $\Theta$ for those products.

If $\nabla h$ is nonzero somewhere, Proposition~\ref{prop:normalsharp}
forces \eqref{eq:normalmodel} for sufficiently small $\delta$.
Otherwise there would be a sequence with $\mu\to0$ violating
that proposition. We have just seen that \eqref{eq:normalmodel}
gives the first family. The two examples occur in the indicated
dimensions by Section~\ref{sec:codimsharp} and by choosing the
three dimensions as equal as possible.
\end{proof}

\section{The upper endpoint at full essential codimension}
\label{sec:maxrank}

\subsection{A square test for bundles of bounded rank}\label{sec:square-bounded}

We first give a fixed-rank substitute for the rank two step of
Section~\ref{sec:upper-two}. In this section integrals on closed
manifolds use normalized volume and $(f)_0$ denotes $f$ minus
its mean. The argument differentiates the scalar constraint
before taking any further traces.

\begin{lemma}\label{lem:chaos-deriv}
Let $\lambda>0$ be fixed. On a sequence of closed manifolds with
normalized volume and metric bundles of rank at most $m$, write
$P_i=\nabla_i H$ and $B_{ij}=\nabla_iP_j$ for smooth sections $H$.
Assume
\[
 \|H\|_8+\|P\|_8+\|B\|_8=O(1),\qquad
 \|\Delta H+2\lambda H\|_2+\|\Delta P+\lambda P\|_2
     +\|\nabla B\|_2+\|B-B^\top\|_2=o(1).
\]
If $\|(|P|^2-\lambda |H|^2)_0\|_2=o(1)$, then
$\|H\|_2+\|P\|_2+\|B\|_2=o(1)$.
\end{lemma}
\begin{proof}
We use the following integration by parts observation.
Suppose $A,T$ are bounded in $L^4$, $A=o(1)$ in $L^2$ and
\[
 \nabla A=T+o(1)\quad\text{in }L^{8/5},\qquad
 \|\operatorname{div}T\|_{8/5}=O(1),
\]
where the divergence contracts the new derivative slot.
To see that $T=o(1)$ in $L^2$, pair the derivative with $T$,
integrate by parts and use interpolation to obtain
$\|A\|_{8/3}=o(1)$.

Use a dot for a fiber pairing and sum repeated tangent indices.
Starting with $(|H|^2-\lambda^{-1}|P|^2)_0/2$, apply the observation
successively to the four tensors below.
\[
\begin{aligned}
 F_i &= H\cdot P_i-\lambda^{-1} B_{ij}\cdot P_j,\\
 G_{ki}&= P_k\cdot P_i+H\cdot B_{ki}
              -\lambda^{-1} B_{ij}\cdot B_{kj},\\
 T_{lki}&=B_{lk}\cdot P_i+P_k\cdot B_{li}+P_l\cdot B_{ki},\\
 A_{rlki}&= B_{lk}\cdot B_{ri}+ B_{rk}\cdot B_{li}
                                      + B_{rl}\cdot B_{ki}.
\end{aligned}
\]
Each line is the derivative of its predecessor up to terms containing
$\nabla B$, which are $o(1)$ in $L^{8/5}$. For the divergences each
differentiated first slot gives $\Delta H$ or $\Delta P$. All remaining
terms are contractions of two factors from $H,P,B,\nabla B$ without
internal traces. Hence the required bounds are independent of dimension.
In particular $\|A\|_2=o(1)$.

Replacing $B$ by its symmetric part in $A$ costs $o(1)$ in $L^{8/5}$
and the resulting tensor is bounded in $L^4$, so it still tends to
zero in $L^2$. Denote the symmetric matrices of this part in an
orthonormal fiber frame by $B_a$. For each unit tangent vector $u$,
the resulting tensor evaluated on four copies of $u$ is
$3\sum_a\langle B_a u,u\rangle^2$. Thus
$\|\max_a\|B_a\|_{\mathrm{op}}\|_4=o(1)$. Expanding its squared norm gives
\[
 3\sum_{a,b}\langle B_a,B_b\rangle^2
     +6\sum_{a,b}\operatorname{tr}(B_aB_bB_aB_b).
\]
The second sum tends to zero in $L^1$ by
$|\operatorname{tr}(B_a B_b B_a B_b)|
 \le\|B_a\|_{\mathrm{op}}^2 |B_b|^2$ and the fixed rank bound.
The first sum is at least $3(\sum_a |B_a|^2)^2/m$.
Consequently $\|B\|_2=o(1)$. Testing the two Laplacian equations
in reverse order completes the proof.
\end{proof}

\subsection{Rigidity in the smallest ambient sphere}

\begin{theorem}\label{thm:fullrank}
For each $L\ge2$, under the hypotheses of
Theorem~\ref{thm:allreduction}, decrease the threshold $\delta_L$ if necessary.
If the essential codimension equals the nearest integer $a$ to $S/n$,
then $S\le an$. Equality holds precisely for a standard minimal
product of $a+1$ round spheres, up to a covering and a totally
geodesic inclusion. More precisely, if $\mu\to0$ and
$v=\int|\nabla h|^2>0$, then
\[
 \int|G-I/a|^2=o(v),\qquad
 \int J=(4/3+o(1))v,\qquad q-1/a=(1/3+o(1))v .
\]
The Gram matrix here is computed in the smallest ambient sphere.
\end{theorem}

For the rest of this section $h$ is the second fundamental form
in the metric $Sg$ and $q=n/S$. We write $G$ for its normal Gram
matrix and $J=\sum_{\nu,\beta}|[h^\nu,h^\beta]|^2$. The symbols $D,Q,A_j,L$
for the derivatives, their Gram matrices and the contraction of
$h$ with $D$ have the meanings of Section~\ref{sec:upper-two}.
Here each normal index ranges over the full normal rank.
The contraction denoted by $L$ carries three indices and is
separate from the fixed upper bound on $S/n$.

\begin{proof}
After taking subsequences fix $a$ and write $\lambda=1/a$.
Theorem~\ref{thm:localnormal} gives $q=\lambda+O(\mu)$.
In the smallest ambient sphere the rank $l$ in
\eqref{eq:Bsplit} equals $a$. Otherwise the parallel subbundle
constructed in the proof of Theorem~\ref{thm:allreduction}
would give a still smaller ambient sphere.
In the weighted Cauchy--Binet argument for that estimate, the
only selection of $a$ vectors of total weight $a$ uses vectors
of weight one. All terms with fewer vectors have sum $O_L(\mu)$.
Indeed, if for some $j<a$ the sum of weight $a$, size $j$ volumes is
$m_j$, adjoining one vector and using $\beta_a\ge c_{L,\varepsilon}$
gives $c_{L,\varepsilon}m_j\le C_L\sum_{i=a+1}^{2a}T_i$.
Thus $\det G\ge c_L>0$. Applying the same volume formula to
$a-1$ copies of weight one and one of weight two gives
\[
 (\det G)\operatorname{tr}(G^{-1} A_1)/2
       \le T_{a+1}/(a+1)!=O_L(\mu).
\]
Consequently $|D|^2=O_L(\mu)$. The trace identity
\[
 f=|D|^2=|W|^2+\lambda-q+J,\qquad W=G-\lambda I
\]
now gives $|W|=O_L(\sqrt\mu)$.

Use $C_{ab}=[h^a,h^b]$ with both ordered indices summed in the
matrix norm, so $|C|^2=J$. With the form norm on tangent indices
one has $|C|_{\Lambda^2}^2=J/2$. Use the induced connection on
normal endomorphisms. The normal Bianchi identity, Codazzi and
the divergence formula of Section~\ref{sec:codimgap} give
\[
 d^\nabla C=0,\quad (d^{\nabla *}C)_{ab}=L_{ba}-L_{ab},
 \quad |L|^2=\tfrac14|\nabla W|^2+\tfrac14|d^{\nabla *}C|^2,
 \quad |\nabla C|\le C_L\sqrt\mu\,|D|.
\]
In the integrated Weitzenb\"ock formula the tangent curvature acts
as $2qI+O_L(\mu)$ on two-forms by the Gauss equation. The twist
adds a sum of contractions of the normal curvature with the
endomorphism indices and a tangent slot, of norm at most
$C_L|C|=O_L(\sqrt\mu)$ as an operator. Consequently
\[
 \int|d^{\nabla *}C|^2
  =\tfrac12\int|\nabla C|^2+(q+O_L(\sqrt\mu))\int J,
 \qquad \int J=O_L(v).
\]
The trace-free part of the Gram equation gives
\[
 \Delta W=-2\lambda W+2(q-\lambda)W+
 2(A_1-W^2+E_0h^\top)^\circ,\qquad
 |E_0h^\top|\le C_L J.
\]
The last bound follows by writing each entry as a sum of inner
products of two commutators. Pairing with $W$, using
$|\nabla W|\le2|D|$ and absorbing the cubic term yields
$\int|W|^2=O_L(v)$. Hence $|q-\lambda|=O_L(v)$.
If $v=0$, then $J=|W|^2=0$ and $q=\lambda$. Let $x$ denote the position vector and $\alpha^S$ the spherical
second fundamental form in the original metric. The Euclidean
form $\alpha^E=\alpha^S-gx$ is parallel and its normal connection
is flat. On the universal cover take a parallel orthonormal normal
frame. The corresponding shape operators are parallel, symmetric
and commute. Their distinct common eigenspaces $E_j$ are parallel
and give mutually distinct parallel curvature normals $\xi_j$ with
$\alpha^E(X,Y)=\sum_j\langle X_j,Y_j\rangle\xi_j$, where
$X_j$ is the orthogonal projection of $X$ onto $E_j$.
Each $\xi_j$ has inner product $-1$ with $x$. The mixed
sectional curvatures vanish by parallelism, hence the Gauss
equation gives $\langle\xi_i,\xi_j\rangle=0$ for $i\ne j$.
The trace formula $\sum_j n_j\xi_j=-nx$, $n_j=\dim E_j$,
and invertibility of $G$ show that these normals span the
Euclidean normal space. There are $a+1$ of them and
$|\xi_j|^2=n/n_j$. By the Gauss and Weingarten formulas each
$E_j\oplus\mathbb R\xi_j$ is a fixed Euclidean subspace.
The projection of $x$ onto it is $-\xi_j/|\xi_j|^2$, with
derivative $X\mapsto X_j$. The original immersion is therefore
a local isometry into the product of the spheres of radii
$\sqrt{n_j/n}$. Completeness makes it a covering. Conversely
these products have parallel second fundamental form, commuting
shapes and $S=\sum_j n_j(n/n_j-1)=an$.

Suppose $v>0$. The moment proof of \eqref{eq:upper-two-mom}
extends to these norms. The extra terms in the equation
of $W$ are bounded by $C_L(|W|+|C|+|D|)$ and the same product
estimate gives $|\Delta C|\le C_L(|C|+|D|^2)$. In this paragraph
all errors written $o(\sqrt v)$ hold in every fixed finite $L^p$
unless specified otherwise. By \eqref{eq:upper-two-D} and contraction
as in \eqref{eq:upper-two-Llap},
\[
 \Delta D=\lambda D-2\mathcal B L+o(\sqrt v),\qquad
 \Delta L=-\lambda L+o(\sqrt v).
\]
Indeed the three placements of $h$ contribute $-2GL$ and two
$O_L(\mu |L|)$ terms to the contraction. The product rule gives
$\Delta(\mathcal B L)=-\lambda\mathcal B L+o(\sqrt v)$.
Testing $(\Delta-\lambda)(D-\lambda^{-1}\mathcal B L)$ against
its argument, then interpolating as before, gives
\[
 \|D-\lambda^{-1}\mathcal B L\|_4=o(\sqrt v),\qquad
 \|f-3\lambda^{-1}|L|^2\|_2=o(v),
\]
since $|\mathcal B L|^2=3\lambda|L|^2+O_L(\sqrt\mu |L|^2)$.
The proof of \eqref{eq:upper-two-L2} gives
$\|\nabla^2L\|_2=o(\sqrt v)$ because the squared norm is
$\|\Delta L\|_2^2-q\|\nabla L\|_2^2+o(v)$, with the same estimate
for $Z_{cab}$ by integration against the divergence of
$h^c_{ij} L_{abi}$. The normal curvature divergences on the two
indices are still bounded by $C_L |L|$.

Put $X=W/\sqrt v$ and $Y=L/\sqrt v$. The equations now give
\[
 (\Delta+2\lambda)X=o(1),\qquad
 (\Delta+\lambda)Y=o(1)
\]
in every fixed $L^p$. The squared norms of $C/\sqrt v$ and
$\nabla Y$ differ from their means by $o(1)$ in $L^2$ by the
scalar Poincar\'e inequality and interpolation. Thus
\[
 (|X|^2)_0=3\lambda^{-1}(|Y|^2)_0+o(1),\qquad
 (\Delta+2\lambda)(|Y|^2)_0=o(1)
 \quad\text{in }L^2 .
\]
The product rule bounds $\Delta|X|^2$ and $\Delta|Y|^2$ in $L^2$.
It follows by testing against the difference that
$\|\nabla(|X|^2-3\lambda^{-1}|Y|^2)\|_2=o(1)$.
Write $P=\nabla X=Y+Y^\top$, $B=\nabla P$ and
$R=(|P|^2-\lambda|X|^2)_0$.
Since $\|\nabla R\|_2+\|R\|_2=O(1)$, pairing
$(\Delta+2\lambda)(|X|^2)_0=2R+o(1)$ against $R$ and using
the preceding gradient estimate gives $\|R\|_2=o(1)$.
We have $\Delta P=-\lambda P+o(1)$,
$\|\nabla B\|_2=o(1)$ and $|B-B^\top|\le C_L\sqrt\mu\,|X|$
where the transpose interchanges the tangent indices.
The moment bounds apply to $X,P,B$ since
$|\nabla L|\le |D|^2+|Q|$. Lemma~\ref{lem:chaos-deriv}
therefore gives $\|X\|_2+\|P\|_2=o(1)$.

Finally
\[
 v=3\lambda^{-1}\int |L|^2+o(v)
   =\frac{3}{4\lambda}\int|d^{\nabla *}C|^2+o(v)
   =\tfrac34\int J+o(v).
\]
Integration of the trace identity proves the last assertion and
shows that $q>\lambda$ for small enough $\mu$ whenever $v>0$.
\end{proof}

\section{A dimension-free inequality for symmetric cubic tensors}
\label{sec:cubic-algebra}

We isolate an algebraic form of the dimension obstruction.  There
is no hypothesis on the trace of the cubic or the spectrum of its
quadratic contraction.

\begin{theorem}\label{thm:cubic-algebra}
For a real symmetric cubic tensor $D$ on a Euclidean space put
\[
 T_{ij}=\sum_{k,l}D_{ikl}D_{jkl},\qquad
 \mathcal S_{ijkl}=\sum_p
 (D_{ijp}D_{klp}+D_{ikp}D_{jlp}+D_{ilp}D_{jkp}).
\]
There is an absolute $c>0$ such that
$|\mathcal S|^2\ge c |T|^2$ in Hilbert--Schmidt norms.
\end{theorem}

\begin{proof}
Write $D_x$ for the symmetric matrix with entries
$\sum_p D_{ijp}x_p$ and $D_i=D_{e_i}$.  For any matrix $Z$ put
$D[Z]_i=\langle D_i,Z\rangle$.  Suppose there were a sequence with
$T\ne0$ and $|\mathcal S|^2=o(|T|^2)$.

\smallskip
\noindent\textit{Reduction to almost equal second moments.}
Take a frame in which $T$ is diagonal with entries $t_k$.
Indices with $t_k=0$ may be deleted. Contracting two slots gives
\[
 \sum_{a,b}\mathcal S_{ijab}D_{kab}
   =t_kD_{ijk}+2\tr(D_iD_jD_k).
\]
The trace is symmetric in all three indices.  Since
$D_k/\sqrt{t_k}$ are orthonormal, subtraction after interchanging
$j,k$ gives
\[
 \sum_{i,j,k}\frac{(t_k-t_j)^2}{t_k+t_j}D_{ijk}^2
 \le 2|\mathcal S|^2 .
\]
Here one uses $(u-v)^2/(s+t)\le u^2/s+v^2/t$.

Partition the numbers $\log t_i$ into intervals of length
$\eta>0$ with a uniform random shift. A triple is cut if its
indices do not fall in one interval. The probability of a cut
is at most
\[
 \frac{C}{\eta}\frac{t_{\max}-t_{\min}}{t_{\max}+t_{\min}}
 \qquad(0<\eta<1)
\]
using the extreme values in the triple. Thus, by symmetry and
Cauchy--Schwarz,
\[
 \E\sum_{\rm cut} t_i D_{ijk}^2
 \le \frac C\eta |T|\,|\mathcal S|.
\]
Choose $\eta\downarrow0$ sufficiently slowly and a shift with
the sum $o(|T|^2)$. Delete all cut entries, obtaining $D'$.
View $D,D'$ as matrices with column index $i$ and row $(j,k)$.
Then $T'=(D')^\top D'\le T$ in semidefinite order, block by block.
If $F=D-D'$, the bound on the cut sum gives
\[
 |FD^\top|^2=\tr(F^\top F T)=o(|T|^2),\qquad
 |F(D')^\top|^2\le |FD^\top|^2.
\]
Thus $|\mathcal S(D')|=o(|T|)$ by the three permutations of
$DD^\top$. Also $|T-T'|^2\le\tr(T(T-T'))=o(|T|^2)$, since each
deleted squared entry contributes to the weighted diagonal sum.

Both squared errors add over blocks. Choose a block on which
their sum divided by the sum of its $t_i^2$ tends to zero and
divide the retained cubic by the square root of the largest
$t_i$ there. Relabel the resulting sequence. In dimension $N$ it
satisfies
\begin{equation}\label{eq:cubic-isotropic}
 0\le T\le I,\qquad |T-I|+|\mathcal S|=o(\sqrt N).
\end{equation}
Necessarily $N\to\infty$. In bounded dimension compactness would
give $T=I$ and $\mathcal S=0$, whereas
$\mathcal S(x,x,x,x)=3|D_x x|^2$.

\smallskip
\noindent\textit{A Gaussian contraction.}
Take a standard Gaussian vector $x$ in $\R^N$, and set
\[
 B=D_x,\qquad Y=D[xx^\top-I].
\]
We claim that the following three estimates hold in squared
Hilbert--Schmidt or Euclidean norm.
\begin{equation}\label{eq:cubic-wick}
 \begin{aligned}
 \E|2B^2+D_Y-2T|^2&=o(N),\\
 \E|BY-2Tx|^2&=o(N),\\
 \E|BD_Y+D_YB+D_{BY}|^2&=o(N).
 \end{aligned}
\end{equation}
The first expression inside the norm is $\mathcal S$ contracted
with $xx^\top-I$, with second moment $2|\mathcal S|^2$.
For the next two write
\[
 Z_{iab}=x_ix_ax_b-\delta_{ia}x_b-\delta_{ib}x_a-\delta_{ab}x_i .
\]
For each coefficient tensor $F$ on these slots,
$\E|\sum F_{iab} Z_{iab}|^2=6|\operatorname{Sym}F|^2$, by Gaussian
pairing, with any further indices left free. Thus
\[
 (BY)_k=2(Tx)_k+\tfrac13\sum_{i,a,b}\mathcal S_{kiab}Z_{iab},
\]
which proves the second estimate. For the last one contract
$\mathcal S$ with $x_iY_j$. Its cubic coefficient is
$\sum_j\mathcal S_{klij}D_{jab}$ and its linear coefficient is
$2\sum_{ij}\mathcal S_{klij}D_{jib}$. Their norms are bounded by
$|\mathcal S|$ and $2|\mathcal S|$, respectively, since the norm
of the flattening of $D$ is at most one. This proves
\eqref{eq:cubic-wick}.

Write $|\cdot|_1$ for the sum of singular values.
Since $\E|B|^2=\tr T\le N$, we may replace $D_Y$ by $2I-2B^2$
in the last line of \eqref{eq:cubic-wick} with expected
trace-norm error $o(N)$, using $|LM|_1\le |L|\,|M|$.
We may also replace $D_{BY}$ by $2B$, since
$\E|BY-2x|^2=o(N)$, $|D_z|\le|z|$ and
$|L|_1\le\sqrt N|L|$. Hence
\[
 \E|B^3-\tfrac32 B|_1=o(N).
\]
In addition $\E|\mathcal S(x,\cdot,\cdot,\cdot)|^2=o(N)$ and
$|B|^2=x^\top T x$ has mean $N+o(N)$ and variance at most $2N$.
Choose $x$ realizing all three estimates, with $|B|^2=N+o(N)$.

\smallskip
\noindent\textit{The mixed blocks.}
In a principal frame for $B$ write its eigenvalues as $b_i$.
The squared distance to $\{0,\pm\sqrt{3/2}\}$ is bounded by an
absolute constant times $|b^3-3b/2|$ at every real $b$. We conclude
\[
 \sum_i\operatorname{dist}(b_i,\{0,\pm\sqrt{3/2}\})^2=o(N),
 \qquad
 \sum_{ijk}(b_i+b_j+b_k)^2D_{ijk}^2=o(N).
\]
The second estimate is precisely the contraction with $x$.
Let $I_+,I_-,I_0$ be the three clusters of radii tending to zero
slowly enough that the exceptional set has size $o(N)$.
The total size of $I_+,I_-$ is $2N/3+o(N)$ by $|B|^2=N+o(N)$
and the squared-distance bound. Since $T\le I$, triples meeting
the exceptional set carry squared mass $o(N)$. Among the
remaining triples those containing a nonzero cluster must be
mixed, up to mass $o(N)$, where mixed means one index in each
cluster. Each cluster contributes equally to the first slot of
mixed triples. Moreover the total first-slot mass of a cluster
is its cardinality plus $o(N)$ by \eqref{eq:cubic-isotropic}.
It follows that each cluster has size $N/3+o(N)$ and
\[
 \sum_{\rm not\ mixed}D_{ijk}^2=o(N).
\]
Retain only mixed triples in a tensor $\widetilde D$.
Its second moment $\widetilde T$ is block diagonal, bounded by $I$
because each diagonal block is a compression with some rows
deleted in the flattening. As above, the norms of the two
flattenings are at most one, so
$|\mathcal S(\widetilde D)|=o(\sqrt N)$.

\smallskip
\noindent\textit{Contradiction by the matrix inequality.}
Let $p=|I_+|$, $d=\max(|I_-|,|I_0|)$, so $p\sim d\sim N/3$.
For $i\in I_+$ let $M_i$ be the $d$ by $d$ matrix with entries
$\sqrt{2d}\,D_{ila}$ for $l\in I_-$ and $a\in I_0$, padded by
zeros. The restriction of $\mathcal S(\widetilde D)$ to
$I_+\times I_+\times I_0\times I_0$ gives
\[
 \sum_{ij}|M_i^\top M_j+M_j^\top M_i|^2=o(d^3).
\]
For independent uniform signs $\sigma_i$ put
$M=p^{-1/2}\sum_i\sigma_iM_i$. The two orders of each mixed pair
give, with zero padding,
\[
 \E M^\top M=(d/p)\widetilde T|_{I_0},\quad
 \E MM^\top=(d/p)\widetilde T|_{I_-},\quad
 (d^{-1}\tr M_i^\top M_j)_{ij}=\widetilde T|_{I_+}.
\]
Each unscaled block of $\widetilde T$ is bounded by $I$ and
has trace $d+o(d)$. As $d/p\to1$, the two expectations differ
from $I$ by $o(\sqrt d)$ in Hilbert--Schmidt norm and have
operator norm at most $d/p$.
For an independent copy $M'$ the sign
averages and the preceding sum give
\[
 \E |M^\top M-I|^2+
 \E |M^\top M'+(M')^\top M|^2=o(d).
\]
Indeed the centered first product has one coefficient
$p^{-1}(M_i^\top M_j+M_j^\top M_i)$ for each unordered distinct
pair, and the second uses all ordered pairs.

Take an orthogonal polar factor $O$ of $M$ by a fixed rule.
The singular-value inequality $(s-1)^2\le |s^2-1|$ for $s\ge0$
gives $\E|M-O|^2=o(d)$. Replacing $M,M'$ by $O,O'$ in the
second product changes it by $o(d)$ in expected trace norm,
using Cauchy--Schwarz. The product sum for $O,O'$ has operator
norm at most two, so its expected squared Hilbert--Schmidt norm
is $o(d)$. Finally in the inner product $d^{-1}\tr X^\top Y$
the second moment operator $P$ of $M$ satisfies
\[
 \|P\|_{\rm HS}^2=p^{-2}\left|\widetilde T|_{I_+}\right|^2
             \le 1/p=(1+o(1))/d .
\]
Here the norm on the right is that of the indicated block.
Thus both conditions of Lemma~\ref{lem:average-anticommutation}
hold, a contradiction.
\end{proof}

\section{Exclusion of essential codimension two at the third integer}
\label{sec:third-two}

\begin{theorem}\label{thm:third-two}
There is an absolute $\delta>0$ such that every complete connected
minimal immersion in a unit sphere with constant $S$,
$|S/n-3|\le\delta$ and $\mu\le\delta$ has essential
codimension one or three.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:allreduction} the essential codimension lies
between one and three for small enough $\delta$. Suppose to
the contrary that $\mu\to0$, $q=n/S\to\lambda=1/3$
in essential codimension two. Use the smallest ambient sphere,
the metric $Sg$, $k=1/S$ and normalized volume as before.
Bonnet--Myers gives compactness. Norms without a subscript on
functions or tensor fields will be $L^2$ norms. Pointwise tensor
norms are denoted by vertical bars. We use the order of the
indices of Section~\ref{sec:T}, with the outer derivative last.

The shape operators along the two eigenvectors of the normal
Gram matrix will have squared norms close in mean to $2/3$ and
$1/3$. The fourth power sum of the second operator can dominate
that of the first. We avoid using the former as an error scale.

\subsection{Separation of the principal normals}

Write $\mathcal D=\nabla h$, $Q=\nabla\mathcal D$,
$f=|\mathcal D|^2$ and use $A_j$ for the normal Gram matrices
of the derivatives. By \eqref{eq:localop} every proper flattening
of $h,\mathcal D$ has operator norm at most $C\sqrt\mu$. Moreover
\begin{equation}\label{eq:thirdQsmall}
 |Q|^2=O(\mu).
\end{equation}
Indeed the rank in \eqref{eq:Bsplit} is two by essentiality.
In the volume argument proving that estimate, extend each
singleton of weight three by one vector. The lower bound on
the second eigenvalue and \eqref{eq:detcoefflimit} bound the
sum of these singleton volumes by $C\mu$. The sum is
$\tr A_2/6$.

By the trace identity and the first derivative equation
\eqref{eq:upper-two-D},
\[
 f=\tr G^2-q+J,\quad J=O(\mu),\qquad
 \Delta f=4q f-2\tr(G A_1)+o(1)
\]
uniformly. Here $L_{abk}=\langle h^a,\mathcal D^b_k\rangle$
is $O(\sqrt\mu)$ by the flattening bound. On the other hand
$\Delta J=o(1)$ since the derivative of a commutator costs
$O(\sqrt\mu)$ and its Laplacian is bounded.
The equation for $G$ gives
\[
 \Delta f=4q\tr G^2-4\tr G^3+4\tr(G A_1)+o(1).
\]
Hence $\tr(G A_1)=\frac23(\tr G^3-q^2)+o(1)
=\tr G^2-11/27+o(1)$. If $\beta$ is the smaller eigenvalue of
$G$, this and $\tr(G A_1)\le(1-\beta)f$ give
\[
 2(\beta-1/3)^3
 =\beta(2/3-2\beta+2\beta^2)-2/27\le o(1).
\]
Thus $\beta\le\lambda+o(1)$ uniformly, and the eigenvalues are
separated. Substitution above gives
$\Delta f=-\frac23(f-2/9)+o(1)$. Since
$f\ge2/9-o(1)$, integration shows $\beta\to\lambda$ in each
fixed finite $L^p$.

Pass to a connected finite cover carrying orthonormal eigenvectors
$e_1,e_2$ of $G$ in decreasing order. This preserves normalized
integrals of invariant quantities. Put
\[
 \begin{gathered}
 A=h^1,\quad B=h^2,\quad g=|A|^2=1-\beta,\quad
 t=\beta-\lambda,\quad C=[A,B],\\
 D=\mathcal D^1,\quad E=\mathcal D^2,\quad
 U=A:D,\quad V=B:D,\quad W=A:E,\quad B:E=-U,\\
 T_{kl}=\sum_{ij}D_{ijk}D_{ijl},\qquad
 \omega=\langle\nabla^\perp e_1,e_2\rangle
       =(V+W)/(g-\beta).
 \end{gathered}
\]
Here a colon contracts the two matrix indices. We have
$\nabla A=D+\omega B$, $\nabla B=E-\omega A$,
$\nabla D=Q^1+\omega E$, $\nabla E=Q^2-\omega D$, with the
one-form in the derivative slot. Also $\nabla g=2U$ and
$J=2|C|^2$. The identity
$(g-\beta)|E|^2=gf-\tr(G A_1)$ gives $\|E\|=o(1)$.
For a matrix $M$ write $MD$ for its action on one slot of $D$,
so $|MD|^2=\tr(M^\top M T)$.

\subsection{Two scales of derivative estimates}

Set
\[
 \begin{aligned}
 \mathcal F^2={}&k+(q-\lambda)^2+t^2+|L|^2+|C|^2+|E|^2
       +|Q|^2+|T|^2+|A^2|^2+|AB|^2+|BD|^2,\\
 s^2={}&\int\mathcal F^2,\qquad
 R=\int (|T|^2+|A^2|^2).
 \end{aligned}
\]
All terms in $s^2$ tend to zero. For $T$ use its operator
norm $O(\mu)$ and bounded trace. We have $k=O(R)$ because
$\int g^2/n\le\int|A^2|^2$.
We prove
\begin{equation}\label{eq:third-scales}
 \begin{gathered}
 \|\mathcal F\|_p=O_p(s)\quad(2\le p<\infty),\qquad
 |q-\lambda|=O(s^2),\\
 s^2\le C_0(R+\|AB\|^2+\|BD\|^2)=o(\sqrt R).
 \end{gathered}
\end{equation}

Here are the differential estimates used for the moment bound.
Denote by $\mathcal B(M,u)_{ijk}=M_{ij}u_k+M_{ik}u_j+M_{jk}u_i$
the sum of three placements, and write $\mathcal R^a$ for the
remainder in
\begin{equation}\label{eq:thirdD}
 \begin{aligned}
 (\Delta\mathcal D)^1&=(2q-g)D-2\mathcal B(A,U)
                    -2\mathcal B(B,V)+\mathcal R^1,\\
 (\Delta\mathcal D)^2&=(2q-\beta)E-2\mathcal B(A,W)
                    +2\mathcal B(B,U)+\mathcal R^2 .
 \end{aligned}
\end{equation}
The path description in \eqref{eq:codimD} and \eqref{eq:upper-two-D}
gives, with $C_0$ an absolute constant,
\begin{equation}\label{eq:third-path}
 \begin{aligned}
 |\mathcal R^1|+|\mathcal R^2|
 &\le C_0(k+|A^2|+|AB|+|BD|+\mu |E|),\\
 |\langle\mathcal D,\mathcal R\rangle|
 &\le C_0(k+|AD|^2+|BD|^2+|E|^2).
 \end{aligned}
\end{equation}
Indeed the metric terms use tracelessness. On the paths, two
shapes act on the derivative in the same or different slots.
If both are $A$, use $\|A\|_{\op}^2\le |A^2|$. If one is $B$,
either it acts directly on $D$, or the two shapes form $BA$.
In the paired estimate transfer one action to each derivative.
In particular $|\Delta\mathcal D|\le C_0\mathcal F$.

The Gram equation gives
$|\operatorname{div}\omega|\le C_0(|E|+|C|^2+|L|^2)$
by its off-diagonal entry and
$|\Delta t|\le C_0\mathcal F$ by its diagonal entry. In fact
\begin{equation}\label{eq:third-beta}
 \tfrac12\Delta\beta=(q-\beta)\beta+|E|^2-|C|^2
                                   -(g-\beta)|\omega|^2 .
\end{equation}
The product rule gives $|\nabla L|+|\nabla\omega|\le C_0\mathcal F$,
since the two-derivative cross products are $T$ or contain $E$.
By \eqref{eq:normsim} the remainder in
$(\Delta h)^a=(q-G_{aa})h^a+E_0^a$ has norm at most
$C_0\sqrt\mu\,|C|$. Consequently
\[
 \begin{split}
 |\Delta A+\lambda A|+|\Delta B|+|\Delta D|+|\Delta E|
 +|\Delta L|+|\Delta C|&\le C_0\mathcal F,\\
 |\Delta T|+|\Delta A^2|+|\Delta(AB)|+|\Delta(BD)|
 &\le C_0\mathcal F .
 \end{split}
\]
In the first line the Laplacians of $A,B,D,E$ act on the
displayed components, so the frame corrections use only
$\omega,\operatorname{div}\omega$. For the second line
$(\nabla A)(\nabla A)$ gives $T$ plus terms containing $\omega$.
Derivatives of $B$ and $D$ are bounded by $C_0\mathcal F$.

We also have $|\Delta Q|\le C_0\mathcal F$.
To see this, commute one derivative past \eqref{eq:thirdD}
in covariant form. Terms with $Q,\nabla L,L,E$ have this
bound. Of the remaining products with two $D$ factors and one
shape, a single contraction of the two cubics gives the
Hilbert--Schmidt norm $|T|$. If a shape $M$ separates them,
the square of the norm is $\tr(TMTM)\le\|M\|_{\op}^2|T|^2$.
These estimates cover also the divergence of tangent curvature
by contracted Bianchi. Metric trace terms cost at most a
bounded multiple of $|Q|$ since $kn=q$. The entropy argument
of \eqref{eq:upper-two-mom} applied to
$\Delta\mathcal F\ge-C_0\mathcal F$ now proves the first
estimate of \eqref{eq:third-scales}.

Integration in \eqref{eq:third-beta} gives
$\int t=q-\lambda+O(s^2)$.
Pair \eqref{eq:thirdD} with $\mathcal D$ and integrate, using
$|AD|^2\le |A^2||T|$ and \eqref{eq:third-path}. Since
$|D|^2=2\lambda^2+O(\mathcal F)$, we get
\[
 2\lambda^2\int(2(q-\lambda)+t)=O(s^2).
\]
This gives the asserted estimate for $q-\lambda$.

For later use we record the curvature contractions explicitly.
For $M=A,B$ put
\[
 K^M_{jk}=\sum_{il} M_{il}Q^1_{ijkl},\qquad
 N^M_{jk}=\sum_{il}M_{il}Q^1_{iljk}.
\]
The following formula holds with $A$ as the differentiated
shape. It holds for $B$ and $Q^2$ as well upon interchanging
the differentiated shape and reversing the normal curvature.
In these formulas indices label tensor slots.
\[
 \begin{aligned}
 Q^1_{ijkl}-Q^1_{ijlk}
 &=\sum_{P=A,B,\sqrt k I}\big(
 P_{li}(PA)_{kj}-P_{ki}(PA)_{lj}
 +P_{lj}(PA)_{ki}-P_{kj}(PA)_{li}\big)+C_{lk}B_{ij},\\
 K^M_{jk}-N^M_{jk}
 &=|M|^2(MA)_{kj}
   -\sum_{P=A,B}\tr(MPA)P_{kj}
   -k\langle M,A\rangle\delta_{kj}+\mathcal E^M_{jk}.
 \end{aligned}
\]
Here the second line uses symmetry of the first three slots and
orthogonality of $A,B$. The omitted terms are the two products
with factors $P,M,P,A$ in a chain, the analogous metric terms,
and a contraction of $C$ with $MB$. In particular
\begin{equation}\label{eq:thirdK}
 |\mathcal E^M|\le C_0
 \left(k+\|M\|_{\op}\sum_{P=A,B}\|P\|_{\op}|PA|
                      + |C|\,|MB|\right).
\end{equation}
In particular, direct multiplication gives
\[
 \begin{aligned}
 K^A-N^A
 &=gA^2-\tr(A^3)A-\tr(A^2B)B-kgI\\
 &\quad+2BA^2B-(AB)^2-(BA)^2,\\
 \langle A,K^B-N^B\rangle
 &=(\beta-g)\tr(A^2B)+2\tr(AB^2 C).
 \end{aligned}
\]
We use the product of $C$ with $B^2$ only at the coarser scale
or after pairing with $A$.

We prove the remaining estimate in \eqref{eq:third-scales}
by contradiction. Assume
\begin{equation}\label{eq:third-bad}
 R+\|AB\|^2+\|BD\|^2=o(s^2).
\end{equation}
In particular $C=o(s)$ in $L^2$. The equation
$(d^*C)_k=V_k-W_k$ and
$|\nabla C|\le C_0(|BD|+\sqrt\mu\,|E|)$ give
$\|V-W\|=o(s)$ by the integrated Weitzenb\"ock identity for
two-forms. The frame orientation line is flat.

We will need the identities
\begin{equation}\label{eq:third-div}
 \operatorname{div}T=\lambda U+\varepsilon_1,\qquad
 \Delta U=-\lambda U+\varepsilon_2,\qquad
 \|\varepsilon_1\|+\|\varepsilon_2\|
 \le C_0(s^2+R^{1/4}s+\mu\|U\|).
\end{equation}
The estimates are valid even without \eqref{eq:third-bad}.
Here are the details. The flattening of $D$ has norm
$\sqrt{\|T\|_{\op}}$. This norm and $\|A\|_{\op}$ are both
$O(R^{1/4})$ in $L^4$. Differentiating
$|D|^2=g^2+\beta^2-q+2|C|^2-|E|^2$ gives
\[
 \tfrac12\nabla |D|^2=2\lambda U+O(\mathcal F^2),
\]
since $|\nabla C|+|\nabla E|\le C_0\mathcal F$.
Thus
\[
 \sum_{ijl}D_{ijl}Q^1_{ijkl}=2\lambda U_k
                  +O_{L^2}(s^2+R^{1/4}s).
\]
Indeed interchange $k,l$ in $Q^1$ by the formula above.
The two terms with a full contraction of $P$ against $D$
are bounded by $C_0(|A^2|+|AB|)|L|$.
The others cost at most
$C_0\sqrt{\|T\|_{\op}}(|A^2|+|AB|)$, besides metric terms
of size $O(k)$ and the normal term bounded by $|C||V|$.
The other term in the divergence of $T$ is
$(\Delta h)^1:D=-\lambda U+O_{L^2}(s^2+R^{1/4}s)$, by the
flattening bound for $D$ against $E_0^1$.
Frame terms containing $\omega E$ cost $O_{L^2}(s^2)$.

For $\Delta U$ apply the product rule to $L_{11}$. The two first
derivatives give twice the preceding contraction of $D$ with
$Q^1$. The frame terms cost $O_{L^2}(s^2)$.
In \eqref{eq:thirdD} the leading contribution to
$A:(\Delta\mathcal D)^1$ is $-2gU=-4\lambda U+O(\mathcal F^2)$,
since the crossed placements cost
$C_0(|A^2|+|AB|)|L|$. For clarity, in the path remainder
$A:\mathcal R^1$, an action on the free slot alone has cost
$O(\mu|U|)$ for $D$. If a shape acts on a paired slot, the
matrix contracted against $D$ contains $A^2$ or $AB$, up to
transpose, and one further shape. Its contribution is bounded
by $C_0\sqrt{\|T\|_{\op}}(|A^2|+|AB|)$. Terms with $E$
and a paired action cost $C_0(|A^2|+|AB|)|E|$.
The normal curvature term on the free slot with $E$ costs
$C_0|C||E|$. These are all the paths, as seen by differentiating
\eqref{eq:normsim} and using \eqref{eq:comm-general}. This proves
\eqref{eq:third-div}.

Under \eqref{eq:third-bad}, testing the first identity against
$U$ gives $\|U\|=o(s)$ since $\|\nabla U\|=O(s)$.
Consequently $\|t\|=o(s)$ by the mean estimate,
$\nabla t=-2U$ and Poincar\'e.

The mixed directions need a separate argument. We have
$\|\nabla^2 W\|=O(s)$ by the integrated one-form commutation
identity used in \eqref{eq:upper-two-L2}. Indeed
$\|\nabla W\|+\|\Delta W\|=O(s)$ as above and the curvature
actions on two slots are bounded, including the term
$k(\tr\nabla W)I$ since $kn=q$. The divergence of curvature
is bounded by the uniform derivative estimates.
Differentiation gives
\[
 \nabla_l W_k=\sum_{ij} A_{ij}Q^2_{ijkl}+o_{L^2}(s),
\]
since the crossed product with $E$ costs
$\sqrt{\|T\|_{\op}}|E|$ and the frame terms contain $\omega L$.
Interchange $i,l$ in this contraction, using the curvature
formula for $Q^2$ above and symmetry in the first three slots.
The error is $o_{L^2}(s)$. In fact contraction with $A$ leaves
products $AB$, traces $\tr(A^2B),\tr(AB^2)$, the normal
curvature, and bounded multiples of $k$ or $kI$, all small
by \eqref{eq:third-bad}. Thus
\[
 \nabla_l W_k=\sum_{ij} A_{ij}\nabla_i E_{ljk}+o_{L^2}(s)
\]
as the frame correction costs at most $\sqrt\mu\,|\omega||D|$.
Pair with $\nabla_l W_k$ and integrate by parts in $i$.
The terms are bounded by
$\sqrt\mu\,\|E\|\|\nabla^2 W\|+
 \|\omega\|_4\|E\|_4\|\nabla W\|$,
using $\operatorname{div} A=B\omega$.
It follows that $\|\nabla W\|=o(s)$.
Since $\|V-W\|=o(s)$ and their Laplacians are $O(s)$ in $L^2$,
we have $\|\nabla V\|=o(s)$ too. Yet
\[
 \Delta V=-2\lambda V+o_{L^2}(s).
\]
Indeed contract the first equation of \eqref{eq:thirdD} with
$B$. The sole leading placement is $-2\beta V$ by
\eqref{eq:third-path} and \eqref{eq:third-bad}. In $\Delta L_{21}$
the remaining terms contain $(q-\beta)V$, $E_0^2:D$,
$E:Q^1$ or frame corrections, all $o_{L^2}(s)$.
Testing gives $\|V\|+\|W\|=o(s)$.
We now have $\|L\|+\|\nabla L\|=o(s)$, the second estimate
by integration by parts. Hence $\|\omega\|+\|\nabla\omega\|=o(s)$.

Test the second equation of \eqref{eq:thirdD} against $E$ in its
normal component. By \eqref{eq:third-path} and
\eqref{eq:third-bad} the result is
$-\|Q^2\|^2=\lambda\|E\|^2+o(s^2)$,
since the derivative of the normal projection contributes at
most $C_0\|\omega\|\|Q\|$.
Thus $\|E\|+\|Q^2\|=o(s)$ and
$\|\Delta\mathcal D\|=o(s)$ by \eqref{eq:thirdD}.

To control $Q^1$, the old-slot contractions obey
\begin{equation}\label{eq:third-N}
 N^A_{jk}=\nabla_k U_j-T_{jk}+O(\mathcal F^2),\qquad
 N^B_{jk}=\nabla_k V_j+O(\mathcal F^2+
                        \sqrt{\|T\|_{\op}}|E|).
\end{equation}
Consequently $\|K^A\|+\|K^B\|=o(s)$ by
\eqref{eq:thirdK} and \eqref{eq:third-bad}.
In the commutation identity
\[
 (\Delta Q)^1=(\nabla\Delta\mathcal D)^1+
                        ([\Delta,\nabla]\mathcal D)^1
\]
the commutator is $\lambda Q^1+o_{L^2}(s)$.
Indeed the Ricci term gives the displayed multiple up to
$O((|q-\lambda|+\mu)|Q|)$. In a tangent curvature action
on the old slot $i$ the two terms are
\begin{equation}\label{eq:third-action}
 2\sum_{P=A,B,\sqrt k I}
   \left(\sum_{pr}P_{pi}P_{lr}Q^1_{rjkp}
             -P_{li}\sum_{pr}P_{pr}Q^1_{rjkp}\right)
\end{equation}
with the other two placements obtained cyclically.
The first term costs $O(\mu|Q|)$ and the second uses $K^A,K^B$
or $kI\otimes(\Delta h)^1$, with $|kI|=O(\sqrt k)=o(s)$.
The divergence of tangent curvature acting on $D$ costs at most
\[
 C_0\sqrt{\|T\|_{\op}}|\nabla\Theta|
 \le C_0\sqrt{\|T\|_{\op}}(|AD|+|E|).
\]
The term with $AD$ has $L^2$ norm at most $C_0\sqrt R$
by $|AD|\le\|A\|_{\op}|D|$ and the $L^4$ operator bounds.
Normal curvature terms contain $CQ^2$ or $(V-W)E$.
This proves the commutator estimate.
Pair with $Q^1$ as a projected normal tensor. The first term
integrates to $-\|(\Delta\mathcal D)^1\|^2+o(s^2)$, since
the divergence in the outer slot is the rough Laplacian
and the projection error contains $\omega Q$.
The left side is nonpositive up to $o(s^2)$ by integration
against the projection. Indeed $\|\nabla Q\|=O(s)$ by
$|\Delta Q|\le C_0\mathcal F$, so the derivative of the
projection costs at most $C_0\|\nabla Q\|\|\omega Q\|=O(s^3)$.
We conclude $\|Q^1\|=o(s)$, contradicting the definition of $s$.
This proves the inequality in \eqref{eq:third-scales}.
Finally $|AB|^2=\langle A^2,B^2\rangle$ and
$|BD|^2=\langle T,B^2\rangle$, with $|B^2|\le\sqrt\mu$,
which proves the little-oh assertion there.

\subsection{A test of the second derivative}

In what follows $\simeq$ between fields denotes an $L^2$
error $o(\sqrt R)$. Between integrated quadratic expressions
it denotes a scalar error $o(R)$. In particular products of
two quantities bounded in $L^4$ by $C_0s$ are negligible as
fields. A factor of size $O(R^{1/4})$ in $L^4$ also suffices
when the other is $O(s)$. We will keep all terms at scale
$\sqrt R$ involving $T$ or $A^2$.

Put $H_{jk}=\nabla_k U_j$. Equations \eqref{eq:third-div}
give
\begin{equation}\label{eq:third-U}
 \|U\|+\|H\|=O(\sqrt R),\qquad
 \operatorname{div}T\simeq\lambda U,\quad
 \Delta U\simeq-\lambda U,\qquad
 \int\langle T,H\rangle\simeq-\lambda\int|U|^2 .
\end{equation}
Indeed testing the second equation of \eqref{eq:third-div}
gives $\|H\|\le C_0\|U\|+o(\sqrt R)$. Test the first against
$U$, absorb $C_0\mu\|U\|^2$ and use $\|T\|\le\sqrt R$.
The estimates and the last identity follow.

The product rule yields
\begin{equation}\label{eq:third-T}
 \nabla T\simeq0,\quad\Delta T\simeq0,\qquad
 \Delta A^2\simeq -2\lambda A^2+2T .
\end{equation}
For $T$, a contraction of $D$ with $\nabla D$ or $\Delta D$
uses its flattening norm, and $|\nabla D|^2\le C_0\mathcal F^2$.
For $A^2$ use the operator norm of $A$ against
$\Delta A+\lambda A$ and bound the frame terms in the first
derivatives by $C_0(|\omega||BD|+|\omega|^2)$.

Write $a=\tr A^3$, $b=\tr(A^2B)$ and put
$J_A=\langle A,T\rangle$, $J_B=\langle B,T\rangle$.
We have
\begin{equation}\label{eq:third-traces}
 J_A\simeq0,\qquad a\simeq0,\qquad
 \int b J_B\simeq\lambda\int b^2 .
\end{equation}
In detail $\nabla J_A\simeq0$ using $\nabla T\simeq0$,
the uniform $O(\sqrt\mu)$ flattening bound for $D$ against
$T$, and $|\omega|=O(\sqrt\mu)$. Also
$\Delta J_A\simeq-\lambda J_A$ by \eqref{eq:third-T}.
Here and below products of $T$ or $A^2$ with an error
$O(\mathcal F)$ cost $O_{L^2}(s^2)$.
Testing against $J_A$ gives the first estimate.
Similarly $\nabla a\simeq0$ and
$\Delta a\simeq-3\lambda a+6J_A$, by differentiating the trace
and using \eqref{eq:third-T}. This gives the second estimate.
For $b$, the derivative containing $D$ costs at most
$2\sqrt{\|T\|_{\op}}|AB|$, so $\nabla b\simeq0$.
In $\Delta b$, the cross product of the derivatives of
$A^2$ and $B$ costs at most
$C_0\|A\|_{\op}|\nabla A||\nabla B|$.
Thus $\Delta b\simeq-2\lambda b+2J_B$ and integration against
$b$ finishes \eqref{eq:third-traces}.

Our main test is
\begin{equation}\label{eq:third-main}
 \int |T|^2\simeq
 \lambda\left(4\lambda^2 k+\int b^2+\int |U|^2\right).
\end{equation}
It retains the contribution of the small shape even if that
shape has a large fourth power sum. We give both evaluations of
\[
 \mathcal I=\int\sum_{ijkl} A_{ij}T_{kl}(\Delta Q)^1_{ijkl}.
\]
For the first, transfer the rough Laplacian to
$e_1\otimes A\otimes T$. By \eqref{eq:third-N},
\begin{equation}\label{eq:third-first}
 \mathcal I\simeq -\lambda\int\langle T,H-T\rangle .
\end{equation}
Indeed errors from the frame and from $\Delta A+\lambda A$
cost $O(\|\mathcal F\|_4^2\|T\|)=o(R)$.
The term with $\Delta T$ pairs with $N^A\simeq H-T$.
In the crossed derivative of $A,T$ contract $D$ with
$Q^1$ over the two matrix slots first. Its $L^2$ cost
is $O(R^{1/4}s)=o(\sqrt R)$, to be paired with $\nabla T$.
The analogous corrections with $\omega$ are smaller.

For the second evaluation commute $\Delta$ past $\nabla$ on
$\mathcal D$. Integration of the differentiated Laplacian gives
\[
 \int\langle A\otimes T,(\nabla\Delta\mathcal D)^1\rangle
 \simeq -\int\langle\operatorname{div}T,
                            A:(\Delta\mathcal D)^1\rangle
 \simeq -4\lambda\int\langle T,H\rangle .
\]
The first-slot derivative of $A$ here gives a contraction
of $D$ against $T$ over one slot, bounded by
$\sqrt{\|T\|_{\op}}|T|$. Pair it with $\Delta\mathcal D$ by
H\"older with exponents $4,2,4$.
The frame errors contain $\omega T\Delta\mathcal D$.
For the second equivalence use the calculation in
\eqref{eq:third-div}, which gives
$A:(\Delta\mathcal D)^1\simeq-4\lambda U$.

The Ricci term of the commutator gives
$\lambda\int\langle T,H-T\rangle$ up to $o(R)$, because it
acts on the last slot and $N^A\simeq H-T$.
The normal curvature terms still cost $O_{L^2}(s^2)$ before
testing. In the divergence of tangent curvature acting on
slot $k$, contraction with $A$ gives $U$ and
$|\nabla\Theta|=O(\sqrt\mu)$. On either other slot the
contraction with $A$ costs at most
$C_0\|A\|_{\op}\sqrt{\|T\|_{\op}}|\nabla\Theta|$
by flattening $D$ with the free slot in the columns.
Thus these three terms cost $o(R)$ after testing.

It remains to evaluate \eqref{eq:third-action}. Its first term
is negligible in all three placements. On slots $i,j$ the
contraction with $A$ next to $P$ gives $A^2$ or $AB$, to be
multiplied by $Q^1$. On slot $k$ use the two operator norms
of $P$ against $N^A$. The same bounds handle the metric part
of this first term. In the second term the $i,j$ placements
again use $A^2$ or $AB$ against $K^P$, with $|K^P|\le |Q|$
for $P=A,B$. For $P=\sqrt k I$ the two placements give
$O(k)$ after contraction with $A$, hence $o(R)$ after testing.
In the $k$ placement the metric part contributes
\[
 -2k\int\tr T\,\langle A,(\Delta h)^1\rangle
 \simeq 4\lambda^2 k\int\tr T ,
\]
as $\tr T=|D|^2=2\lambda^2+O(\mathcal F)$.

The remaining two terms are
\[
 -2\int\big(J_A\langle A,K^A\rangle+J_B\langle A,K^B\rangle\big)
 \simeq 2\lambda\int bJ_B .
\]
For the first, $\|K^A\|=O(\sqrt R)$ follows from
\eqref{eq:third-N}, \eqref{eq:third-U} and the formula for $K^A$.
In its error term the chain containing $A,B,B,A$ costs at most
$|AB|^2$ or $\|A\|_{\op}|AB|\,\|B\|_{\op}$, and the normal term
costs $|C||AB|$. For the second we have
\[
 \langle A,K^B\rangle\simeq
   \sum_{jk} A_{jk}\nabla_k V_j +(\beta-g)b
 \simeq \sum_{jk} A_{jk}\nabla_k V_j-\lambda b .
\]
In fact the $\tr(AB^2)B$ term disappears by orthogonality.
After pairing with $A$, chains with $B$ on both outside
slots are bounded by $C_0(|AB|^2+|A^2||AB|)$, and the normal
term by $|C||BA|\,\|B\|_{\op}$.
Finally $\|\nabla J_B\|=o(\sqrt R)$ by \eqref{eq:third-T} and
$|\nabla B|\le C_0\mathcal F$. Integrating the derivative
of $V$ by parts against $J_B A$ costs at most
\[
 \|\nabla J_B\|\|AV\|
  +\|J_B\|\|\omega\|_4\|V\|_4=o(R).
\]

Combining these contributions gives
\[
 \mathcal I\simeq
 -4\lambda\int\langle T,H\rangle+
 \lambda\int\langle T,H-T\rangle+
 4\lambda^2 k\int\tr T+2\lambda\int bJ_B .
\]
Comparison with \eqref{eq:third-first}, using
\eqref{eq:third-U} and \eqref{eq:third-traces}, proves
\eqref{eq:third-main}.

\subsection{The cubic obstruction}

Put
\[
 r=\int |T|^2,\qquad d=\int|A^2|^2,\qquad
 I_1=\int\tr(A^2T),\qquad
 I_2=\int\sum_k\tr(A D_k A D_k),
\]
where $D_k$ is the symmetric matrix with entries $D_{ijk}$.
Testing \eqref{eq:third-T} against $T$ yields
$I_1\simeq r/\lambda$.
Two further identities are
\begin{equation}\label{eq:third-last}
 2\lambda d\simeq 4I_1+2I_2,\qquad
 0\simeq 2I_2-\int |U|^2-I_1+2\lambda d-\int b^2-4\lambda^2 k .
\end{equation}
For the first integrate the Laplacian of $\tr A^4$.
The terms with two first derivatives give $8I_1+4I_2$ up
to $o(R)$. In fact replacing $\nabla A$ by $D$ costs
$o(\sqrt R)$ in the products $A\nabla A$ and $(\nabla A)A$
since $\|\omega\,AB\|=O(s^2)$, whereas $\|AD\|=O(\sqrt R)$.
The error from $\Delta A+\lambda A$ against $A^3$ is at most
$C_0\|\mathcal F\|_4\|\|A\|_{\op}\|_4\|A^2\|=o(R)$.

For the second use the one-form $P_k=\sum_{ij}(A^2)_{ij}D_{ijk}$.
Then $\int\langle A,\nabla P\rangle\simeq0$ because
$\operatorname{div}A=B\omega$ and the resulting integral costs
at most $\|\omega\|_4\|BD\|_4\|A^2\|$.
The derivative on $A^2$ gives $2I_2$ up to $o(R)$, using
$\|\omega\,AB\|=O(s^2)$ against $AD$. The derivative on $D$
gives $\int\langle A^2,K^A\rangle$ up to $o(R)$.
By \eqref{eq:thirdK} and \eqref{eq:third-N},
\[
 K^A\simeq H-T+2\lambda A^2-bB-2\lambda k I .
\]
Use $\int\langle A^2,H\rangle\simeq-\int |U|^2$ since
$\operatorname{div}(A^2)=U+O(|\omega||AB|)$.
This proves \eqref{eq:third-last}.

By \eqref{eq:third-main},
$\int(|U|^2+b^2)+4\lambda^2 k\simeq r/\lambda\simeq I_1$.
Consequently \eqref{eq:third-last} gives
\[
 2I_2\simeq-I_1,\qquad d\simeq\frac{3r}{2\lambda^2}.
\]
In particular $R=d+r=O(r)$.
The symmetric cubic
\[
 X_{ijk}=\sum_p(A_{ip}D_{pjk}+A_{jp}D_{ipk}+A_{kp}D_{ijp})
\]
satisfies $\|X\|^2=3I_1+6I_2=o(R)$, whereas
\[
 \nabla X\simeq\mathcal S(D),\qquad
 \|\Delta X\|=O(\sqrt R).
\]
Indeed $\nabla A=D+\omega B$ gives the three terms of
$\mathcal S(D)$, with errors bounded by $C_0|\omega||BD|$.
When the derivative falls on $D$ use
$\|A\|_{\op}|\nabla D|$. In the Laplacian the leading
$-\lambda X$ is small. The other terms cost at most
\[
 C_0\big((\sqrt{\|T\|_{\op}}+\|A\|_{\op})\mathcal F+
                      \mathcal F^2\big)
\]
pointwise, since a contraction of $D$ against $\Delta A+\lambda A$
or against $\nabla D$ uses a proper flattening.
Integration by parts gives $\|\nabla X\|^2=o(R)$.
Theorem~\ref{thm:cubic-algebra} now gives $r=o(R)$, a
contradiction.
\end{proof}

\section{Excluding the next smaller essential codimension}
\label{sec:one-short}

\begin{theorem}\label{thm:one-short}
For each integer $a\ge3$ there is a number $c_a>0$ with the
following property. A complete connected minimal immersion into
a unit sphere with constant $S$, $|S/n-a|\le c_a$ and essential
codimension $a-1$ satisfies
\[
 \mu\ge c_a/\sqrt n .
\]
In particular this codimension is excluded near each fixed integer $a\ge3$
in sufficiently large dimension under
$\operatorname{Ric}\ge(n-1-K)g$ for fixed $K$.
\end{theorem}

\begin{proof}
Assume $\mu\sqrt n\to0$ and $S/n\to a$. Write $p=a-1$,
$\lambda=1/a$, and work in the smallest ambient sphere.
As before the manifold is compact, $k=1/S$, and
$q=n/S=\lambda+O_a(\mu)$. Constants may depend on $a$.
We separate the largest eigenvalue of the normal Gram matrix
uniformly and then use the second scale of
Section~\ref{sec:third-two}.

\subsection{A single large normal direction}

Let $F=A_1$ and $f=\tr F$. We claim
\begin{equation}\label{eq:oneshortF}
 \tr A_j=O(\mu)\quad(2\le j\le a-1),\qquad
 \tr(\wedge^2 F)=O(\mu),\qquad G+F\ge c I
\end{equation}
for a fixed $c>0$. The rank in \eqref{eq:Bsplit} equals $p$,
so the last eigenvalue is bounded below. Use the weighted
volume argument of that proof. Start with a singleton of weight
at least three, or a pair both of weight two. In either case
weight minus cardinality is at least two. While the weight is at
most $a$ the cardinality is therefore less than $p$. Adjoining
one vector controls the sum of the original volumes by a
constant times the sum of extended volumes, by the lower
eigenvalue bound and the bounded multiplicities of the extensions.
After at most $p$ steps every term has weight from $a+1$ to
$2a$, so the sum is $O(\mu)$ by \eqref{eq:detcoefflimit}.
This proves the first two assertions, and the third follows by
removing the higher terms in $B_\varepsilon$.

Since $f=\tr G^2-q+J\ge 1/p-\lambda+o(1)$, the top eigenline
of $F$ is separated. Denote a local unit section of it by $e$,
write $\Pi=I-ee^\top$, and set
\[
 G=\begin{pmatrix}\rho&z^\top\\z&H\end{pmatrix}
 \quad\text{on }\mathbb R e\oplus e^\perp.
\]
Thus $F=f ee^\top+O(\mu)$ and $H\ge c'I$.
We use the uniform limiting polynomial identity
\begin{equation}\label{eq:oneshortpoly}
 \det(I+wG+\tfrac12 w^2 f ee^\top)=(1+\lambda w)^a+o(1)
\end{equation}
coefficientwise. Indeed the determinant on the left has degree
at most $p+1=a$. Up to that degree its divided-power coefficients
differ from $T_j$ by $O(\mu)$ by \eqref{eq:oneshortF}.
The recurrence for $T_j$ reads
\[
 \tfrac12\Delta T_j=T_{j+1}+(jq-1)T_j+O(\mu)
\]
uniformly for fixed $j$ here. Starting at $T_1=1$, suppose
$T_j$ tends uniformly to a constant $t_j$. As $\Delta T_{j+1}$
is uniformly bounded by the same recurrence, integrating against
heat for time $u\in(0,1)$ gives
\[
 T_{j+1}=(1-j\lambda)t_j+O(u)+o(1)/u
\]
uniformly. First take the sequence limit and then $u\downarrow0$.
This proves \eqref{eq:oneshortpoly}. For the highest coefficient
we have the stronger estimate from the proof of
\eqref{eq:detcoefflimit},
\begin{equation}\label{eq:oneshorttop}
 \tfrac12 f\det H=\lambda^a+O(\mu).
\end{equation}

At any subsequential matrix limit the largest eigenvalue $b$
of $H$ is at most $\lambda$. Otherwise take $w=-1/b$ in
\eqref{eq:oneshortpoly}. The lower principal block is positive
semidefinite and singular, so the determinant is nonpositive by
expansion along the first row and column, whereas the right
side is positive. Hence $\rho\ge2\lambda-o(1)$ uniformly and
the second eigenvalue of $G$ is at most $\lambda+o(1)$ by
interlacing.

We next prove
\begin{equation}\label{eq:oneshortmean}
 \int(|H-\lambda I|^2+|z|^2)=O(\mu).
\end{equation}
The normal jet equations give
\[
 \begin{aligned}
 \tfrac12\Delta G&=qG-G^2+F+O(\mu),\\
 \Delta F&=4qF-GF-FG+O(\mu),\qquad
 |\nabla G|+|\nabla F|=O(\sqrt\mu).
 \end{aligned}
\]
Here we used \eqref{eq:localE}, \eqref{eq:localgrad} and
\eqref{eq:oneshortF}. Differentiating the top eigenvector
equation of $F$ gives $|\nabla e|=O(\sqrt\mu)$ and
$\Pi\Delta e=-z+O(\mu)$, since
$\Pi(\Delta F)e=-f z+O(\mu)$ and the gap on $e^\perp$ is
$fI+O(\mu)$. Thus with the projected connection
\[
 \tfrac12\Delta H=qH-H^2+O(\mu).
\]
In fact the two terms from $\Delta\Pi$ in $\Delta(\Pi G\Pi)$
add $2zz^\top+O(\mu)$ on $e^\perp$, cancelling the contribution
from $-2G^2$. Changing to the projected derivative costs
$O(|\nabla\Pi|^2)$ after compression.
Test against $H-qI$ and use $|\nabla H|=O(\sqrt\mu)$ and
$H\ge c'I$ to obtain the first bound in \eqref{eq:oneshortmean}.
For the second put $Z=H-\lambda I$. Since
$\rho=2\lambda-\tr Z$, both $2\lambda^a/\det H$ and
$\rho^2+\tr H^2-q$ equal
$2\lambda^2-2\lambda\tr Z+O(|Z|^2+\mu)$.
Subtract the trace identity
$f=\rho^2+\tr H^2+2|z|^2-q+J$ from
\eqref{eq:oneshorttop} after dividing by $\det H/2$.
This proves \eqref{eq:oneshortmean}.

\subsection{The projected cubic}

On a double cover if necessary choose a unit top eigenvector
$\xi$ of $G$ with eigenvalue $g$. In its orthogonal complement
use the induced connection and write $M=G|_{\xi^\perp}$.
Write $A,D$ for the components of $h,\mathcal D$ on $\xi$
and $B=(B_b)$, $E=(E_b)$ for the complementary parts.
The uniform separation and \eqref{eq:oneshortmean} imply
\[
 \int\big((g-2\lambda)^2+|M-\lambda I|^2+|E|^2\big)=O(\mu).
\]
Indeed the projection of $\xi$ onto $e^\perp$ has norm
$O(|z|)$ by the block eigenvector equation. Use
$F=f ee^\top+O(\mu)$ for the last term.

We spell out the estimates allowing use of the preceding
test of the second derivative. For every fixed finite $r\ge2$,
\begin{equation}\label{eq:oneshortLp}
 \|g-2\lambda\|_r+\|M-\lambda I\|_r+\|E\|_r=O_r(\sqrt\mu).
\end{equation}
In fact $|\nabla \xi|=O(\sqrt\mu)$ by the gap, and the
orthogonal component of $\Delta\xi$ is
$O(|E|+\mu)$ by the off-diagonal entry of $\Delta G$.
The component along $\xi$ is $-|\nabla\xi|^2$.
The equations for $G,\mathcal D$ therefore bound the three
Laplacians in \eqref{eq:oneshortLp} by a constant times
\[
 \sqrt\mu+|g-2\lambda|+|M-\lambda I|+|E|.
\]
For the projected derivatives these formulas follow by applying
the product rule to the spectral projections, using
$|Q|^2=\tr A_2=O(\mu)$.
Apply the entropy argument of \eqref{eq:upper-two-mom} to
the square root of the sum of their squared norms and $\mu$.
This proves \eqref{eq:oneshortLp}. All proper flattenings of
$h,\mathcal D$ have operator norm $O(\sqrt\mu)$.
Consequently in the notation of Section~\ref{sec:third-two},
with complementary indices summed, we have
\[
 \begin{gathered}
 |T|+|A^2|+|AB|+|BD|+|Q|+|L|+|\nabla\xi|=O(\sqrt\mu),\\
 \|\Delta A+\lambda A\|_r+\|\Delta D\|_r+
 \|\nabla B\|_r+\|\Delta B\|_r+\|\nabla D\|_r=O_r(\sqrt\mu).
 \end{gathered}
\]
Here $|BD|$ uses one tangent slot and $B$ may have several
components. Each path in the remainder of \eqref{eq:thirdD}
costs $O(\mu)$ by the two shape operator bounds. The same
bound holds for $E_0$ in the Simons equation.

Keep $U=A:D$, $T=D^\top D$, $R=\int(|T|^2+|A^2|^2)$.
Use $H_U=\nabla U$ to distinguish this derivative from the block
$H$ above. The key scale comparison follows from
\[
 \|T\|_2\ge n^{-1/2}\int\tr T
   = n^{-1/2}\int |D|^2=(2\lambda^2+o(1))/\sqrt n.
\]
Thus $\mu=o(\|T\|_2)$, in particular $\mu=o(\sqrt R)$.
Thus every product of two $O_{L^4}(\sqrt\mu)$ factors is
negligible at the field scale of \eqref{eq:third-U}.
We give the changes in the argument to account for the
additional normal indices.

First, $|D|^2=g^2+\tr M^2-q+J-|E|^2$ yields
$\frac12\nabla |D|^2=2\lambda U+O_{L^2}(\mu)$, since
$\tr\nabla M=-2U$ and $|\nabla J|=O(\mu)$.
The curvature formula preceding \eqref{eq:thirdK} uses
$P=A,B_b,\sqrt k I$ summed over all complementary indices,
and its normal term is $\sum_b[A,B_b]_{lk}(B_b)_{ij}$.
Contracting with $D_{ijl}$, all interchange errors are
$O_{L^2}(\mu)$ as in \eqref{eq:third-div}. In the contraction
of \eqref{eq:thirdD} with $A$ the leading term is
$-2gU=-4\lambda U+O_{L^2}(\mu)$, since every $B_b$ is orthogonal
to $A$. Thus \eqref{eq:third-div} holds with errors
$O_{L^2}(\mu)$, which gives \eqref{eq:third-U} with $H_U$ in
place of $H$. The differentiated products giving
\eqref{eq:third-T} have errors $O_{L^2}(\mu)$ for the same
reason. In \eqref{eq:third-traces} write
\[
 b=(\tr(A^2B_j))_j,\qquad J_B=(\langle B_j,T\rangle)_j.
\]
The derivative estimates hold in the projected connection,
and the last identity becomes
$\int b\cdot J_B\simeq\lambda\int |b|^2$.

In the curvature contractions of \eqref{eq:third-action},
write $V_j=B_j:D$. Formula \eqref{eq:thirdK} and its preceding
identity now give
\[
 \begin{aligned}
 K^A&\simeq H_U-T+2\lambda A^2-\sum_j b_j B_j-2\lambda k I,\\
 \langle A,K^{B_j}\rangle
    &\simeq\langle A,\nabla V_j\rangle+(Mb)_j-g b_j
      \simeq\langle A,\nabla V_j\rangle-\lambda b_j .
 \end{aligned}
\]
Indeed the first term $|M|^2(MA)_{kj}$ in the old formula
for a single test matrix is now the corresponding row sum
of the Gram matrix acting on the products $B_i A$ for a
test $B_j$. Every chain of four shapes and every product of
a commutator with two shapes costs $O(\mu)$ in norm.
The errors in \eqref{eq:third-N} have the same bound in
$L^2$. In particular no diagonal frame in the complementary
bundle is required.

The two evaluations of $\mathcal I$ now apply with these
contractions and with $e_1=\xi$. More explicitly, terms
containing $\Delta\xi$, $\nabla\xi$, $\Delta A+\lambda A$
or a normal curvature action are bounded by
$O(\mu)\|T\|=o(R)$ after pairing the second small factor with
them. For example a term containing $\nabla\xi,\nabla T,Q$
is bounded by $C_a\mu\|\nabla T\|_2= o(\mu\sqrt R)$,
using \eqref{eq:third-T}. The two crossed derivatives of $A,T$ cost at most
$O(\mu)\|\nabla T\|$ after contracting $D$ with $Q^1$ as in
\eqref{eq:third-first}. The complementary derivative term
$\sum_j\int (J_B)_j\langle A,\nabla V_j\rangle$
has bound
\[
 \|\nabla J_B\|\,\|AV\|+
 C_0\|J_B\|\,\|\nabla\xi\|_4\|V\|_4=o(R)
\]
by integration in the projected connection. Hence
\[
 \int |T|^2\simeq
 \lambda\left(4\lambda^2 k+\int |b|^2+\int |U|^2\right).
\]
In the two identities of \eqref{eq:third-last} the only
change is to replace $b^2$ by $|b|^2$, since
$\langle A^2,\sum_j b_jB_j\rangle=|b|^2$.
For instance $\operatorname{div} A=\sum_j B_j(\nabla\xi)_j$,
so its pairing with the one-form $A^2:D$ costs at most
$\|\nabla\xi\|_4\|BD\|_4\|A^2\|=o(R)$.
It follows as there that $R=O(\int |T|^2)$ and the same
cubic $X$ has $\|X\|^2=o(R)$,
$\nabla X\simeq\mathcal S(D)$ and $\|\Delta X\|=O(\sqrt R)$.
Integration and Theorem~\ref{thm:cubic-algebra} give the
contradiction. The assertion for fixed $K$ follows from
$\mu\le K/S$.
\end{proof}

\section{Two large principal curvatures on every fixed ball}
\label{sec:local-second}

Write $\sigma_1(h)\ge\sigma_2(h)\ge\cdots$ for the singular
values of $h=A/\sqrt S$. We retain the scaled identities of
Section~2 without imposing its stable rank assumption. The
second singular value satisfies a local lower bound. Here a
ball has its radius measured \emph{before} scaling the metric.
The constants are uniform over all dimensions and all centers.

\begin{theorem}\label{thm:local-second}
For every $r>0$ there are $\epsilon_r,c_r>0$ such that if
$M^n\to\mathbb S^{n+1}$ is a complete connected minimal
immersion with constant $n<S\le(2+\epsilon_r)n$, then
\[
 \sup_{B_g(p,r)}\sigma_2(A/\sqrt S)\ge c_r
 \qquad\text{for every }p\in M .
\]
\end{theorem}

\begin{proof}
Suppose we have a sequence of balls with $\epsilon_r\to0$
and $\sup_{B_g(p,r)}\sigma_2(h)\to0$. By
Theorem~\ref{thm:main}(i), $\sigma_1(h)^2\ge c_0>0$.
Thus $n\to\infty$ by minimality. We have
$1/3\le t\le1/2+o(1)$ by \cite{CLWY}.
All differential operators and norms below use $Sg$.
We repeatedly shrink the radius by fixed factors, keeping the
same center. Every $o(1)$ is uniform on the indicated ball,
and tensor errors use Hilbert--Schmidt norms unless specified.

\subsection{A local derivative estimate}

We use the bounds for fixed derivatives and their Laplacians in
\eqref{eq:normaluniform}, extended to complete immersions in the
proof of local quantization. A tensor $B$ below has uniformly
bounded derivatives through order two and uniformly bounded
$\Delta B$, $\Delta\nabla B$. If $|B|=o(1)$, then
$|\nabla B|=o(1)$ on the concentric half ball. The same holds
with one designated slot contracted with a unit vector $e$,
provided the smallness assumption is uniform over $e$.

Here are details for the latter assertion. Write
$H=|B(e)|^2$, $J=|(\nabla B)(e)|^2$ and suppose $H\le\eta^2$
with $\eta\downarrow0$. On the ball of scaled radius
$R=r'\sqrt S$ take $\theta=1-\operatorname{dist}(p,\cdot)^2/R^2$.
Then $|\nabla\theta|\le C$ and $\Delta\theta\ge-C_{r'}$ by
Laplacian comparison since $\operatorname{Ric}\ge-g_{\rm scaled}$,
$n\le S$. At a maximum of $H+\eta\theta^2J$ over points and
unit vectors, extend $e$ by radial parallel transport so
$\nabla e=\Delta e=0$ at that point. At a cut point use a
lower supporting cutoff by moving the distance origin a small
amount along a minimizing geodesic. At an interior maximum,
\[
 0\ge\Delta(H+\eta\theta^2J)\ge 2J-C_{r'}\eta
\]
since $|\nabla J|$ is bounded there and $\Delta J$ is bounded
below. Thus the maximum is $O_{r'}(\eta^2)$, also true at a
boundary maximum. This proves the assertion. The same cutoff
shows that $|f|=o(1)$ and $\Delta f\ge c>0$ on such a ball
are incompatible, by maximizing $f+\delta\theta$ with a small
fixed $\delta>0$.

\subsection{Motion of the largest principal direction}

Choose the normal so the unique large eigenvalue $\lambda$
is positive. Let $\xi$ be a local unit eigenvector, write
$\Pi=I-\xi\otimes\xi$, and set
\[
 F=h-\lambda\xi\otimes\xi,\qquad x=\lambda^2,\quad y=1-x.
\]
We have $\|F\|_{\op}=o(1)$, $|F|^2=y$. All fields obtained by
these spectral projections have the derivative bounds used
above. Indeed, the top spectral projection is a contour integral
of $(zI-h)^{-1}$ on a fixed contour in the spectral gap. Each
positive derivative has at least one differentiated $h$, and
the undifferentiated resolvents act with bounded operator norm.
For Laplacians use the product rule with $\Delta h$ and
$\Delta\nabla h$ bounded. Locally the derivatives of $\xi$
follow by differentiating $\xi\otimes\xi$ and $|\xi|^2=1$.
Signs of $\xi$ do not affect the maxima used in the proof.

Take index $1$ along $\xi$ and let $i,j>1$ denote transverse
indices. Define
\[
 a=D_{111},\qquad v=\Pi\nabla\lambda,\qquad
 W_{ij}=D_{1ij},\qquad w=|W|^2 .
\]
The preceding derivative estimate gives
$\sup_{|e|=1}|(\nabla F)(e,\cdot,\cdot)|=o(1)$.
On the two transverse slots $\nabla F=D$.
Thus $\|W\|_{\op}=o(1)$ and
\[
 \lambda v_i=-\sum_{j,k>1}F_{jk}D_{jki}
 \quad\Longrightarrow\quad |v|=o(1).
\]
Here we used $h:D=0$ and full symmetry of $D$ to place the
free slot first. A further application gives $|\nabla v|=o(1)$.
Differentiating $h\xi=\lambda\xi$ gives
\[
 \langle\nabla_l\xi,e_i\rangle=\frac{D_{1il}}{\lambda-\lambda_i},
 \qquad \|\nabla\xi\|_{\op}=o(1),\quad
 |\nabla\xi|^2=w/x+o(1),\quad h:\nabla\xi=-a+o(1).
\]
The last identity uses $F:W=-\lambda a$.

We now use the scalar divergence in (4).
Since $P=x\nabla\lambda+F^2:D$, both the last term and its
gradient are $o(1)$, by $|F^2|\le\|F\|_{\op}$ and
$|\nabla F^2|\le 2\|F\|_{\op}|\nabla F|$. Consequently
\[
 h:\nabla P=x(\lambda\,\xi a+a^2)+o(1).
\]
On the other hand $A_1-2B=x(w-a^2)+o(1)$ and
$d-b^2=x^2y+o(1)$. Equations (4) and (2) give, respectively,
\begin{align}
 \lambda\,\xi a &=xy-w+o(1),\label{eq:spike-xia}\\
 0\le|U|^2&=t(2t-1)+3x(w-a^2)-\tfrac32x^2y+o(1).
 \label{eq:spike-U}
\end{align}
At this stage the six placements of two transverse indices and
two indices $1$ already account for at least $\tfrac32 x^2 y+o(1)$
of $|U|^2$. In fact $\nabla\lambda=a\xi+v$ gives
$\lambda_{;ij}=(a/\lambda)W_{ij}+o(1)$. Differentiating the
simple eigenvalue twice and using $\|W\|_{\op}=o(1)$ gives
\[
 Q_{11ij}=\lambda_{;ij}
 -2\sum_{k>1}D_{1ki}D_{1kj}/(\lambda-\lambda_k)
 =(a/\lambda)W_{ij}+o(1).
\]
By Ricci commutation $Q_{ij11}=Q_{11ij}-xF_{ij}+o(1)$,
where the constant-curvature term is $O(\sqrt n/S)$. Thus
$U_{11ij}=(a/\lambda)W_{ij}-xF_{ij}/2+o(1)$ and $F:W=-\lambda a$
gives
\[
 |U|^2\ge 6\left(\frac{a^2}{x}w+xa^2+\frac{x^2 y}4\right)+o(1).
\]
In particular \eqref{eq:spike-U} implies
$w\ge xy+a^2+o(1)$, so $\lambda\,\xi a\le-a^2+o(1)$.
Along an oriented integral curve of $\xi$, $a$ remains bounded.
Such a curve starting on a half ball can be followed in both
directions for times tending uniformly to infinity since $R\to\infty$.
Comparison with $a'\le-a^2/2$ whenever $|a|$ exceeds any fixed
positive threshold forces $a=o(1)$ on the half ball. The
derivative estimate then gives $|\nabla a|=o(1)$. Therefore
\[
 w=xy+o(1),\qquad t=\tfrac12+o(1),\qquad
 3xy\le\tfrac12+o(1)
\]
by \eqref{eq:spike-xia}, \eqref{eq:spike-U} and $|D|^2=t$.
The eigenvalue Laplacian gives
\[
 \tfrac12\Delta x=-tx+2w+o(1)=x(3/2-2x)+o(1),
 \qquad |\nabla x|=o(1).
\]

\subsection{The second derivative in the large direction}

Since $a=o(1)$ we now have $Q_{11ij}=o(1)$,
$Q_{ij11}=-xF_{ij}+o(1)$ and $U_{11ij}=-xF_{ij}/2+o(1)$. These six placements account
for $\tfrac32 x^2y+o(1)$ of $|U|^2$, its entire value by
\eqref{eq:spike-U}. All other blocks of $U$ are $o(1)$.
The same is true of $Q$ outside the six placements since on
transverse indices the commutator has norm bounded by
$C(|F^2||F|+\sqrt n/S)$, and the commutator on an odd number
of indices $1$ vanishes.

Set $K=D(\xi,\cdot,\cdot)$. Then $|K|^2=w+o(1)=xy+o(1)$.
In $\nabla K=Q(\xi,\cdot,\cdot,\cdot)+D(\nabla\xi,\cdot,\cdot)$
the second term is $o(1)$ by $\|\nabla\xi\|_{\op}=o(1)$.
Hence $|\nabla K|^2=x^2 y+o(1)$. Projecting to two transverse slots
in
\[
 \Delta K=(\Delta D)(\xi,\cdot,\cdot)+D(\Delta\xi,\cdot,\cdot)
       +2\sum_l(\nabla_lD)(\nabla_l\xi,\cdot,\cdot)
\]
gives $-xW-(w/x)W+o(1)=-W+o(1)$.
Indeed \eqref{eq:deltaD} gives the first term, the transverse
part of $\Delta\xi$ contracts with the all-transverse $D$ of
small one-slot operator norm, and the last sum uses the
all-transverse $Q$ and $Q_{ijk1}$, both $o(1)$.
It follows that
\[
 \tfrac12\Delta |K|^2=x^2y-xy+o(1)=-xy^2+o(1),
 \qquad
 \tfrac12\Delta(xy)=x(1-2x)(3/2-2x)+o(1).
\]
Since $x\ge c_0$ and $3x(1-x)\le1/2+o(1)$, the second right
hand side is bounded below by a positive constant. This
contradicts the cutoff test for $f=xy-|K|^2$.
\end{proof}

\section{A lower bound for the mass outside any two directions}
\label{sec:top-two}

The preceding estimate guarantees two large principal curvatures
on each ball. The next one prevents two directions from carrying
all of the squared norm at the same points. Set
\[
 \mathcal P_2=\sigma_2(h)^2(1-\sigma_1(h)^2-\sigma_2(h)^2),\qquad
 z=\sum_{i<j}\lambda_i^4\lambda_j^4
 =\tfrac12\big((\tr h^4)^2-\tr h^8\big).
\]
Thus $\sigma_2^8\le z\le\sigma_2^2$ and the derivatives of
$z$ through each fixed order, as well as their Laplacians, are
bounded uniformly by \eqref{eq:normaluniform}.

\begin{theorem}\label{thm:outside-two}
For every $r>0$ there are $\epsilon_r,c_r>0$ and $n_r$ such
that any complete connected minimal immersion $M^n\to\mathbb S^{n+1}$
with $n\ge n_r$ and constant $n<S\le(2+\epsilon_r)n$ satisfies
\[
 \sup_{B_g(p,r)}\mathcal P_2\ge c_r
 \qquad\text{for every }p\in M .
\]
\end{theorem}

\begin{proof}
Take a contrary sequence with $n\to\infty$, $\epsilon_r\to0$
and $\sup_{B_g(p,r)}\mathcal P_2\to0$.
Theorem~\ref{thm:local-second}
gives a point in the half ball with $\sigma_2(h)\ge c>0$.
Maximize $\theta\,\sigma_2(h)^2$ on the full ball, with
$\theta$ the distance cutoff from the preceding proof. At a
maximizer both $\theta$ and $\sigma_2(h)$ are bounded away from
zero. Pass to limits of $t$ and the two leading signed eigenvalues
$\lambda,\mu$, with $|\lambda|\ge|\mu|>0$. When
$|\lambda|>|\mu|$, the smaller of the leading two is simple at
the chosen points for large dimensions. Then
$|\nabla\mu|=o(1)$ there, since the cutoff is $O(1/\sqrt S)$
Lipschitz. We use no derivative of $\sigma_2$ in the tie case.

Let $E$ be the leading two-plane and $P$ its projection.
Use indices $a,b=1,2$ on $E$ and Greek indices on $E^\perp$.
Write $A=PhP$ for the leading block in this proof and $F=h-A$.
Near the maximizers $|F|=o(1)$. We explain the spectral cutoff
used to apply the local derivative estimate. Choose a fixed
$\delta>0$ with $z>2\delta$ at the maximizers. Let $\beta$
be smooth, zero for $z\le\delta$ and one for $z\ge2\delta$.
On the support of $\beta$ we have $\sigma_2\ge\sqrt\delta$,
so the remaining squared mass tends uniformly to zero.
Thus $F_*=\beta(z)\rho(h)$ agrees with $F$ near the maximizers
when $\rho$ is smooth, odd, equal to the identity for
$|s|\le\sqrt\delta/4$ and zero for $|s|\ge\sqrt\delta/2$.
Then $|F_*|=o(1)$ on the entire ball. The required bounds
for $\rho(h)$ follow by Fourier inversion. Each derivative of
$e^{iuh}$ is a sum of integrals of products of unitary factors
and positive derivatives of $h$, with polynomial growth in $u$
for each fixed order. For its Laplacian use the product rule
with the same bounds. The undifferentiated field satisfies
$|\rho(h)|\le C|h|$.
Repeating the local
derivative estimate for this tensor and its derivative yields
\[
 |\nabla F|+|\nabla^2F|=o(1)
\]
at the maximizers. The needed bounds through one more order
follow as before from \eqref{eq:normaluniform}. One may use
concentric subballs about the maximizers since $\theta$ stays
bounded below.

In particular $D_{\alpha\beta l}=o(1)$ in full norm. Write
$V=(D_{ab\alpha})$ and $V_\zeta=(D_{ab\zeta})$ for a transverse unit vector $\zeta$.
There is a useful second-order constraint,
\begin{equation}\label{eq:two-V}
 \tr(A V_\zeta)=o(1),\qquad
 |V_\zeta|^2+2\tr(A V_\zeta A^{-1} V_\zeta)=o(1),
\end{equation}
where the inverse acts on $E$. The first assertion is $h:D=0$.
For the second, a smooth symmetric matrix of rank two has
transverse block equal to its off-diagonal block times the
inverse leading block times the transposed off-diagonal block,
in a frame fixed at the base point. Apply this identity to $A$
in a frame parallel at the point and differentiate twice. The
off-diagonal block vanishes at the base point, so
\[
 Q_{\zeta\zeta ab}=2(V_\zeta A^{-1}V_\zeta)_{ab}+o(1).
\]
Here we used $\nabla F,\nabla^2 F=o(1)$, along with Codazzi.
The same formula holds for $Q_{ab\zeta\zeta }$, by Ricci commutation
since $1/S+\|F\|_{\op}=o(1)$. Now $h:Q_{\cdot\cdot \zeta\zeta }
=-|D_{\cdot\cdot\zeta}|^2$ proves \eqref{eq:two-V}. All errors
are uniform in $\zeta$. These quadratic relations also hold after
summing over an orthonormal basis in the span of the three
transverse vectors $D_{11\cdot},D_{12\cdot},D_{22\cdot}$,
a space of dimension at most three.

Suppose first $|\lambda|>|\mu|$. Then $D_{22l}=o(1)$ by the
gradient test, and $D_{11l}=o(1)$ by $h:D=0$. The remaining
term in \eqref{eq:two-V} is
\[
 2(1+\lambda/\mu+\mu/\lambda)D_{12\zeta}^2=o(1).
\]
Its coefficient is nonzero for real nonzero $\lambda,\mu$.
Thus $|D|=o(1)$, which contradicts $|D|^2=t\ge1/3$.

If $\lambda=\mu$, the second equation in \eqref{eq:two-V}
gives $V=o(1)$. The contribution from $E^{\otimes3}$ is
$A_1-2B=-t/2+o(1)$, contradicting (2).

It remains to consider $\lambda=-\mu$, with
$\lambda^2=\mu^2=1/2$. Now $D_{11l}=D_{22l}+o(1)$.
Put $v=(D_{11\alpha})$ and $z'=(D_{12\alpha})$.
Equation \eqref{eq:two-V} gives $6|v|^2-2|z'|^2=o(1)$.
On $E^{\otimes3}$ we have $D_{111}=D_{122}+o(1)$ and
$D_{112}=D_{222}+o(1)$, so its contribution to $A_1-2B$
is half its squared norm up to $o(1)$. The contribution from entries with one index in
$E^\perp$ is $4|z'|^2+o(1)$, again half its squared
norm $6(|v|^2+|z'|^2)+o(1)$. Consequently (2) gives
\[
 |U|^2=t(2t-1)+3t/2-3/4+o(1)\le o(1).
\]
By (3) the transverse block of $T$ tends to zero in norm, and
its contribution from $V$ has rank at most three. Positivity
therefore gives $|V|=o(1)$. Finally
$U:D=-3hP_3/2$, with $P_3=\nabla\tr(h^3)/3$, forces
$D_{11a}=o(1)$ since $(P_3)_a=D_{11a}+o(1)$.
Thus $|D|=o(1)$, a contradiction. For this contraction, the placement of
the outer derivative in the free slot contributes zero by
$|D|^2=t$. Each of the three other placements contributes
$\operatorname{div}T$, as in the proof of
\eqref{eq:divT}. Thus $U:D=\tfrac34\operatorname{div}T
=-3hP_3/2$.
\end{proof}

\section{A uniform heat average of the two spectral defects}
\label{sec:two-heat}

The preceding local obstructions persist along heat evolution
from every point. We use the metric $Sg$, and $P_s$ denotes
the scalar heat semigroup with generator $\Delta$ in this metric.
We retain
$\mathcal P_2=\sigma_2^2(1-\sigma_1^2-\sigma_2^2)$.

\begin{theorem}\label{thm:two-heat}
For each $s>0$ there exist $\epsilon_s,c_s>0$ and $n_s$ such
that any complete connected minimal immersion $M^n\to\mathbb S^{n+1}$
with $n\ge n_s$ and constant $n<S\le(2+\epsilon_s)n$ satisfies
\[
  \frac1s\int_0^s P_t\mathcal P_2(p)\,dt\ge c_s
                 \qquad\text{for every }p\in M .
\]
\end{theorem}

\begin{proof}
Take a contrary sequence with $n\to\infty$ and
$\epsilon_s\to0$. In this proof $\tau$ denotes heat time and
$t$ retains its meaning $1-n/S$. We write $\mathcal E$ for
the space-time probability measure determined by
\[
 \mathcal E f=s^{-1}\int_0^s P_\tau f(p)\,d\tau.
\]
Thus $\mathcal E\mathcal P_2\to0$. Throughout this proof $o(1)$
means convergence to zero in this measure, equivalently in
every fixed finite moment for uniformly bounded quantities.
The manifolds have Ricci curvature bounded below, so the heat
kernel conserves mass. We use the heat differentiation formula
on smooth bounded test functions with bounded gradient and
Laplacian, as in \eqref{eq:dynkinlocal}.
For a fixed smooth $\gamma$ supported in $(0,s)$ this yields
\[
 \mathcal E(\gamma\Delta f)=-\mathcal E(\gamma' f).
\]

\subsection{Transferring derivatives and detecting critical values}

Suppose $B$ and all derivatives required by the local estimate
in Section~\ref{sec:local-second} are uniformly bounded on the
whole manifolds, independently of the sequence. If $B=o(1)$, then
$\nabla B=o(1)$. Apply the last formula to $|B|^2$ and use
$\Delta|B|^2\ge 2|\nabla B|^2-C|B|$. We may discard arbitrarily
short end intervals since the time marginal is uniform. The
same conclusion holds when the hypothesis and conclusion use
the operator norm of one designated slot, the remaining slots
having Hilbert--Schmidt norm. Indeed, write
\[
 Z=B^*B+\delta(\nabla B)^*\nabla B
\]
using the designated slot as the column, with $0<\delta\le1$
fixed. At a unit top eigenvector $e$,
\[
 \langle e,\Delta Z\,e\rangle
 \ge 2|(\nabla B)e|^2-C(\|B\|_{\op}+\delta)
 \ge 2\delta^{-1}(\lambda_{\max}(Z)-\|B\|_{\op}^2)
                  -C(\|B\|_{\op}+\delta).
\]
To apply the heat formula take $Z_L=L^{-1}\log\tr\exp(LZ)$.
Convexity gives the same lower bound for $\Delta Z_L$ with
$\lambda_{\max}(Z)$ replaced by $\lambda_{\max}(Z)-\log n/L$.
In fact the gradient is the positive trace-one matrix
$\exp(LZ)/\tr\exp(LZ)$ and its pairing with $Z$ is at least this
quantity by the entropy bound. Send $L\to\infty$ on each
manifold. For $\gamma\ge0$ fixed, using
$\lambda_{\max}(Z)\le\|B\|_{\op}^2+C\delta$, we obtain
\[
 \limsup \mathcal E(\gamma\lambda_{\max}(Z))
       \le C_\gamma\delta^2 .
\]
Division by $\delta$ followed by $\delta\downarrow0$ proves
the claim.

We also need a test for a bounded nonnegative smooth function
$f\le B_0$ with bounded gradient and Laplacian. Suppose for
each $\eta>0$ that $|\nabla f|\ge b_\eta>0$ on $f\ge\eta$
except on sets $E$ with $\mathcal E\,1_E\to0$.
Then $f=o(1)$. Indeed, for fixed large $L$ put
$g(\tau)=P_\tau e^{Lf}(p)$. Using
$\Delta e^{Lf}=e^{Lf}(L\Delta f+L^2|\nabla f|^2)$ gives
\[
 g'(\tau)\ge c_\eta L^2 g(\tau)
   -C_\eta L^2\big(e^{L\eta}+e^{LB_0}P_\tau1_E(p)\big).
\]
Integrate backwards from $s$. For every $a>0$ we have
\[
 \limsup\sup_{0\le\tau\le s-a}g(\tau)
 \le e^{LB_0-c_\eta L^2 a}+C'_\eta e^{L\eta}.
\]
Multiply by $e^{-2L\eta}$ and let $L\to\infty$ to exclude
$f\ge2\eta$ in measure on this interval. Finally send $a$ to zero.

\subsection{Exclusion of two directions and one direction}

Use the last test for $f=z=\sum_{i<j}\lambda_i^4\lambda_j^4$.
For fixed $\eta>0$ the cutoff $F_*$ in
Section~\ref{sec:top-two} with $\delta<\eta/4$ satisfies
$F_*=o(1)$ since $|F_*|^2\le C\mathcal P_2/\delta$.
By derivative transfer $\nabla F_*,\nabla^2F_*=o(1)$.
Consequently $|\nabla z|$ is bounded below on $z\ge\eta$
outside a set of vanishing measure. Otherwise one could take
points with $z\ge\eta$, $\mathcal P_2\to0$, both derivatives of
$F_*$ tending to zero and $|\nabla z|\to0$. At these points the
two equal-magnitude cases in the proof of
Theorem~\ref{thm:outside-two} are impossible. For unequal
limiting magnitudes we use
\[
 h:D=0,\qquad ((\tr h^4)h^3-h^7):D=\nabla z/4=o(1)
\]
to conclude $D_{11l},D_{22l}=o(1)$, since the limiting
two-by-two coefficient matrix is invertible. This replaces
the gradient test in that proof, giving the same contradiction. We conclude that
$z=o(1)$ and therefore $\sigma_2=o(1)$.

We now use the one-direction argument of
Section~\ref{sec:local-second} in measure. For clarity about
the cutoff, Theorem~\ref{thm:main}(i) gives
$\sigma_1^2\ge c_0$ everywhere. On $z\le2\delta_0$, for a
sufficiently small fixed $\delta_0$, the largest eigenvalue in
absolute value is simple and all other absolute values are less
than $\sqrt{c_0}/2$. Multiply each field defined there by a
smooth function of $z$, equal to one on $z\le\delta_0$ and
zero near $z=2\delta_0$. This changes formulas only on a set
of vanishing measure. For normal or eigenline sign changes we
apply the scalar heat tests to invariant norms or Gram matrices.
All the derivative bounds used above hold for these cutoffs.

The residual $F=h-\lambda\xi\otimes\xi$ has
$\|F\|_{\op}=o(1)$. Derivative transfer on one slot, then full
derivative transfer on $v=\Pi\nabla\lambda$, gives precisely
the estimates preceding \eqref{eq:spike-xia} in measure.
Thus \eqref{eq:spike-xia}, \eqref{eq:spike-U} and the six
placements of $U_{11ij}$ give $\lambda\,\xi a\le-a^2+o(1)$.
For $f=a^2$ this bounds $|\nabla f|$ from below on $f\ge\eta$
outside a set of vanishing measure by
$2|a||\xi a|\ge\eta^{3/2}$. The critical value test gives
$a=o(1)$, and derivative transfer yields $\nabla a=o(1)$.

All remaining calculations in Section~\ref{sec:local-second}
are pointwise algebraic estimates in uniformly bounded tensors.
They therefore hold in measure, giving $f_0=xy-|K|^2=o(1)$
and $\Delta f_0\ge c+o(1)$ for some $c>0$. Taking any
nonnegative smooth time cutoff supported in $(0,s)$ with
positive integral contradicts
$\mathcal E(\gamma\Delta f_0)=-\mathcal E(\gamma'f_0)=o(1)$.
\end{proof}

\begin{corollary}\label{thm:outside-energy}
There exist absolute $\epsilon,c>0$ and $n_0$ such that, for any
complete connected minimal hypersurface in the unit sphere with
$n\ge n_0$ and constant $n<S\le(2+\epsilon)n$, one has
\[
 \int_M\big(|\nabla\varphi|^2+
    \mathcal P_2\varphi^2\big)
 \ge c\int_M\varphi^2
\]
for every compactly supported smooth real $\varphi$, in the
metric $Sg$. In particular the volume average of $\mathcal P_2$ is bounded below by $c$
when $M$ is closed.
\end{corollary}
\begin{proof}
For $\int\varphi^2=1$, symmetry and conservation of heat
give $\|P_\tau(\varphi^2)-\varphi^2\|_1
\le2\sqrt{2\tau}\,\|\nabla\varphi\|_2$ by integrating
$|\varphi(x)-\varphi(y)|\,|\varphi(x)+\varphi(y)|$ against
the heat kernel and using
$\langle\varphi,(I-P_\tau)\varphi\rangle\le\tau\|\nabla\varphi\|_2^2$.
Apply the theorem with $s=1$ and use $0\le\mathcal P_2\le1$.
\end{proof}

\section{The spectral defect at a fixed heat time}
\label{sec:two-terminal}

The time integral in Theorem~\ref{thm:two-heat} can be removed.
The issue is that a small value of the defect at the final time may
come either from a small second singular value or from a small
remainder after the first two. We first exclude the latter alternative
where the second singular value stays positive. Near a single large
curvature a differential inequality then propagates the smallness of
the second singular value to earlier times.

\begin{theorem}\label{thm:two-terminal}
For every $s>0$ there are $\epsilon_s,c_s>0$ and $n_s$ such that
any complete connected minimal immersion $M^n\to\mathbb S^{n+1}$
with $n\ge n_s$ and constant $n<S\le(2+\epsilon_s)n$ satisfies
\[
   P_\tau\mathcal P_2(p)\ge c_s
   \qquad(p\in M,\ \tau\ge s)
\]
in the scaled metric $Sg$.
\end{theorem}

\begin{proof}
By the semigroup property and conservation of mass it suffices to
treat $\tau=s$. Suppose along a sequence with $n\to\infty$ and
$\epsilon_s\to0$ that $P_s\mathcal P_2(p)\to0$. We suppress $p$ in heat
averages. All derivative bounds below are uniform along the sequence.

\subsection{Derivative and critical value tests at the final time}

Let $B,\nabla B,\nabla^2 B,\Delta B,\Delta\nabla B$ be bounded.
If $P_s|B|^2\to0$, then $P_s|\nabla B|^2\to0$. Indeed,
$P_\tau|B|^2$ and $P_\tau|\nabla B|^2$ are uniformly Lipschitz in
$\tau$ by \eqref{eq:dynkinlocal}. For fixed $0<a<s$ integrate
$\Delta|B|^2\ge2|\nabla B|^2-C|B|$ to obtain
\[
  2\int_{s-a}^s P_\tau|\nabla B|^2\,d\tau
  \le P_s|B|^2+Ca\big(P_s|B|^2+Ca\big)^{1/2}.
\]
Dividing by $a$ and using the second Lipschitz bound gives
$\limsup P_s|\nabla B|^2\le C(\sqrt a+a)$. Let $a\downarrow0$.

Apply this test twice to the cutoff $F_*$ of
Section~\ref{sec:top-two}, for any fixed small $\delta>0$.
Indeed $|F_*|^2\le C\mathcal P_2/\delta$, and the required derivative
bounds hold also for $\nabla F_*$. Thus $F_*$ and its first two
derivatives tend to zero in the final heat measure. The pointwise
argument of Section~\ref{sec:two-heat} for the two largest curvatures
now applies in this measure. In particular for each $\eta>0$ there
is $b>0$ such that
\[
 P_s\mathbf 1_{\{z\ge\eta/2,\ |\nabla z|\le 2b\}}\longrightarrow0 .
\]
Here one takes $\delta<\eta/8$ in that argument.

Put $E=\{z\ge\eta,\ |\nabla z|\le b\}$. Take a smooth cutoff
$0\le\chi\le1$ in $(z,|\nabla z|^2)$ equal to one on $E$ and zero
outside the larger set in the preceding display. Its Laplacian is
uniformly bounded by \eqref{eq:normaluniform}. For some fixed
$0<a_\eta<s$, \eqref{eq:dynkinlocal} gives $P_v\chi\ge1/2$ on $E$
for $0\le v\le a_\eta$. Thus
\[
  \sup_{s-a_\eta\le\tau\le s}P_\tau\mathbf 1_E
      \le2P_s\chi\longrightarrow0 .
\]
Use the exponential test of Section~\ref{sec:two-heat} on this
interval at the single threshold $\eta$. For each $0<a<a_\eta$,
backward integration followed by the sequence limit gives
\[
 \limsup P_{s-a} e^{Lz}\le
   e^{L-c_\eta L^2 a}+C_\eta e^{L\eta}
\]
for every sufficiently large fixed $L$, since $0\le z\le1$.
Letting $L\to\infty$ gives $\limsup P_{s-a}z\le2\eta$.
Since $|\Delta z|$ is bounded, sending $a\downarrow0$ and then
$\eta\downarrow0$ yields $P_s z\to0$.

\subsection{Backward comparison for the second singular value}

By Theorem~\ref{thm:main}(i) the largest squared singular value is
at least $c_0>0$. On $z\le2\delta_0$, for a sufficiently small
fixed $\delta_0>0$, use the notation $\lambda,\xi,x,F$ of
Section~\ref{sec:local-second}. Thus $\lambda^2=x\ge c_0$ and
$|\lambda_i|\le (2\delta_0)^{1/8}$ for $i>1$. In a principal frame,
for $i>1$ we have
\begin{align*}
  (\Delta F)_{ii}
    &=-t\lambda_i-2\lambda
       \sum_l\frac{D_{1il}^2}{(\lambda-\lambda_i)^2},\\
  (\Delta(F^2))_{ii}
    &=2|(\nabla F)e_i|^2-2t\lambda_i^2
        -\frac{4\lambda\lambda_i}{(\lambda-\lambda_i)^2}
           \sum_l D_{1il}^2 .
\end{align*}
The first equality follows by applying the product rule to
$F=h-\lambda\xi\otimes\xi$ and projecting both slots transversely.
The last sum is controlled by the positive derivative term. Indeed
$\lambda D_{11i}=-\sum_{j,k>1} F_{jk}D_{jki}$ and Codazzi give
\[
  \sum_l D_{1il}^2
  \le (1+x^{-1})\sum_{j,k>1}D_{ijk}^2+\sum_{j>1}D_{ij1}^2
  \le (1+c_0^{-1})|(\nabla F)e_i|^2 .
\]
Choose $\delta_0$ small enough to absorb this term. Then
$(\Delta(F^2))_{ii}\ge-2t\lambda_i^2$ for $i>1$, while
$(\Delta(F^2))_{11}=2|(\nabla F)\xi|^2\ge0$.

Choose a smooth $0\le\psi\le1$ equal to one for $z\le\delta_0$
and zero near and above $2\delta_0$. Define
\[
   Z=\psi(z) F^2+(1-\psi(z)) I,\qquad m=\lambda_{\max}(Z),
\]
extending by $I$ outside this region. This is independent of the
normal and eigenvector signs. We have
$\sigma_2^2\le m\le1$ and $m=\sigma_2^2$ on $z\le\delta_0$.
Where $z\ge\delta_0$ the product rule gives
$\|\Delta Z\|_{\op}\le C$ and $m\ge\sigma_2^2\ge z\ge\delta_0$.
In particular the terms with derivatives of $\psi$ cost at most
$C_{\delta_0}m$ in operator norm.

For $L>0$ put $Z_L=L^{-1}\log\tr\exp(LZ)$. Its convexity gives
\[
 \Delta Z_L\ge
 \frac{\tr(\exp(LZ)\Delta Z)}{\tr\exp(LZ)}
 \ge -C m\ge-C Z_L .
\]
In the inner region the second inequality uses only the diagonal
entries just estimated, since the weights are diagonal in the
principal frame. Applying \eqref{eq:dynkinlocal} to $e^{C\tau}Z_L$
and then letting $L\to\infty$ on each manifold gives
\[
  P_\tau\sigma_2^2\le P_\tau m\le e^{C(s-\tau)}P_s m
     \qquad(0\le\tau\le s).
\]
But $P_s m\le (P_s z)^{1/4}+\delta_0^{-1}P_s z\to0$. Since
$0\le\mathcal P_2\le\sigma_2^2$, this contradicts
Theorem~\ref{thm:two-heat}.
\end{proof}

\section*{Acknowledgment}
I asked for an investigation of open problems with substantial prior progress across several areas of mathematics. I also requested early comparisons with the strongest available results and independent checks of new arguments. Astra, an AI assistant from OpenAI, selected the second gap problem, developed the proofs and wrote the manuscript. Additional instances of Astra checked the curvature identities and contributed the stable rank threshold, the heat kernel and matrix arguments, the derivative estimates, the determinant method, the classification near the second integer and the higher codimension arguments. In this revision Astra also developed the estimates for bounded-rank bundles and symmetric cubics and analyzed the distribution of the largest principal curvatures.

\end{document}